\documentclass[11pt]{article}
\usepackage[letterpaper,left=.97in,right=.97in,top=.89in,bottom=.93in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{charter}
\usepackage{microtype}
\usepackage{booktabs,array}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=5pt,parsep=0pt}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,decorations.pathreplacing,calc}
\definecolor{deepblue}{HTML}{254662}
\definecolor{sea}{HTML}{006B70}
\definecolor{rust}{HTML}{A54119}
\definecolor{slate}{HTML}{546477}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The Curse of Dimensionality: Nearly Exponential Hardness and Better-than-Harmonic Approximations for Geometric Packing}, pdfauthor={Arindam Khan and KVN Sreenivas}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\NO}{\textsc{No}}
\newcommand{\YES}{\textsc{Yes}}
\newcommand{\E}{\mathbb E}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Tinf}{T_\infty}

\newcommand{\F}{\mathbb F}                         % finite field
\newcommand{\cW}{\mathcal W}                       % set of words
\newcommand{\cB}{\mathcal B}                       % a family of boxes in one bin
\newcommand{\cA}{\mathcal A}                       % a subfamily
\newcommand{\cT}{\mathcal T}                       % a set of types
\newcommand{\cC}{\mathcal C}                       % isolating family (Appendix A)
\newcommand{\dcol}{\delta_{\mathrm{col}}}          % gap of the coloring problem
\newcommand{\cexp}{c_{\mathrm{exp}}}               % edge expansion of the slot graph
\newcommand{\Cfix}{C_{\mathrm{fix}}}               % cost of fixing one slot
\newcommand{\nlab}{n_{\mathrm{lab}}}               % number of labels
\newcommand{\nbit}{n_{\mathrm{bit}}}               % bits encoding table and vector
\newcommand{\nblk}{n_{\mathrm{blk}}}               % blocks owned by a symbol
\newcommand{\nax}{n_{\mathrm{ax}}}                 % axes per group
\newcommand{\nown}{n_{\mathrm{own}}}               % comparison axes owned per slot
\newcommand{\nrank}{n_{\mathrm{rank}}}             % number of ranks
\newcommand{\dcore}{d_{\mathrm{core}}}             % dimension before padding
\newcommand{\nkey}{n_{\mathrm{key}}}               % unprescribed keys
\newcommand{\rk}{\operatorname{rk}}                % rank of fixed guard equations
\newcommand{\mres}{m_{\mathrm{res}}}               % residual size (sampling lemma)
\newcommand{\mdist}{m_{\mathrm{dist}}}             % distinguished elements per set
\newcommand{\sreq}{s_{\mathrm{req}}}               % rate of direct offers
\newcommand{\sidx}{s_{\mathrm{idx}}}               % rate of index samples
\newcommand{\pkeep}{p_{\mathrm{keep}}}             % retention probability of the filter
\newcommand{\hnext}{h_{\mathrm{next}}}             % slot bound after one reduction
\newcommand{\hexc}{h_{\mathrm{exc}}}               % exceptional slots
\newcommand{\cov}{\operatorname{cov}}              % coverage probability
\newcommand{\nnb}{n_{\mathrm{nb}}}                 % nonblank indices per table

\newcommand{\score}{\operatorname{score}}
\newcommand{\dem}{\operatorname{dem}}
\newcommand{\capa}{\operatorname{cap}}
\newcommand{\sstar}{s_{*}}                         % guaranteed mean score
\newcommand{\sfull}{\bar s_{\mathrm{full}}}        % mean score, full distribution
\newcommand{\sres}{\bar s_{\mathrm{res}}}          % capped mean score, reserved distribution
\newcommand{\ltiny}{\ell_{\mathrm{tiny}}}
\newcommand{\lord}{\ell_{\mathrm{ord}}}
\newcommand{\dside}{\delta_{\mathrm{side}}}
\newcommand{\hreg}{h_{\mathrm{reg}}}
\newcommand{\nslab}{n_{\mathrm{slab}}}
\newcommand{\npat}{n_{\mathrm{pat}}}
\newcommand{\row}[1]{\mathsf{#1}}                  % one of the 29 measures of Appendix B
\newcommand{\rowr}[1]{\overline{\mathsf{#1}}}      % its reflection
\newcommand{\lmass}[2]{\mu_{\row{#1}}^{<}(#2)}     % mass of a row strictly left of a point
\newcommand{\dip}{\operatorname{dip}}
\newcommand{\lreq}{\ell_{\mathrm{req}}}            % length required for one copy
\newcommand{\lft}{\mathrm{left}}
\newcommand{\rgt}{\mathrm{right}}
\newcommand{\mmid}{\mathrm{mid}}

\begin{document}

\title{\bfseries The Curse of Dimensionality:\\[4pt]
\Large Nearly Exponential Hardness and Better-than-Harmonic\\[2pt]
Approximations for Geometric Packing}
\author{Arindam Khan\qquad KVN Sreenivas\\[4pt]
  \normalsize Indian Institute of Science, Bengaluru, India}
\date{}
\maketitle
\vspace{-2em}
\begin{abstract}
We study how the approximability of geometric bin packing and
geometric knapsack depends on the dimension $d$. In both problems,
the input consists of $d$-dimensional axis-parallel boxes that must
be packed without overlap or rotation. In geometric bin packing,
the goal is to find an (axis-aligned nonoverlapping) packing of all boxes into as few unit cubes as possible.
In geometric knapsack, each box has a profit, and the goal is to pack
a subset of maximum total profit into a single unit cube.

For general (fixed constant) $d$, the best previously known approximation ratios,
up to an arbitrarily small additive term, were $\Tinf^{d-1}$ for
bin packing (Caprara, 2008) and $3^d$ for knapsack (Sharma, 2021),
where $\Tinf\approx1.691$ is the harmonic constant. Despite these
exponential upper bounds, the known hardness bounds for fixed
dimensions were independent of $d$. In particular, the strongest
known lower bound on the asymptotic approximation ratio for bin
packing was $1+1/2196$ (Chleb\'ik and Chleb\'ikov\'a, 2009).

We close this gap for both problems up to a polylogarithmic factor
in the exponent. For every $\xi>0$ and all sufficiently large fixed
$d$, we show that it is NP-hard to approximate either problem within
a factor of $2^{\Omega_\xi(d/(\log d)^{2+\xi})}$. This holds even
for boxes of equal volume and applies to the asymptotic approximation
ratio for bin packing and to knapsack with unit profits.

On the algorithmic side, we give deterministic polynomial-time
algorithms with asymptotic approximation ratio $(29/19)^d+\varepsilon$
for bin packing and approximation ratio $O((29/19)^d)$ for knapsack
with arbitrary nonnegative profits.
\end{abstract}

\vfill
\begin{quote}

\medskip
\noindent\textbf{AI Disclosure.} The results were obtained using GPT Astra 6.3 in an extended chat session.
The authors' contributions were limited, consisting primarily
of posing the research questions, suggesting directions and guiding
subsequent iterations. Almost all mathematical ideas and proofs were
generated by AI. The authors drafted parts of the manuscript. GPT Astra and Claude Fable were used for exposition and
for checking the arguments.
\end{quote}
\clearpage
\tableofcontents
\clearpage

%%%%%%%%%
%%%%%%%%%
\section{Introduction}

We study two fundamental geometric packing problems. The input consists
of $n$ axis-parallel boxes in a fixed dimension $d$, with side lengths
in $(0,1]$. Boxes may be translated but not rotated, and their interiors
must be pairwise disjoint. In \emph{geometric bin packing}, the goal is
to pack all the boxes into as few unit cubes (bins) as possible.
In \emph{geometric knapsack}, each box has a nonnegative profit, and
the goal is to pack a subset of maximum total profit into a single
unit cube. Both problems arise naturally in applications such as
cutting stock and container loading~\cite{Survey,Sharma}.

A longstanding question in multidimensional packing is the following.

\begin{center}
\emph{How fast must the approximation ratio grow with the dimension $d$?}
\end{center}

Throughout, we regard $d$ as a fixed constant, allowing algorithms
with running time $n^{f(d)}$ for an arbitrary function $f$. For bin
packing, we consider asymptotic approximation ratios, allowing an
additive constant that may depend on $d$ and the accuracy parameter.

In 2006, Bansal,
Correa, Kenyon and Sviridenko~\cite{BCKS} asked whether
geometric bin packing admits a subexponential approximation in $d$ or
whether an exponential loss is unavoidable.
In the same work, Bansal et al.~\cite{BCKS} ruled out an asymptotic polynomial-time
approximation scheme (APTAS) for rectangles and gave an APTAS for hypercubes
in every fixed dimension. 
Chleb\'ik and Chleb\'ikov\'a~\cite{CC,CCJ} improved the lower bound to $1+1/2196$ and it holds in every dimension
$d\ge2$. They also show there is no APTAS for 
three-dimensional (and higher-dimensional) knapsack~\cite{CC}.

For a related multidimensional problem named \emph{vector} bin packing, Sandeep~\cite{Sand} proved $\Omega(\log d)$ hardness for large fixed $d$. The approach did not improve the lower bound for geometric bin packing. However, when $d$ is part of the input, Ray and Sandeep~\cite{Ray} proved
$d^{1-\varepsilon}$ hardness for geometric bin packing. 

Caprara~\cite{Cap} obtained an
offline asymptotic ratio of $\Tinf^{d-1}+\varepsilon$ by packing in
$d$ stages, using the Harmonic algorithm of Lee and Lee~\cite{Lee} for one-dimensional online bin packing. Here, $\Tinf\approx1.691$ is the harmonic constant. Roughly, one pays the one-dimensional rounding cost on
$d-1$ axes and stacks along the last. Sharma~\cite{Sharma} extended
this approach to several variants, including multiple choice.

Improving the packing on a fixed number of axes can save a constant
factor while leaving the exponential base unchanged. For example, Kar,
Khan and Rau~\cite{KKR} obtained $(3/2)\Tinf+\varepsilon$ in three
dimensions and suggested an extension to
$(3/2)\Tinf^{d-2}+\varepsilon$. 

The configuration LP has remained a pivotal approach in many variants. 
A configuration is a subset of boxes that fits in one bin. The
configuration LP asks for a minimum-weight fractional cover of the
boxes by configurations. Bansal, Caprara and Sviridenko~\cite{BCS}
sampled bins from such a cover and packed the remaining boxes
separately. For rectangles, their Round-and-Approx framework gave an
asymptotic ratio of $1+\ln\Tinf+\varepsilon$, which Bansal and
Khan~\cite{BK} improved to $1+\ln(3/2)+\varepsilon$.

In higher dimensions, even finding a good fractional cover is difficult.
Separating the dual requires finding a configuration of maximum total
dual weight, an instance of geometric knapsack. Bansal, Caprara and
Sviridenko~\cite{BCS} observed that a
$\operatorname{poly}(d)$-approximation for the LP would suffice for a
$\operatorname{poly}(d)$-approximation for bin packing. Christensen et
al.~\cite[Problem~4]{Survey} proposed pursuing this approach. 

For geometric knapsack with hypercubes, Jansen, Khan, Lira and Sreenivas~\cite{Cubes} gave a PTAS in every fixed dimension. For unrestricted boxes,
Sharma's multiple-choice algorithm~\cite[full version, Theorem~31]{Sharma}
recovers a $(1-\varepsilon)3^{-d}$ fraction of the optimal profit.

In the plane, G\'alvez et al.~\cite{G} broke the factor of two for
weighted knapsack by combining an L-shaped region for long rectangles
with a bounded number of containers. Their ratio was $17/9+\varepsilon$.
Kar, Khan and Wiese~\cite{KKW} obtained $13/7+\varepsilon$ for fixed
orientations in their work on rotations. In three dimensions, Jansen,
Kar, Khan, Sreenivas and Tutas~\cite{JK} obtained $139/29+\varepsilon$.

However, despite progress in several special cases, the approximability of d-dimensional packing remains less understood. In fact, resolving this approximability gap has been mentioned as one of the top open problems in multidimensional packing (Problem~4 in the survey of Christensen, Khan, Pokutta and
Tetali~\cite{Survey}).

\subsection{Our results}\label{sec:results}

We obtain nearly exponential hardness for both problems, even with
running time $n^{f(d)}$ for arbitrary $f$, and improve the base of
the exponential approximation ratios to $29/19$.

\begin{theorem}[Hardness]\label{thm:hard}
For every $\xi>0$ there is a constant $c_\xi>0$ such that, for all
sufficiently large fixed $d$, it is NP-hard to approximate either
geometric bin packing or geometric knapsack within a factor of
$2^{c_\xi d/(\log d)^{2+\xi}}$. The bound holds even for boxes of equal
volume, with asymptotic approximation allowed for bin packing and
unit profits for knapsack.
\end{theorem}

\begin{theorem}[Algorithms]\label{thm:alg}
For every fixed $d\ge2$ and $\varepsilon>0$, there are deterministic
polynomial-time algorithms with asymptotic ratio $(29/19)^d+\varepsilon$
for geometric bin packing and ratio $O((29/19)^d)$ for geometric
knapsack with arbitrary nonnegative profits. The implied constant is
absolute.
\end{theorem}

\begin{table}[htb]
\centering
\caption{Approximation bounds for general boxes in large fixed
dimension $d$. Bin packing ratios are asymptotic. Here $\varepsilon,\xi>0$ are arbitrary fixed constants.}
\label{tab:bounds}
\smallskip
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
 & Prior work & Sections~\ref{sec:construction} and~\ref{sec:alg}
 & Appendices~\ref{sec:sharp} and~\ref{sec:interval}\\
\midrule
\multicolumn{4}{@{}l}{\emph{Hardness}}\\
Bin packing & $1+1/2196$ \cite{CC,CCJ} & $2^{d^{1-\varepsilon}}$ & $2^{c_\xi d/(\log d)^{2+\xi}}$\\
Knapsack & constant $>1$ \cite{CC} & $2^{d^{1-\varepsilon}}$ & $2^{c_\xi d/(\log d)^{2+\xi}}$\\
\midrule
\multicolumn{4}{@{}l}{\emph{Algorithms}}\\
Bin packing & $\Tinf^{d-1}$ \cite{Cap} & $(8/5)^d$ & $(29/19)^d$\\
Knapsack & $3^d$ \cite{Sharma} & $O((8/5)^d)$ & $O((29/19)^d)$\\
\bottomrule
\end{tabular*}
\par\smallskip
\end{table}

Theorem~\ref{thm:hard} settles the dimension-dependent hardness question
posed in Problem~4 of~\cite{Survey}. The reduction gives the same gap for the
configuration LP (Lemma~\ref{lem:lp}). Indeed, an upper bound on the
number of boxes in one bin gives a lower bound on the weight of any
fractional cover. 

\subsection{Our techniques}\label{sec:ideas}

First, we describe the approach for our hardness bounds. 
We start with the gap for graph 3-coloring of Guruswami and
Sinop~\cite{GS}. A \emph{record} assigns distinct colors to the
endpoints of one edge. Two records are \emph{compatible} if they agree
on every shared vertex. In a 3-colorable graph, the six permutations of
a proper coloring partition the $N$ records into six compatible sets.
If every 3-coloring leaves a constant fraction of the edges
monochromatic, each compatible set has size at most $\alpha N$ for a
constant $\alpha<1/6$. Requiring compatibility in each coordinate, or
\emph{slot}, of a $t$-tuple would amplify the gap to $(1/(6\alpha))^t$.

Giving each slot its own axes does not enforce these requirements.
Two boxes with conflicting records in one slot may separate on an axis
of another slot. We circumvent the obstruction of Ray and
Sandeep~\cite{Ray} by relaxing what the geometry must encode. We need
only a partition into a few bins in the first case and an upper bound on
the number of boxes per bin in the second.

We associate many boxes with each tuple, distinguished by an auxiliary
\emph{symbol} in each slot. For two boxes, the first slot where their
symbols differ can test the pair or defer the test to a neighbor in a
sparse graph on the slots. A sequence of deferrals can lead to a slot
of our choice. Checking each deferral involves only two neighboring
slots, keeping the number of axes small.

To find such a pair in a crowded bin, we fix some slots and pass to a
subfamily maximizing a weighted density.
The weights ensure that the remaining slots are connected by short
paths and limit how concentrated their symbols can be. A sampling lemma
then supplies pairs that can separate only by passing a prescribed
test. These pairs suffice to bound the size of the family.

Now we describe our algorithmic contributions. 
Harmonic rounding charges an interval according to its length. Our
analysis also uses its position in an optimal packing, even though the
algorithm never learns that position. On one axis, move every endpoint by the
same random nondecreasing map. Separated intervals remain separated.
Some intervals collapse, while others expand enough to accommodate
several copies of their rounded lengths. Call the number of copies the
\emph{score}. If each interval has expected score at least $\sstar$,
independent maps on the $d$ axes give each box at least $\sstar^d$
copies in expectation.

The algorithm pools this space among boxes that agree on their rounded
large sides. It enumerates the possible arrangements of the resulting
cells, using volume to account for the tiny sides.
For knapsack, multiple copies of a box earn its profit only once.
A second-moment bound controls the resulting loss. We also reserve
strips of the bin to stack thin boxes along different axes.

One way to specify the map is to distribute a unit of mass along
the axis and send each point to the cumulative mass up to that point.
An interval then receives space equal to its mass. With at most three
atoms we can guarantee expected scores arbitrarily close to $5/8$,
giving a base of $8/5$, already below the harmonic constant.

What limits this method? Split the unit interval into a short interval
at one end and its complement. Choose the shorter length so that
rounding strictly increases it. The two rounded intervals cannot both
fit, so if both have expected score above $1/2$, the shorter one must
sometimes hold at least two copies. Requiring extra copies at both ends
restricts the space available in the middle. Counting these losses
gives an upper bound of $19/29$. The equality conditions suggest how to
distribute mass among $29$ measures to approach this bound.

The two proofs are independent. Table~\ref{tab:bounds} summarizes
the bounds obtained at each stage.
Section~\ref{sec:construction} proves the simpler hardness bound, and
Appendix~\ref{sec:sharp} reduces the number of axes per slot to prove
Theorem~\ref{thm:hard}. Section~\ref{sec:alg} develops the algorithms
using three atoms, and Appendix~\ref{sec:interval} sharpens the score
to prove Theorem~\ref{thm:alg}.

\section{Notation and preliminaries}\label{sec:prelim}

Write $[n]=\{1,\ldots,n\}$ and use binary logarithms unless we write
$\ln$. Box $b$ has side lengths $\ell_{b,j}\in(0,1]$ for $j\in[d]$,
volume $\vol(b)=\prod_{j=1}^d\ell_{b,j}$ and, in knapsack, profit
$p_b\ge0$. A set of boxes \emph{fits} in an axis-parallel region if
translations place them inside it with pairwise disjoint interiors.
A bin is the region $[0,1]^d$.

For bin packing, an algorithm has asymptotic ratio $r$ if it uses at
most $r\OPT+O(1)$ bins, where $\OPT$ is the minimum number of bins.
For knapsack, a ratio of $r$ means that the algorithm packs boxes of
profit at least $\OPT/r$ in one bin, where $\OPT$ is the maximum
attainable profit. We fix the dimension and accuracy parameters.
Additive constants may depend on these parameters. All numerical
inputs are rational, and we measure running time in the binary input
length.

\begin{lemma}[Packing few boxes]\label{lem:few}
For fixed $d$ and $k$, one can decide in polynomial time whether $k$
given boxes fit in a given region and, if so, construct a packing.
\end{lemma}
\begin{proof}
For each pair choose a separating axis and an order along that axis.
Try all $(2d)^{\binom{k}{2}}$ choices. On each axis, draw an arc
from the earlier to the later box of every pair assigned to that axis.
Reject the choice if any of these graphs has a directed cycle.

Otherwise, process each graph in topological order. Start the projection
of each box at the largest right endpoint of its predecessors, or at
the left boundary of the region if it has none. By induction, every
projection starts as far left as the chosen orders allow. Thus a choice
is feasible exactly when all projections stay within the region.
\end{proof}

\subsection{The coloring gap}

For a graph with at least one edge, a \emph{record} consists of an edge
and an assignment of distinct colors from $\{1,2,3\}$ to its endpoints.
There are six records per edge and $N$ records in all. A set of records
is \emph{compatible} if any two of them agree on every common vertex.

\begin{lemma}[Coloring gap]\label{lem:color}
There is an absolute constant $\alpha<1/6$ such that it is NP-hard to
distinguish the following two cases for a given graph with at least one
edge.
\begin{itemize}
\item \textnormal{\YES:} The records can be partitioned into six compatible sets.
\item \textnormal{\NO:} Every compatible set contains at most $\alpha N$ records.
\end{itemize}
\end{lemma}
\begin{proof}
By Guruswami and Sinop~\cite[Theorem 2.1 and Remark 2.6]{GS}, there is
an absolute constant $\dcol>0$ such that it is NP-hard to distinguish a
3-colorable graph from one in which every 3-coloring leaves at least a
$\dcol$ fraction of the edges monochromatic. Put $\alpha=(1-\dcol)/6$.

Given a proper 3-coloring, group the records by the permutation of its
colors with which they agree. Each record determines a unique
permutation, since it specifies the images of two distinct colors.
The six groups are compatible.

Conversely, a compatible set extends to a coloring of the graph. It
contains at most one record per edge and none for a monochromatic edge.
In the second case its size is at most $(1-\dcol)N/6=\alpha N$.
\end{proof}

\subsection{Sampling a family of small sets}

We need a version of the spread lemma in which elements may have
different sampling rates. The proof adapts the planted-set argument of
Mossel, Niles-Weed, Sun and Zadik~\cite{MNSZ}.

A random subset $X$ of a finite ground set $E$ is \emph{spread with
factors $\kappa_e$} if
\[
   \Pr[U\subseteq X]\le\prod_{e\in U}\kappa_e
   \qquad\text{for every }U\subseteq E.
\]
Its support consists of the sets $A$ with $\Pr[X=A]>0$.
A \emph{sample at rates $s_e$} includes each $e\in E$ independently
with probability $\min\{1,s_e\}$. It \emph{covers} a set if it contains
that set.

\begin{lemma}[Sampling]\label{lem:sample}
Let $X$ be a random subset with $|X|\le m$ that is spread with factors
$\kappa_e$, where $m\ge1$ is an integer. Then a sample $W$ at rates
$2^{30}\kappa_e\log(2m)$ covers a set in the support of $X$ with
probability at least $9/10$.
The following refinements hold simultaneously.
\begin{enumerate}
\item Call some of the elements distinguished. If every set in the
support of $X$ contains at most $\mdist$ distinguished elements, where
$1\le\mdist\le m$, then the rates of the distinguished elements can be
lowered to $2^{30}\kappa_e\log(2\mdist)$.
\item Let $0\le\mres\le m$ be an integer. With probability at least
$1-2^{-\mres}/10$ over $W$, there is a random set $R$ with $|R|\le\mres$
that is spread with factors $2\kappa_e$. Every set $B$ in its support
has a \emph{witness}, a set $A$ in the support of $X$ with
$B\subseteq A\subseteq B\cup W$.
\end{enumerate}
\end{lemma}

\begin{proof}
The covering assertion follows from part~2 with $\mres=0$, since the
empty set then has a witness contained in $W$. We prove part~2 at the
rates of part~1.

Delete elements that never occur in $X$ and those included in $W$ with
certainty. This preserves the spread bounds. A witness in the reduced
support lifts to any of its preimages in the original support, since
$W$ contains every deleted element that can occur in $X$. We now have
$0<2^{28}\kappa_e<1$ for every remaining element.

We build a sample in rounds, halving the maximum set size at each
round. The successive size bounds are
$k=m,\lfloor m/2\rfloor,\lfloor m/4\rfloor,\ldots$ as long as $k>\mres$.
Round $k$ draws a fresh sample $W_k$ at rates $s_e=2^{28}\kappa_e$,
multiplied by $\min\{1,\mdist/k\}$ on distinguished elements. Write
$s(U)=\prod_{e\in U}s_e$.

Initially give each set $A$ weight $\omega(A)=\Pr[X=A]$. We maintain
three invariants at the start of round $k$.
\begin{itemize}
\item Every set of positive weight has at most $k$ elements, of which
at most $\mdist$ are distinguished.
\item The total weight of the sets containing a set $U$ is at most
$\prod_{e\in U}\kappa_e$.
\item Every set $A$ of positive weight has a witness, that is, a set in
the support of $X$ that contains $A$ and is covered by the union of $A$
and the earlier samples.
\end{itemize}
Update all weights simultaneously. For each $A$ of positive weight,
look for a set $A'$ of positive weight such that
\[
   A'\subseteq A\cup W_k\qquad\text{and}\qquad |A\cap A'|\le k/2.
\]
If one exists, choose any such $A'$ (possibly $A$ itself) and move
the weight of $A$ to $A\cap A'$. Otherwise discard it. Only subsets of
size at most $k/2$ receive weight, and moving weight to subsets cannot
increase the weight of sets containing any given $U$. The witness of
$A'$ serves for $A\cap A'$ as well, since $W_k$ covers $A'\setminus A$.
This proves all three invariants for the next round.

To bound the expected weight discarded in round $k$, condition on all
earlier rounds. For $W'\subseteq E$, call a set $A\subseteq W'$ of
positive weight \emph{bad for $W'$} if every set $A'\subseteq W'$ of positive weight meets $A$ in more
than $k/2$ elements. Put
\[
   Z=\sum_{A\text{ bad for }W_k}\frac{\omega(A)}{s(A)}.
\]
The round discards $A$ exactly when $A$ is bad for $A\cup W_k$. Since
$W_k$ conditioned on covering $A$ has the distribution of $A\cup W_k$,
the probability that $A$ is bad for $W_k$ equals $s(A)$ times the
probability that $A$ is discarded. Hence $\E Z$ is the expected
discarded weight.

Two sets $A,A'$ bad for the same $W_k$ meet in more than $k/2$
elements. The probability that $W_k$ covers both is
$s(A\cup A')$. Therefore
\[
   (\E Z)^2\le\E Z^2
      \le\sum_A\omega(A)
             \sum_{A'\colon|A\cap A'|>k/2}\frac{\omega(A')}{s(A\cap A')}.
\]
Fix $A$ and group the sets $A'$ by $U=A\cap A'$. By the second invariant
the sets $A'$ containing $U$ have total weight at most
$\prod_{e\in U}\kappa_e$, so the inner sum is at most
\[
 \sum_{\substack{U\subseteq A\\ |U|>k/2}}\ \prod_{e\in U}\frac{\kappa_e}{s_e}
 \ \le\ 2^k\cdot2^{-14k}\cdot\max\{1,k/\mdist\}^{\mdist}\ \le\ 2^{-12k}.
\]
Here $2^k$ bounds the number of subsets $U$ of $A$, each factor
$\kappa_e/s_e$ equals $2^{-28}$ except on the at most $\mdist$
distinguished elements of $A$, and $\max\{1,k/\mdist\}^{\mdist}\le2^k$
because $\log y\le y$ for $y\ge1$. The total weight is at most one, so
$\E Z\le2^{-6k}$.

The expected weight discarded in all rounds is at most
$\sum_{k>\mres}2^{-6k}=2^{-6\mres}/63$. By Markov's inequality, more than
half of the weight is discarded with probability at most
$(2/63)2^{-6\mres}<2^{-\mres}/10$. In the other case, normalize the
surviving weight to a probability distribution and let $R$ be a random
set drawn from it. After the last round every set of positive weight has
at most $\mres$ elements and a witness. Normalizing multiplies the
weights by at most two, which is at most $2^{|U|}$ for every nonempty
$U$, so $R$ is spread with factors $2\kappa_e$.

It remains to compare the rates. The union of the samples $W_k$ is a
sample whose rates are at most the sums of the rates of the rounds, and
enlarging a sample preserves all witnesses. There are at most $\log(2m)$
rounds. On a distinguished element the multipliers of the rounds with
$k>\mdist$ sum to at most two, because $k$ at least doubles from one
such round to the previous one, and at most $\log(2\mdist)$ rounds have
$k\le\mdist$. Since $2+\log(2\mdist)\le4\log(2\mdist)$, the rates in the
statement dominate the rates of the union.
\end{proof}

\section{Hardness of approximation}\label{sec:construction}

Consider a graph with $N$ records as in Lemma~\ref{lem:color}. If we
could require compatibility in each of $t$ slots, the coloring gap
would amplify immediately. In the \YES\ case, taking the $t$-fold
product of the partition into six compatible sets splits the $N^t$
tuples into $6^t$ families. In the \NO\ case, any family with pairwise
compatible records in every slot has size at most $(\alpha N)^t$.

The difficulty is that an axis belonging to one slot may separate two
boxes whose records conflict in another. We give each tuple many boxes.
In a crowded bin, we fix some slots and find, for any remaining slot,
two boxes that only a prescribed test at that slot can separate. We
first show how to count boxes under this weaker condition.

Fix constants $\gamma$ and $\beta$ satisfying
\[
     \alpha<\gamma<1/6,\qquad 0<\beta<\min\{1/4,\gamma-\alpha\},
\]
where $\alpha$ is as in Lemma~\ref{lem:color}. We take $t$ sufficiently
large, independently of the graph.

\subsection{Boxes, tests and a counting lemma}\label{sec:tests}

Let $\Sigma$ and $\cW$ be finite linearly ordered sets of \emph{symbols}
and \emph{words}, respectively. Both depend only on $t$ and will be
specified in Sections~\ref{sec:rule} and~\ref{sec:geometry}. Number the
records from $1$ to $N$. We introduce one box for each choice of
\[
   \underbrace{\sigma\in\Sigma^t}_{\text{type}},\qquad
   \underbrace{k\in[N]}_{\text{copy number}},\qquad
   \underbrace{\chi\in[N]^t}_{\text{records}},\qquad
   \underbrace{w\in\cW^t}_{\text{words}} .
\]
Each \emph{slot} $i\in[t]$ carries a symbol $\sigma_i$, a record
$\chi_i$ and a word $w_i$ (Figure~\ref{fig:index}). The copy number
ensures that the bin packing optimum grows with $N$. Our goal is to
pack all boxes into $N6^t$ bins in the \YES\ case and to bound the
number of boxes in any one bin by $2(\gamma|\Sigma|N|\cW|)^t$ in the
\NO\ case.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.52cm,y=.6cm,font=\small,
   cell/.style={draw=slate!80,line width=.5pt},
   hot/.style={draw=sea,fill=sea!10,line width=.8pt}]
\draw[cell,fill=deepblue!7] (-1.25,0) rectangle (-.25,3);
\node at (-.75,1.5) {$k$};
\node[above,text=slate] at (-.75,3.05) {copy};
\foreach \j/\lab/\sub in {1/1/1,2/\cdots/,3/{i-1}/{i-1},4/i/i,5/{i+1}/{i+1},6/\cdots/,7/t/t} {
  \ifnum\j=4 \draw[hot] (\j-1,0) rectangle (\j,3);
  \else \draw[cell] (\j-1,0) rectangle (\j,3);\fi
  \draw[cell] (\j-1,1)--(\j,1);
  \draw[cell] (\j-1,2)--(\j,2);
  \node[above,text=slate] at (\j-.5,3.05) {$\lab$};
}
\foreach \j/\sub in {1/1,3/{i-1},4/i,5/{i+1},7/t} {
  \node at (\j-.5,2.5) {$\sigma_{\sub}$};
  \node at (\j-.5,1.5) {$\chi_{\sub}$};
  \node at (\j-.5,.5) {$w_{\sub}$};
}
\foreach \j in {2,6} \foreach \y in {.5,1.5,2.5} \node at (\j-.5,\y) {$\cdots$};
\node[anchor=west] at (7.12,2.5) {symbols (type $\sigma$)};
\node[anchor=west] at (7.12,1.5) {records $\chi$};
\node[anchor=west] at (7.12,.5) {words $w$};
\node[above,text=slate] at (3.5,3.75) {slot};
% the list at slot i
\draw[rust,line width=.9pt,-{Stealth[length=5pt]}]
   (-.75,-.25) -- (-.75,-.95) -- (4.5,-.95) -- (4.5,-.3);
\draw[rust,line width=.9pt,-{Stealth[length=5pt]}] (4.75,-.45) -- (6.55,-.45);
\draw[rust,line width=.9pt,-{Stealth[length=5pt]},
   preaction={draw=white,line width=3pt}]
   (6.75,-.25) -- (6.75,-1.5) -- (.5,-1.5) -- (.5,-.3);
\draw[rust,line width=.9pt,-{Stealth[length=5pt]}] (.75,-.45) -- (2.75,-.45);
\node[text=rust,anchor=west] at (7.12,-.95) {list at slot $i$};
\end{tikzpicture}
\caption{The index of a box. The arrows trace the list used by the
order tests at slot $i$. It starts with the copy number and reads the
other slots in the order $i+1,\ldots,t,1,\ldots,i-1$.}
\label{fig:index}
\end{figure}

At each slot $i$ we use eight \emph{tests} on an ordered pair of
boxes, the \emph{sender} and the \emph{receiver}. A test passes if at
least one of two \emph{comparisons} holds. Each comparison has the form
$x\le y$ or $x<y$ in a finite linear order, where the sender supplies
$x$ and the receiver supplies $y$.

\smallskip
\noindent\textit{Color tests.}
For each ordered pair $(c,c')$ of distinct colors, compare the vertex
colored $c$ by the sender's record at $i$ with the vertex colored $c'$
by the receiver's record at $i$. Each record uses each color at most
once. For a missing color use a dummy vertex, distinct for sender and
receiver. Fix an order on the vertices and the two dummies. The two
comparisons ask whether the sender's vertex precedes or follows the
receiver's, using the reverse order for the second comparison. Thus
the test fails precisely when the two records assign
$c$ and $c'$ to the same vertex. All six color tests pass exactly when
the records are compatible. Designate one color test as the
\emph{default test}.

\smallskip
\noindent\textit{Order tests.}
The two remaining tests compare the \emph{lists} of the boxes at $i$.
The list of a box is
\[
  \big(k,\ \sigma_{i+1},\chi_{i+1},w_{i+1},\ \ldots,\
                  \sigma_{i+t-1},\chi_{i+t-1},w_{i+t-1}\big),
\]
with indices modulo $t$. Apart from the \emph{symbol entries}, all
entries are \emph{data entries}. Compare the lists lexicographically.
In the \emph{ascending order test}, use the given orders on data
entries. In the \emph{descending order test}, reverse them. Each test
passes if the sender's list is at most the receiver's in either of the
two orders obtained by keeping or reversing the order on symbols.

Both tests pass if the lists agree or first differ in a symbol.
If they first differ in a data entry, only one passes, the ascending
test if the sender's entry is smaller and the descending test otherwise.
Thus passing both tests forces agreement on the copy number and on
the records and words following $i$ up to the next symbol difference,
or throughout the list if the symbols agree.

\smallskip
\noindent\textit{Queries.}
Let $\cB$ be a nonempty family of boxes and let $S$ be a nonempty set
of \emph{free} slots. The other slots are \emph{fixed}, meaning that
all boxes in $\cB$ have the same symbol at each such slot.
A \emph{key} is the copy number or a pair $(\chi_j,w_j)$ for a fixed
slot $j$. It is \emph{prescribed} if all boxes in $\cB$ agree on it.

A \emph{query} at $i\in S$ specifies two possibly overlapping
subfamilies $\cA,\cA'\subseteq\cB$, each of size at least
$\beta|\cB|$, and one test at $i$ for each direction between them.
The family $\cB$ \emph{answers} the query if, in at least one direction,
we can choose a type from the sending subfamily and a type from the
receiving subfamily such that \emph{every} pair of boxes of these
respective types in the two subfamilies passes the specified test.

\begin{lemma}[Counting]\label{lem:count}
Suppose that $\cB$ answers every query at every free slot.
\begin{enumerate}
\item If some key is not prescribed, then more than half of the boxes of
$\cB$ form a subfamily in which at least one more key is prescribed.
\item If all keys are prescribed and $\cT$ is a set that contains the
types of all boxes of $\cB$, then
$|\cB|\le|\cT|\,\bigl((\alpha+\beta)N|\cW|\bigr)^{|S|}$
in the \textnormal{\NO} case.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first part, sort the boxes by copy number if it is not
prescribed, and take any $i\in S$. Otherwise, choose a maximal cyclic
run of fixed slots containing an unprescribed key. Sort by the tuple
of keys along this run and take $i$ to be the free slot immediately
preceding it. In either case, the lists at $i$ of boxes with distinct
sorting values first differ in a data entry, in the order of those
values.

Suppose a cut between consecutive values leaves at least $\beta|\cB|$
boxes on each side. Query the descending test from the lower side to
the upper and the ascending test in reverse. Every pair fails in both
directions, a contradiction. Take the least value for which the
cumulative count reaches $\beta|\cB|$. Fewer than $\beta|\cB|$ boxes
lie strictly below it and fewer than $\beta|\cB|$ strictly above it.
The boxes with this value prescribe at least one more key and form
more than half of $\cB$, since $1-2\beta>1/2$.

For the second part, let $R_i(\sigma)$ be the set of records at a free
slot $i$ among boxes of type $\sigma$ in $\cB$. Draw a box uniformly
from $\cB$ and let $\sigma$ be its type. Call a record \emph{frequent}
at $i$ if it belongs to $R_i(\sigma)$ with probability at least $\beta$.

Any two frequent records at $i$ are compatible. Otherwise, let them
assign different colors $c,c'$ to the same vertex. For each record
take \emph{all} boxes of each type that realizes it at $i$. Both
subfamilies have size at least $\beta|\cB|$. Query the color test
$(c,c')$ in the forward direction and $(c',c)$ in reverse. For every
choice of types, the boxes realizing the two records witness failure
in both directions, contradicting the query hypothesis.

In the \NO\ case at most $\alpha N$ records are frequent at $i$.
Summing the membership probabilities over all records yields
$\E|R_i(\sigma)|\le(\alpha+\beta)N$. Since all keys are prescribed,
at most $|\cW|^{|S|}\prod_{i\in S}|R_i(\sigma)|$ boxes have type
$\sigma$. By the entropy chain rule, the entropy of the uniform box
is the entropy of its type plus its conditional entropy given that
type. Bounding both by the logarithms of the corresponding support
sizes and applying concavity gives
\[
\begin{aligned}
 \log|\cB|
 &\le \log|\cT|+|S|\log|\cW|
             +\sum_{i\in S}\E\log |R_i(\sigma)|\\
 &\le \log|\cT|+|S|\log\bigl((\alpha+\beta)N|\cW|\bigr).
\end{aligned}
\]
This bound requires no independence between slots.
\end{proof}

\subsection{Symbols and the tests they enable}\label{sec:rule}

The types of two boxes determine which tests they \emph{enable}. We
need two properties. Every pair of distinct types must enable a test
so that we can separate boxes in the \YES\ packing. To answer a query,
we need a pair that enables just one test, of our choice, at the
requested slot.

We start at the first slot where the types differ. This slot can
\emph{defer} the test to a neighbor, which may defer it again. Each
slot receiving a deferral must name its predecessor. A path from the
first slot therefore cannot cycle, and we can check each deferral by
inspecting only two neighboring slots. We choose the neighbors using
a sparse expander.

\begin{lemma}[Slot graph]\label{lem:graph}
Let $\Delta=32$ and $\cexp=1/4$. For all sufficiently large $t$ there is
a graph $\Gamma$ on the vertex set $[t]$ with maximum degree at most
$\Delta$ such that $|\partial U|\ge\cexp|U|$ for every set $U$ of at
most $t/2$ vertices. Here $\partial U$ denotes the set of edges with
exactly one endpoint in $U$.
\end{lemma}
\begin{proof}
Join each vertex to its images under $16$ independent uniform
permutations of $[t]$, discard loops and ignore repeated edges. If some
set $U$ of $j\le t/2$ vertices has $|\partial U|<j/4$, then $U$ and all
its images lie in a common set of $\lfloor5j/4\rfloor$ vertices. The
probability that such sets exist is at most
\[
  \binom tj\binom t{\lfloor5j/4\rfloor}\Bigl(\frac{5j}{4t}\Bigr)^{16j}
       \le\Bigl[\Bigl(\frac{et}{j}\Bigr)^{9/4}
                \Bigl(\frac{5j}{4t}\Bigr)^{16}\Bigr]^j<4^{-j}.
\]
Summing over $j$ shows that the random graph has the required property
with positive probability.
\end{proof}

Fix such a graph $\Gamma$. At each slot, number the incident edges,
padding the list to length $\Delta$ by repetitions. The positions in
the list are the \emph{ports} of the slot, each leading to a neighbor.
Fix two constants depending only on $\gamma$,
\begin{equation}\label{eq:constants}
   \lambda>\frac{2(\log(4/\gamma)+1)}{\cexp}
   \qquad\text{and}\qquad
   \Cfix=\log(4/\gamma)+1+\lambda\Delta .
\end{equation}

Let $H$ be the smallest power of two with $H\ge\log t$, and put
\[
        G=H^4,\qquad q=G^2 .
\]
Over the field $\F_G$ of order $G$, define the symbol set
\[
   \Sigma=\{(c,T,v): c\in[q],\ T\colon[q]\to[G],\ v\in\F_G^H\}.
\]
We call $c$ the \emph{control}, $T$ the \emph{table} and $v$ the
\emph{vector}. A table has an \emph{entry} at each \emph{index}
in $[q]$. Thus $|\Sigma|=qG^qG^H$. Write $(c_i,T_i,v_i)$ for the
symbol of a type at slot $i$.

The \emph{guard} $g_i$ at slot $i$ is a linear form in the coordinates
of $v_1,\ldots,v_{i-1}$ over $\F_G$. We also call its value on a type
the guard of that type at $i$. The guards agree at the first slot
where two types differ. We use this agreement to start a path of
deferrals. To prevent further starts, we will need unequal guards at
the other free slots. The next lemma gives the independence we need.
Restricting a form to a set $J$ of slots sets all its coefficients
outside $J$ to zero.

\begin{lemma}[Guards]\label{lem:guards}
Let $m\ge1$ be an integer. For all sufficiently large $t$ there are linear
forms $g_1,\ldots,g_t$, where $g_i$ involves only the coordinates of
$v_1,\ldots,v_{i-1}$, with the following property. For every slot $i$,
every nonempty set $J$ of slots before $i$ and every set $J'$ of at most
$m|J|$ slots before $i$, the restriction of $g_i$ to $J$ is not a linear
combination of the restrictions to $J$ of the forms $g_k$ with $k\in J'$.
\end{lemma}
\begin{proof}
Choose the forms in the order $g_1,\ldots,g_t$, each with independent
uniform coefficients. For a fixed set $J$ of $j$ slots the restriction
of $g_i$ to $J$ is uniform on a space of size $G^{Hj}$. There are at most
$t^j$ sets $J$ of size $j$, and at most $(1+tG)^{mj}$ linear
combinations of at most $mj$ earlier forms. Hence the choice of $g_i$
violates the property with probability at most
\[
                  \sum_{j=1}^t t^j(1+tG)^{mj}G^{-Hj}=o(1),
\]
since $H\ge\log t$ and $G\to\infty$. Thus a suitable choice of $g_i$
exists for any preceding forms.
\end{proof}

We fix guards as in Lemma~\ref{lem:guards} for $m=\lceil\Cfix\rceil+1$.

A \emph{label} gives two instructions. Its \emph{predecessor} is a
port or the word \emph{root}, and its \emph{successor} is a port or
one of the eight tests. Identify the
$\nlab=(\Delta+1)(\Delta+8)$ labels with the first $\nlab$ elements
of $[G]$ and call the remaining elements \emph{blank}. Each entry of
a uniform table takes any specified label with probability $1/G$,
independently of the other entries.

Consider a sending and a receiving type with different controls at
slot $i$. Look up the sender's control in the receiver's table at $i$
(Figure~\ref{fig:path}). If the entry is a label, the ordered pair
has a \emph{mark} with this label at $i$. A \emph{root mark} has
predecessor root. A mark \emph{ends} at $i$ if its successor is a
test. Otherwise it \emph{points to} the neighbor $j$ specified by
its successor. It \emph{defers} to $j$ if the same ordered pair has
a mark at $j$ whose predecessor leads back to $i$.

Fix an encoding of the table and vector of a symbol in
$\nbit=(q+H)\log G$ bits. The following rules determine the tests
enabled at $i$ in the given direction.
\begin{itemize}
\item \emph{Marks.} A mark ending at $i$ enables its successor test.
A mark pointing to a neighbor enables the default test if it fails
to defer.
\item \emph{Guards.} If the guards agree and the sending type has
the smaller control, enable the default test unless the pair has a
root mark at $i$.
\item \emph{Bits.} If the controls agree, enable the default test
whenever some bit of the encoding is zero for the sending type and
one for the receiving type.
\end{itemize}
No other tests are enabled. In particular, equal symbols enable
nothing, and a deferring mark contributes no test of its own. For an
unordered pair of types we consider the tests enabled in either
direction.

\begin{lemma}[Deferral path]\label{lem:path}
The rules have the following properties.\nopagebreak
\begin{enumerate}
\item Any two distinct types enable at least one test.
\item Let $S$ be a nonempty set of slots. Suppose two types have equal
symbols outside $S$, different controls throughout $S$ and different
guards throughout $S\setminus\{\min S\}$. Order them so that the
sender has the smaller control at $\min S$. Suppose their marks in
this direction form a simple path in $\Gamma$ from $\min S$ to $i$,
with one mark per path slot and none elsewhere. The first mark is
a root mark and the last mark ends at $i$. For every
consecutive pair of slots on the path, the successor at the first
points to the second and the predecessor at the second points back.
If there are no marks in reverse, the only test enabled in either
direction is the final mark's successor at $i$, in the forward
direction.
\end{enumerate}
\end{lemma}
\begin{proof}
At the first slot where the types differ, their guards agree. If
their controls agree as well, some bit differs and enables the default
test in one direction. Otherwise take the type with the smaller control
as sender. The guard rule enables the default test unless there is a
root mark. Starting there, follow the deferrals. No slot can repeat.
The root has no predecessor port, and a first repetition of any other
slot would require its predecessor port to lead to two different slots.
Thus we reach a mark that enables its successor or the default test.

For the second part, nothing is enabled outside $S$, and the bit rule
never applies in $S$. Within $S$ the guards agree only at $\min S$.
There the root mark suppresses the guard rule in the forward direction,
and the order of the controls excludes the reverse. Every mark except
the last defers, proving the claim.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    cellb/.style={draw=slate!80,line width=.5pt,minimum height=17pt,inner sep=0pt},
    go/.style={draw=rust,-{Stealth[length=5pt]},line width=.9pt}]
\node[anchor=east] at (-.2,1.5) {sending type, slot $i$};
\node[cellb,draw=rust,fill=rust!10,minimum width=1.1cm,line width=.8pt] (sc) at (.55,1.5) {$c_i$};
\node[cellb,minimum width=1.6cm] at (1.9,1.5) {$T_i$};
\node[cellb,minimum width=1.1cm] at (3.25,1.5) {$v_i$};
\node[anchor=east] at (-.2,0) {receiving type, slot $i$};
\node[cellb,minimum width=1.1cm] at (.55,0) {$c'_i$};
\foreach \k in {0,...,8}
   \node[cellb,minimum width=.62cm] (e\k) at (1.41+.62*\k,0) {};
\node[cellb,minimum width=.62cm,draw=rust,fill=rust!10,line width=.8pt] (hit) at (1.41+.62*5,0) {};
\node[cellb,minimum width=1.1cm] at (7.23,0) {$v'_i$};
\draw[decorate,decoration={brace,mirror,amplitude=4pt},slate]
    (1.12,-.38)--(6.66,-.38) node[midway,below=5pt,text=black] {table $T'_i$ with indices $1,\ldots,q$};
\draw[go] (sc.south) .. controls +(0,-.75) and +(0,.85) .. (hit.north);
\node[anchor=west,text=rust] at (4.75,.92) {$T'_i(c_i)$ gives a mark if it is a label};
\node at (3.6,-1.45) {(a)};
\end{tikzpicture}

\medskip
\begin{minipage}{.53\linewidth}
\centering
\begin{tikzpicture}[x=1.13cm,y=1cm,font=\small,
    slot/.style={circle,minimum size=17pt,inner sep=0pt,draw=slate!65},
    active/.style={slot,draw=sea,fill=sea!9,line width=.8pt},
    go/.style={draw=sea,-{Stealth[length=5pt]},line width=1pt}]
\draw[slate!40] (1,0)--(7,0);
\foreach \i in {1,4,6} \node[slot,fill=white,text=slate] at (\i,0) {$\i$};
\node[active] (two) at (2,0) {$2$};
\node[active] (seven) at (7,0) {$7$};
\node[slot,fill=white,dashed,draw=sea] at (5,0) {$5$};
\node[slot,draw=rust,fill=rust!9,line width=.9pt] (three) at (3,0) {$3$};
\draw[go] (two.north) .. controls +(0,1.05) and +(0,1.05) ..
     node[midway,above,inner sep=2pt]{first deferral} (seven.north);
\draw[go] (seven.south) .. controls +(0,-1.05) and +(0,-1.05) ..
     node[midway,below,inner sep=2pt]{second deferral} (three.south);
\node[below=3pt,text=sea] at (two.south) {root};
\node[above=2pt,text=rust] at (three.north) {$\mathsf m$};
\node at (4,-1.75) {(b)};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.46\linewidth}
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cll@{}}
\toprule
Slot & Label of the mark & Effect\\
\midrule
$2$ & $(\text{root},7)$ & Defers to $7$\\
$3$ & $(7,\mathsf m)$ & Enables test $\mathsf m$\\
$5$ & Blank entry & No mark\\
$7$ & $(2,3)$ & Defers to $3$\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{(a) The sender's control selects an entry in the receiver's
table. (b) A deferral path with $S=\{2,3,5,7\}$ in
Lemma~\ref{lem:path}. The first difference is at slot~$2$, but only
test $\mathsf m$ at slot~$3$ is enabled. The labels show neighbors
in place of port numbers.}\label{fig:path}
\end{figure}

\subsection{From tests to side lengths}\label{sec:geometry}

Each axis belongs to one slot. A box either \emph{owns} the axis or
is a \emph{nonowner}, according to its symbol at that slot.

A \emph{comparison axis} implements one comparison, with the owner as
sender and the nonowner as receiver. Rank the values in the order of
the comparison, starting at one, and let $\nrank$ be the largest
number of possible values in any comparison. For a strict comparison,
decrease the receiver's rank by one. The comparison now reads
$r\le r'$, where $r\in[\nrank]$ and $r'\in\{0,\ldots,\nrank\}$
are the sender's and receiver's ranks. For $0<\delta\le1/10$, give
the owner and nonowner respective lengths
\[
 \frac12-\delta+\delta\,\frac{r}{\nrank+1}
 \qquad\text{and}\qquad
 \frac12+\delta-\delta\,\frac{r'}{\nrank+1}.
\]
These lengths sum to at most one exactly when $r\le r'$
(Figure~\ref{fig:axes}). We can make a box \emph{inactive} by giving
it rank $\nrank+1$ if it owns the axis and rank $0$ otherwise.
An owner and a nonowner can then be separated only if both are
\emph{active} and the comparison holds. Owner lengths lie in
$(1/3,1/2]$, whereas nonowner lengths exceed $1/2$, so two nonowners
can never be separated on this axis.

Each slot also has $q$ \emph{stacking axes}, one per control. A box
with control $c$ owns the axis of $c$ and has length $1/N$ on it.
On every other stacking axis of the slot it has length one.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=4.3cm,y=1cm,font=\small,
   own/.style={draw=sea,fill=sea!18,line width=.6pt},
   non/.style={draw=deepblue,fill=deepblue!12,line width=.6pt},
   ax/.style={draw=slate,line width=.6pt}]
% (a)
\draw[own] (0,.15) rectangle (.43,.6) node[midway] {owner};
\draw[non] (.48,.15) rectangle (1,.6) node[midway] {nonowner};
\draw[ax] (0,0)--(1,0);
\foreach \x/\l in {0/0,.5/{1/2},1/1} {\draw[ax] (\x,-.06)--(\x,.06); \node[below] at (\x,-.06) {$\l$};}
\node at (.5,1.0) {$r\le r'$};
\node at (.5,-.95) {(a)};
% (b)
\begin{scope}[shift={(1.22,0)}]
\draw[own] (0,.15) rectangle (.47,.6);
\draw[non] (.41,.15) rectangle (1,.6);
\draw[draw=rust,pattern=north east lines,pattern color=rust,line width=.6pt] (.41,.15) rectangle (.47,.6);
\node at (.2,.375) {owner};
\node at (.74,.375) {nonowner};
\draw[ax] (0,0)--(1,0);
\foreach \x/\l in {0/0,.5/{1/2},1/1} {\draw[ax] (\x,-.06)--(\x,.06); \node[below] at (\x,-.06) {$\l$};}
\node at (.5,1.0) {$r>r'$};
\node at (.5,-.95) {(b)};
\end{scope}
% (c)
\begin{scope}[shift={(2.44,0)}]
\draw[non] (0,.72) rectangle (1,1.17) node[midway] {nonowner};
\foreach \k in {0,...,7} \draw[slate!45,line width=.4pt] (\k/8,.15) rectangle (\k/8+.125,.6);
\draw[own] (.375,.15) rectangle (.5,.6);
\draw[ax] (0,0)--(1,0);
\foreach \x/\l in {0/0,1/1} {\draw[ax] (\x,-.06)--(\x,.06); \node[below] at (\x,-.06) {$\l$};}
\draw[decorate,decoration={brace,mirror,amplitude=3pt},slate] (.375,-.1)--(.5,-.1)
    node[midway,below=4pt,text=black] {$1/N$};
\node at (.5,-.95) {(c)};
\end{scope}
\end{tikzpicture}
\caption{(a,b) An owner and a nonowner fit side by side on a
comparison axis exactly when $r\le r'$. Inactivity forces $r>r'$.
(c) On a stacking axis, the \YES\ packing places an owner in the
interval indexed by its record. A nonowner spans the axis.}
\label{fig:axes}
\end{figure}

Group the comparison axes into \emph{blocks}, each implementing one
test. Since a box must compute its lengths from its own index, the
block name supplies the information a receiver needs about a sender.

Table~\ref{tab:blocks} lists the blocks at slot $i$ for each control
$c\in[q]$. A box with control $c$ at $i$ owns the guard, terminal
and link blocks of $c$. For a nonowner, \emph{its entry} means
$T_i(c)$. If this entry is a label, it gives the mark at $i$ from
any owner to this nonowner. A link block specifies a port leading to
$j$ and the control $c'$ of an active owner at $j$. Thus a nonowner
can check whether a mark pointing along this port defers. It does so
exactly when $c_j\ne c'$ and $T_j(c')$ is a label whose predecessor
leads to $i$. A bit block specifies a bit position and value. A box
owns it if its control at $i$ is $c$ and its encoding there has the
specified bit.

\begin{table}[htb]
\centering
\caption{The blocks of slot $i$ for one control $c$. A box is inactive
in a block unless the table says otherwise.}\label{tab:blocks}
\smallskip
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.5cm}p{1.2cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{6.5cm}@{}}
\toprule
Blocks & Test & Owner is active if & Nonowner is active if\\
\midrule
Guard block for each $y\in\F_G$ & default & its guard at $i$ is $y$ &
its guard at $i$ is $y$, its control at $i$ exceeds $c$, and its entry is
blank or has a port as predecessor\\
Terminal block for each test $\mathsf m$ & $\mathsf m$ & always &
its entry is a label with successor $\mathsf m$\\
Link block for each port of $i$ and each $c'\in[q]$ & default &
its control at $j$ is $c'$ &
its entry is a label whose successor is this port, and the mark at $i$
does not defer\\
Bit block for each position and bit zero & default & always &
its control at $i$ is $c$\\
Bit block for each position and bit one & default & never & never\\
\bottomrule
\end{tabular}
\end{table}

By Table~\ref{tab:blocks} and the rules of Section~\ref{sec:rule},
an ordered pair of types enables a test at $i$ exactly when some block
at $i$ implements the test with the sending type as active owner and
the receiving type as active nonowner. The inactive blocks for bit one
ensure that every symbol owns the same number of blocks,
\[
      \nblk=G+8+\Delta q+\nbit .
\]

Each block has two \emph{groups}, one per comparison. A group
repeats its comparison on $\nax=\lceil\log(4\nblk)\rceil$ axes.
Thus a box owns $\nown=2\nax\nblk$ comparison axes per slot. Order
these axes for each symbol, keeping each group consecutive. Let $\cW$
consist of all binary strings of length $\nown$, one bit per owned
comparison axis, with at least one zero in each group of $\nax$ bits.
Order $\cW$ arbitrarily. The bits specify
which end of each axis the box touches in the \YES\ packing. A
uniform random string has a group of all ones with probability at most
$2\nblk 2^{-\nax}\le1/2$, so
\begin{equation}\label{eq:words}
          2^{\nown}\le2|\cW| .
\end{equation}
A slot has $q$ stacking axes and at most $2q\nblk$ blocks, counting the
bit blocks for both bit values. The number $\dcore$ of axes of the
construction therefore satisfies
\begin{equation}\label{eq:dim}
       \dcore\le t(q+4\nax q\nblk)=O(tq^2\log^2 G)=t(\log t)^{O(1)}.
\end{equation}
On all comparison axes we use the lengths defined above with
$\delta=1/(10\dcore)$. Table~\ref{tab:params} collects the parameters.

\begin{table}[htb]
\centering
\caption{Parameters of the construction with $t$ slots.}\label{tab:params}
\smallskip
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Value & Meaning\\
\midrule
$\alpha$ & Lemma~\ref{lem:color} & upper bound on the compatible fraction in the \NO\ case\\
$\gamma,\beta$ & $\alpha<\gamma<1/6$, $0<\beta<\min\{1/4,\gamma-\alpha\}$ & target fraction per slot and slack\\
$\Delta,\cexp$ & $32$, $1/4$ & maximum degree and expansion of the slot graph $\Gamma$\\
$\lambda,\Cfix$ & see \eqref{eq:constants} & constants that depend only on $\gamma$\\
\midrule
$H$ & least power of two $\ge\log t$ & length of a vector\\
$G$ & $H^4$ & number of guard values and of values of a table entry\\
$q$ & $G^2$ & number of controls and of indices of a table\\
$\nlab$ & $(\Delta+1)(\Delta+8)$ & number of labels\\
$\nbit$ & $(q+H)\log G$ & bits that encode a table and a vector\\
$\nblk$ & $G+8+\Delta q+\nbit$ & blocks owned by a symbol\\
$\nax$ & $\lceil\log(4\nblk)\rceil$ & axes in a group\\
$\nown$ & $2\nax\nblk$ & comparison axes owned at a slot, length of a word\\
$\dcore$ & at most $t(q+4\nax q\nblk)$ & number of axes\\
$\delta$ & $1/(10\dcore)$ & range of the comparison lengths around $1/2$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Separation needs a test]\label{lem:geo}
Let two boxes in one bin have equal symbols outside a set $S$ of slots
and different controls in every slot of $S$. Suppose that on every axis
that both boxes own, their projections have a common interior point.
Then the two types enable a test at a slot of $S$ that passes for the
two boxes.
\end{lemma}
\begin{proof}
Take a separating axis. It cannot be at a slot outside $S$, where
the boxes own the same axes. They overlap on shared axes by hypothesis
and on all others there because two nonowners cannot be separated.
Within $S$ no axis has two owners, and a stacking axis cannot separate
an owner from a nonowner. Thus the separating axis is a comparison
axis with one active owner and one active nonowner. Its comparison
holds, so the test of its block is enabled and passes.
\end{proof}

\begin{lemma}[\YES\ packing]\label{lem:yes}
In the \textnormal{\YES} case all boxes can be packed into $N6^t$ bins.
\end{lemma}
\begin{proof}
Partition the records into six compatible sets. Group boxes by copy
number and by the set containing their record in each slot, using
one bin per group. On the stacking axis it owns at $i$, a box occupies
interval $\chi_i$ of $N$ equal intervals. On each comparison axis
it touches the right end of the bin, except that an owner whose
corresponding word bit is zero touches the left end.

Consider two distinct boxes in one bin. At any slot where their symbols
agree, different records separate them on the shared stacking axis,
and different words put them at opposite ends of a shared comparison
axis, where both lengths are at most $1/2$.

Suppose neither happens. Since the copy numbers agree, the types must
differ. All color tests pass by compatibility, and both order tests
pass at every slot since the lists can first differ only in a symbol.
By Lemma~\ref{lem:path} some test is enabled. Choose a block implementing
it with the sender as active owner and the receiver as active nonowner.
In the group of a passing comparison, the sender's word has a zero.
On this axis the boxes lie at opposite ends and their lengths sum to
at most one.
\end{proof}

\subsection{Choosing a pair of types}\label{sec:pair}

We next find a pair enabling a single prescribed test. For this we
need short paths between free slots and a bound on how concentrated
the controls, tables and guards can be.

\begin{definition}\label{def:spread}
Let $S$ be a nonempty set of slots and $D\ge1$. A distribution on types
is \emph{$D$-spread on $S$} if for all $U\subseteq S$ and
$V\subseteq S\setminus\{\min S\}$, possibly overlapping, every set
$E$ of assignments of controls and tables to $U$, and all
$y_i\in\F_G$ for $i\in V$, we have
\begin{equation}\label{eq:prob}
 \Pr\big[(c_i,T_i)_{i\in U}\in E\ \text{ and }\ g_i=y_i\text{ for all }i\in V\big]
    \ \le\ D^{|U|}\Bigl(\frac DG\Bigr)^{|V|}\frac{|E|}{(q\,G^q)^{|U|}} .
\end{equation}
\end{definition}
The last factor is the probability of $E$ under independent uniform
controls and tables. We exclude $\min S$ from $V$ because in our
application all types agree before $\min S$, so their guards at $\min S$
coincide.

\begin{lemma}[Choosing a pair]\label{lem:pair}
Fix $D,C\ge1$ and take $t$ sufficiently large. Let $i\in S\subseteq[t]$
with $\Gamma[S]$ of diameter at most $C\log t$. Consider two
distributions on types, both $D$-spread on $S$, whose combined
supports agree outside $S$. We can designate one distribution as
sending and the other as receiving so that, for each test at $i$,
there is a pair of types from the respective supports with different
controls throughout $S$ whose only enabled test is the given one at
$i$, in the designated direction.
\end{lemma}

We thin the two supports so that \emph{every} remaining pair avoids
unwanted tests. We then need just \emph{one} pair whose marks trace
the required path. To find it we use Lemma~\ref{lem:sample} to bound
the probability that a sparse sample contains the relevant entries
of a surviving type.

\begin{proof}[Proof of Lemma~\ref{lem:pair}]
Write $i_0=\min S$ and take a median of $c_{i_0}$ under the first
distribution. Under the second distribution, one of the two closed
half-lines at the median has probability at least $1/2$. Condition
the second distribution on $c_{i_0}$ lying in that half-line and the
first on $c_{i_0}$ lying strictly on the other side. The latter
event has probability at least
$1/2-D/q\ge1/3$ by~\eqref{eq:prob}. The distribution with the smaller
controls at $i_0$ sends. Both conditioned distributions are
$3D$-spread on $S$.

Fix a test at $i$ and a simple path in $\Gamma[S]$ from $i_0$ to $i$
with $h\le C\log t+1$ slots. Assign each path slot a \emph{path label}.
Its predecessor points back along the path, except at $i_0$ where it
is root. Its successor points forward, except at $i$ where it is the
chosen test. By Lemma~\ref{lem:path} we seek a pair satisfying three
conditions.
\begin{enumerate}
\item Their controls differ in every slot of $S$, and their guards
differ in every slot of $S$ except $i_0$.
\item There are no forward marks off the path and no reverse marks.
\item At each path slot the sender's control selects the path label in
the receiver's table.
\end{enumerate}

\smallskip
\noindent\textit{Excluding unwanted tests.}
Encode a type as a set of elements, each specified by its kind,
slot in $S$ and value. Include a control element at every slot of $S$,
a guard element at every slot except $i_0$, and an index element
at each labeled index of each table on $S$. The value of
an index element is the index itself. For receiving types, replace
all index elements at each path slot by one table element giving the
entire table. Distinguish the sender's control elements and the
receiver's table elements along the path. Each type has $h$
\emph{distinguished} elements and at most $t^2$ elements in total
for large $t$.

On each side the resulting random set is spread with factors
\[
\begin{array}{c|cccc}
\text{kind}&\text{control}&\text{guard}&\text{index}&\text{table}\\\hline
 \text{factor}&3D/q&3D/G&3D\nlab/G&3D/G^q
\end{array}
\]
Indeed, under uniform independent choices, a specified control has
probability $1/q$, a specified table has probability $G^{-q}$, and
$j$ specified indices of a table all carry labels with probability
$(\nlab/G)^j$. By~\eqref{eq:prob}, we pay at most an extra factor $3D$
per slot with a control or table constraint and per specified guard.
Charging this factor per element suffices.

Two elements on opposite sides \emph{conflict} if they have the same
slot and value and are both controls, both guards, or a control and
an index. Each element conflicts with at most two others. A pair of
types without conflicts satisfies the first two conditions. Indeed,
table elements conflict with nothing and replace indices exactly
where we want marks.

For each conflicting pair toss an independent fair coin selecting one
element. An element is \emph{available} if all its coins select it.
Conflicting elements cannot both be available. On either side
separately, availability is independent across elements, since they
share no coins, and each element is available with probability at
least $1/4$. \emph{Retain} each type whose elements are all available.

\smallskip
\noindent\textit{Forcing the path labels.}
Put $K=H^2$. Independently sample the distinguished controls at rate
$K/q$ and the distinguished tables at rate $K/G^q$. Keep an element
if it is available and, when distinguished, also sampled. On each side
this gives an independent sample with rates at least $1/4$ for ordinary
elements, $K/(4q)$ for distinguished controls and $K/(4G^q)$ for
distinguished tables. These rates dominate those in
Lemma~\ref{lem:sample} with $m=t^2$, since $G$ and $K$ grow faster
than $\log t$. Hence on each side, with probability at least $9/10$,
the sample covers a retained type. Conditioned on the coins, the two
success probabilities sum to at least $9/5$ on average. Fix coins for
which the sum is at least $9/5$. Each probability is then at least
$4/5$, though $1/2$ suffices.

The \emph{control word} of a sender and the \emph{table word} of a
receiver list their controls and tables, respectively, along the path.
They \emph{match} if the third condition holds. With the coins fixed,
a sample of slot--control pairs at rate $K/q$ covers a retained
control word with probability at least $1/2$. On the receiving side,
each table word is sampled with probability $(K/G^q)^h$. A union
bound therefore gives at least $G^{qh}/(2K^h)$ distinct retained
table words.

Draw $h$ independent uniform tables. The resulting word is retained
with probability at least $1/(2K^h)$. The slot--index pairs carrying
the prescribed path labels form an independent sample at rate $1/G$.
Since $(G/K)(K/q)=1/G$, this sample dominates the union of
$\lfloor G/K\rfloor$ independent samples at rate $K/q$. Thus the
probability that the table word matches no retained control word is
at most
\[
                2^{-\lfloor G/K\rfloor}<\frac1{2K^h},
\]
where $G/K=H^2$ and $h\log K=O(H\log H)$. Some retained table word
therefore matches a retained control word. The corresponding types
satisfy all three conditions.
\end{proof}

\subsection{The capacity of a bin}\label{sec:cap}

To apply Lemmas~\ref{lem:count} and~\ref{lem:pair} we need a
subfamily of a bin whose types are spread and whose free slots are
connected by short paths. Fixing an overrepresented symbol can
disconnect the remaining slots, and fixing a guard can make other
guards predictable. We choose a subfamily by maximizing a potential
that accounts for both effects.

A \emph{slice} consists of all boxes in a bin satisfying the following
restrictions. Choose a set $S$ of free slots. Prescribe a symbol and
a guard at each fixed slot. On each axis owned by a prescribed symbol,
specify a point that must lie in the interior of the box's projection.
We may also prescribe values for some keys.

For a nonempty slice $\cB$, let $\cT$ be the set of all types satisfying
the symbol and guard restrictions. The prescribed guards give linear
equations in the vectors at free slots. Write $\rk(S)$ for their rank,
the rank of the forms $g_j$ for $j\notin S$ restricted to $S$. Thus
$|\cT|=|\Sigma|^{|S|}G^{-\rk(S)}$. Let $\nkey$ count the keys that vary
among boxes of $\cB$. Define the \emph{potential} of the slice by
\begin{equation}\label{eq:potential}
   \Phi=\frac{|\cB|}
   {|\cT|\,(\gamma N|\cW|)^{|S|}\;2^{\,\nkey+\rk(S)+\lambda|\partial S|}} ,
\end{equation}
where $\lambda$ is as in~\eqref{eq:constants}. The denominator starts
with the target capacity $(\gamma N|\cW|)^{|S|}$ per type, then charges
a factor of two per varying key and independent guard equation, and
a factor of $2^\lambda$ per edge leaving $S$.

\begin{lemma}[Capacity]\label{lem:cap}
In the \textnormal{\NO} case and for all sufficiently large $t$, every
bin contains at most $2(\gamma|\Sigma|N|\cW|)^t$ boxes.
\end{lemma}

Suppose a bin violates this bound. Its unrestricted slice has $S=[t]$,
no boundary edges or guard equations, and only one key, the copy
number. Its potential therefore exceeds one. Choose a nonempty slice
$\cB$ of maximum potential. Such a slice exists since only finitely
many subfamilies and free sets are possible. We have $S\ne\varnothing$,
since with all slots fixed no axis can separate two boxes of the slice,
giving $|\cB|\le1$ and $\Phi\le1$. Fix $\cB$, $S$ and $\cT$ for the
rest of this subsection.

Let $\nu$ be the distribution of the type of a uniformly random box of
$\cB$, and let $\pi$ be the uniform distribution on $\cT$. For
$S'\subseteq S$ define the \emph{cost} of fixing $S'$ as
\[
 \operatorname{cost}(S')=|S'|\log(4/\gamma)
   +\lambda\bigl(|\partial(S\setminus S')|-|\partial S|\bigr)
   +\rk(S\setminus S')-\rk(S).
\]

\begin{lemma}[Fixing more slots]\label{lem:cost}
Let $S'\subseteq S$ and let $E$ be the set of types with given symbols
and guards in the slots of $S'$. Then
\begin{equation}\label{eq:cost}
 \nu(E)\le 2^{\operatorname{cost}(S')}\,\pi(E)
 \qquad\text{and}\qquad
 0\le\operatorname{cost}(S')\le\Cfix|S'| .
\end{equation}
\end{lemma}
\begin{proof}
Assume $\nu(E)>0$. Fix the slots of $S'$ as specified by $E$ and
choose the required points independently. On each owned stacking
axis a uniform point of $[0,1]$ hits the interior of a given projection
with probability $1/N$. On an owned comparison axis choose between
$1/3$ and $2/3$ uniformly. Every interval of length greater than $1/3$
contains at least one of them in its interior, so we succeed with
probability at least $1/2$.
By~\eqref{eq:words}, the expected fraction retained among the
$|\cB|\nu(E)$ eligible boxes is at least
\[
 (2^{\nown}N)^{-|S'|}\ge(2|\cW|N)^{-|S'|}.
\]
Choose points attaining at least this fraction. The new slice admits
$|\cT|\pi(E)$ types under its symbol and guard restrictions and has
at most $|S'|$ additional unprescribed keys. Comparing its potential
$\Phi'$ with the maximum gives
\[
 1\ge \frac{\Phi'}{\Phi}
 \ge \frac{\nu(E)}{\pi(E)}\left(\frac{\gamma}{4}\right)^{|S'|}
     2^{-\lambda(|\partial(S\setminus S')|-|\partial S|)
        -(\rk(S\setminus S')-\rk(S))}
 = \frac{\nu(E)}{\pi(E)}\,2^{-\operatorname{cost}(S')}.
\]
Summing the resulting bound on $\nu(E)$ over all choices of symbols
and guards gives $1\le2^{\operatorname{cost}(S')}$. The upper bound
follows from~\eqref{eq:constants}, since fixing a slot adds at most
one independent guard equation and $\Delta$ boundary edges.
\end{proof}

\begin{lemma}[Short paths]\label{lem:conn}
The graph $\Gamma[S]$ has diameter at most $C\log t$ for a constant $C$.
\end{lemma}
\begin{proof}
Let $S'\subseteq S$ be nonempty with $|S'|\le|S|/2$, and suppose that
fewer than $\cexp|S'|/4$ edges join $S'$ to $S\setminus S'$. Every edge
of $\partial S'$ either joins $S'$ to $S\setminus S'$ or leaves $S$.
Fixing $S'$ adds the edges of the first kind to the boundary of the
free set and removes those of the second kind, so
\[
   |\partial(S\setminus S')|-|\partial S|
        <\frac{\cexp|S'|}{2}-|\partial S'|\le-\frac{\cexp|S'|}{2}.
\]
Since $\rk(S\setminus S')\le\rk(S)+|S'|$ and
$\lambda\cexp/2>\log(4/\gamma)+1$, the cost of $S'$ is negative,
contradicting~\eqref{eq:cost}. Hence every ball in $\Gamma[S]$ grows by
a factor of at least $1+\cexp/(4\Delta)$ with each unit of radius as long as it
contains at most half of $S$. Two balls of radius $O(\log t)$ about any
two slots of $S$ therefore meet.
\end{proof}

\begin{lemma}[Spread types]\label{lem:nu}
The distribution $\nu$ is $2^{\Cfix}$-spread on $S$.
\end{lemma}
\begin{proof}
Choose \emph{basis slots} among the fixed slots so that their guards,
restricted to $S$, form a basis for the fixed guard equations.

Fix a slot $i$ and let $J$ be the free slots preceding it. The guards
at all preceding basis slots and at all slots of $J$ vanish on
$S\setminus J$, since guards use only earlier vectors. After
fixing $J$, only the remaining basis guards are needed to span the
restricted system. Thus the rank drops by at least the number of
preceding basis slots.
By~\eqref{eq:cost},
\[
   \rk(S)-\rk(S\setminus J)
      \le |J|\log(4/\gamma)+\lambda\Delta|J|\le\Cfix|J|.
\]

List the basis slots and the free slots other than $\min S$ in
increasing order. For each listed $i$, the corresponding $J$ is
nonempty, since even a basis slot must have an earlier free slot for
its guard to be nonzero on $S$. At most $(\Cfix+1)|J|$ listed slots
precede $i$. By Lemma~\ref{lem:guards} with $m=\lceil\Cfix\rceil+1$,
the restriction of $g_i$ to $J$ lies outside the span of the preceding
listed guards restricted to $J$. Hence the listed guards are linearly
independent on $S$.

Consequently, after fixing the basis guard values, every assignment to
the guards at $S\setminus\{\min S\}$ has the same number of extensions.
Under $\pi$ these guards are independent and uniform. They are also
independent of the free controls and tables, since the equations involve
only vectors.

For $U,V,E$ and $y_i$ as in Definition~\ref{def:spread}, the event
in~\eqref{eq:prob} therefore has probability
$G^{-|V|}|E|/(qG^q)^{|U|}$ under $\pi$. Partition this event by the
symbols and guards in $U\cup V$. Applying Lemma~\ref{lem:cost} to
each part bounds its probability under $\nu$ by its probability under
$\pi$ times $2^{\Cfix|U\cup V|}\le 2^{\Cfix(|U|+|V|)}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:cap}]
Fix a query at $i\in S$ with subfamilies $\cA,\cA'$. Conditioning on
either subfamily increases probabilities by a factor of at most
$1/\beta$. By Lemma~\ref{lem:nu} the resulting type distributions
are $(2^{\Cfix}/\beta)$-spread on $S$. Lemma~\ref{lem:conn} allows
us to apply Lemma~\ref{lem:pair}. In the direction it selects, choose
types whose only enabled test is the one specified by the query.
Their controls differ throughout $S$, so any axis they both own
belongs to a fixed slot. On every such axis the two projections
contain the prescribed point in their interiors. Lemma~\ref{lem:geo}
therefore forces every pair of boxes of these types to pass the
specified test. Thus $\cB$ answers every query.

Apply Lemma~\ref{lem:count}. If a key varies, we can prescribe one
more key while retaining more than half the boxes. This reduces the
denominator of~\eqref{eq:potential} by a factor of at least two,
contradicting maximality. If all keys are prescribed, the second
part of the lemma gives
\[
       \Phi\le \left(\frac{\alpha+\beta}{\gamma}\right)^{|S|}<1,
\]
again a contradiction.
\end{proof}

\subsection{The gap}\label{sec:gap}

\begin{proposition}\label{prop:prelim}
For every $\varepsilon>0$ and every sufficiently large fixed $d$, it is
NP-hard to approximate geometric bin packing asymptotically or geometric
knapsack within a factor $2^{d^{1-\varepsilon}}$. This holds even for
boxes of equal volume.
\end{proposition}
\begin{proof}
Give all $N(|\Sigma|N|\cW|)^t$ boxes unit profit. Averaging over the
bins in Lemma~\ref{lem:yes} and using Lemma~\ref{lem:cap} yields the
following bounds.
\[
\begin{array}{lcc}
\toprule
 & \YES & \NO\\
\midrule
\text{Minimum number of bins} & \le N6^t & \ge N/(2\gamma^t)\\
\text{Maximum number of boxes in one bin} & \ge (|\Sigma|N|\cW|/6)^t & \le 2(\gamma|\Sigma|N|\cW|)^t\\
\bottomrule
\end{array}
\]
The gap for both problems is at least $\tfrac12(1/(6\gamma))^t$.
For fixed $t$, the bin packing optimum grows with $N$. Indeed, the
stacking lengths of every box have product $N^{-t}$ and all comparison
lengths exceed $1/3$, so the total volume is at least
$N(|\Sigma||\cW|)^t3^{-\dcore}$. Thus any asymptotic ratio strictly
below the gap distinguishes the two cases for all sufficiently large
$N$. For bounded $N$ we can try all colorings of the nonisolated
vertices.

To equalize volumes, observe that only the comparison lengths affect
volume ratios. They lie in $[1/2-\delta,1/2+\delta]$, so the ratio of
largest to smallest volume is at most
\[
 \Bigl(\frac{1+2\delta}{1-2\delta}\Bigr)^{\dcore}\le(1+5\delta)^{\dcore}
 \le e^{1/2}<2 .
\]
Add an axis on which a box of volume $V$ has length $V_{\min}/V$,
where $V_{\min}$ is the smallest original volume. All new lengths
exceed $1/2$, so this axis separates no pair. Feasibility is unchanged
and every box now has volume $V_{\min}$.

For $0<\varepsilon<1$, take $t=\lfloor d^{1-\varepsilon/2}\rfloor$.
By~\eqref{eq:dim}, $\dcore=t(\log t)^{O(1)}=o(d)$, leaving room for
the extra axis. Pad to dimension $d$ with axes of unit length for all
boxes. Since $6\gamma<1$, the gap exceeds $2^{d^{1-\varepsilon}}$
for sufficiently large $d$. This also covers $\varepsilon\ge1$.

A finite search depending only on $d$ and $\varepsilon$ finds the
slot graph and guards. For fixed parameters the number of boxes and
the bit lengths of the ranks are polynomial in the input size. The
equalizing lengths are ratios of products of at most $d$ rational
lengths.
\end{proof}

The bin packing gap extends to the configuration LP. This LP assigns
a weight $z_{\mathcal K}\ge0$ to each set $\mathcal K$ of boxes that
fits in one bin and minimizes $\sum_{\mathcal K}z_{\mathcal K}$ subject
to $\sum_{\mathcal K\ni b}z_{\mathcal K}\ge1$ for each
box~$b$~\cite[formulation (1)]{BCS}.

\begin{lemma}[Configuration LP]\label{lem:lp}
The optimum of the configuration LP is at most $N6^t$ in the
\textnormal{\YES} case and at least $N/(2\gamma^t)$ in the
\textnormal{\NO} case.
\end{lemma}
\begin{proof}
The packing of Lemma~\ref{lem:yes} is a feasible solution. In the \NO\
case sum the constraints over all boxes and apply Lemma~\ref{lem:cap}
to every set $\mathcal K$. This gives
\[
    N(|\Sigma|N|\cW|)^t\le\sum_{\mathcal K}|\mathcal K|\,z_{\mathcal K}
      \le 2(\gamma|\Sigma|N|\cW|)^t\sum_{\mathcal K}z_{\mathcal K}.
\qedhere
\]
\end{proof}

\section{Approximation algorithms}\label{sec:alg}

A nondecreasing map $\varphi\colon[0,1]\to[0,1]$ preserves the order
of any two disjoint intervals when applied to their endpoints. We use
this freedom to redistribute space along each axis of a packing.
Take $\varphi(x)=\mu((0,x])$ for a nonnegative measure $\mu$ of total
mass at most one on $(0,1]$. We use intervals $I=(x,x+\ell]$ of
positive length. Their endpoints move to points at distance $\mu(I)$
apart. The \emph{score}
\[
     \score(I)=\fl{\mu(I)/\ell}
\]
counts the copies of $I$ that fit between them.

For example, put one unit of mass at a point chosen uniformly from
$(0,1)$. An interval of length $\ell$ expands to the whole unit
interval with probability $\ell$ and collapses otherwise. Its expected
score is $\ell\fl{1/\ell}\ge1/2$. The worst lengths are just above
$1/2$. Every interval of such a length contains the midpoint, so
placing some mass there should help. The challenge is to keep the
scores of shorter intervals high.

\subsection{Measures with three atoms}\label{sec:three}

For knapsack, boxes may need to be stacked along different axes. To
make room for boxes stacked along a given axis, we sometimes reserve a
strip of width $\sigma$ on that axis. We therefore use two distributions
of measures.

\begin{definition}\label{def:scheme}
A \emph{scheme} with strip width $\sigma\in(0,1)$ consists of a
\emph{full distribution} on measures of total mass at most one and
a \emph{reserved distribution} on measures of total mass at most
$1-\sigma$. For an interval $I$ let $\sfull(I)$ be the expected score
of $I$ under the full distribution, and let $\sres(I)$ be the minimum
of $2$ and the expected score of $I$ under the reserved distribution.
The scheme \emph{guarantees} $\sstar$ if
\[
   \tfrac{15}{16}\,\sfull(I)+\tfrac1{16}\,\sres(I)\ \ge\ \sstar
   \qquad\text{for every interval }I\subseteq(0,1].
\]
The scheme is \emph{$M$-atomic}, for a positive integer $M$, if each of
its measures consists of finitely many atoms whose masses are multiples
of $1/M$.
\end{definition}

We use the reserved distribution with probability $1/16$. Capping its
\emph{mean} at two will let us control a second moment in the knapsack
analysis (Lemma~\ref{lem:product}).

\begin{lemma}[Three atoms]\label{lem:shortlaw}
For every positive multiple $M$ of\/ $12$ there is an $M$-atomic scheme
with strip width $1/4$ that guarantees $5/8-9/(8M)$. Each of its
measures has at most three atoms.
\end{lemma}

\begin{proof}
Write $\langle x\rangle$ for a unit atom at $x$. Choose $U$ uniformly
from $(0,1)$ and $V$ uniformly from $(0,1/2)$. Independently, choose
$Q$ so that $1/Q$ is uniform on $[2,3]$. Thus
$\Pr[Q>\ell]=1/\ell-2$ for $1/3\le\ell\le1/2$. Before discretizing
the masses, use the following mixture, with unconditional probabilities
in the first column.
\[
\begin{array}{ccl}
\toprule
\text{Probability}&\text{Distribution}&\text{Measure}\\\midrule
12/16&\text{full}&\langle U\rangle\\
3/16&\text{full}&Q\bigl(\langle V\rangle+\langle V+1/2\rangle\bigr)+(1-2Q)\langle1/2\rangle\\
1/16&\text{reserved}&(3/4)\langle1/2\rangle\\\bottomrule
\end{array}
\]
We measure expected scores in units of $1/16$ and aim for ten units.
In the second row the two atoms of mass $Q$ are half a unit apart
(Figure~\ref{fig:copies}). An interval of length $\ell\le1/2$ contains
one of them with probability $2\ell$. A longer interval contains the
midpoint and at least one of the two atoms. It contains both with
probability $2\ell-1$. We count the reserved row only for lengths
above $1/2$, where the score is at most one and the cap has no effect.

Consider first the complementary lengths $\ell$ and $1-\ell$, where
$1/3<\ell<1/2$. The shorter interval scores two in the first
row if it contains $U$, and at least one in the second row if it
contains an atom of mass $Q>\ell$. The longer interval scores one in
the first row if it contains $U$ and one in the third row. It scores zero
in the second row precisely when it contains just one of the two outer
atoms and $1-Q<1-\ell$. The two intervals therefore receive at least
\[
   24\ell+6\ell\Pr[Q>\ell]=6+12\ell
   \qquad\text{and}\qquad
   12(1-\ell)+3\bigl(1-2\ell\Pr[Q>\ell]\bigr)+1=10
\]
units, respectively. The first number exceeds ten, and the distribution
of $Q$ is chosen so that the second is exactly ten.

At $\ell=1/2$ the first row alone gives twelve units. For $\ell\ge2/3$
the first two rows give at least $12\ell+3(2\ell-1)=18\ell-3$ units.
This exceeds ten for $\ell>3/4$. On $[2/3,3/4]$ it is at least nine,
and the third row adds one. Finally let $\ell\le1/3$ and $k=\fl{1/\ell}$. The
first row gives $12k\ell$ and the second at least $6\ell$, since
$Q\ge\ell$. As $\ell>1/(k+1)$ and $k\ge3$, the total exceeds
$(12k+6)/(k+1)\ge10$.

To make the scheme $M$-atomic, replace $Q$ by $\fl{MQ}/M$. This keeps
$Q\ge1/3$ and can only help intervals longer than $1/2$. For
$1/3<\ell<1/2$ a counted copy is lost only if the original $Q$ lies in
$[\ell,\ell+1/M)$. Since $Q$ has density at most $1/\ell^2$ there, the
loss is at most $6\ell/(M\ell^2)\le18/M$ units. Dividing by sixteen
proves the lemma.
\end{proof}

Why these probabilities? Give the rows weights $a,b,c$ summing to one
and consider the minimum expected score over positions of an interval
of length $\ell$, before discretization. For $\ell\le1/2$ the minimum
occurs when the interval avoids the midpoint. At $\ell=2/3$ and in the
two right-hand limits, the scores are
\[
  \begin{array}{c|ccc}
     \ell & (1/2)^+ & 2/3 & (1/3)^+ \\ \hline
     \text{mean score} & a/2+b+c & 2a/3+b/3+c & 2(a+b)/3 .
  \end{array}
\]
Equating the three expressions gives $a:b:c=12:3:1$. The choice of $Q$
keeps the mean constant throughout $(1/2,2/3]$
(Figure~\ref{fig:profile}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=11.5cm,y=7.2cm,font=\small,
   stepc/.style={draw=slate!70,line width=.6pt},
   schemec/.style={draw=sea,line width=1.15pt}]
\begin{scope}[yshift=-3.24cm]
\draw[slate!60,line width=.4pt] (0,.45)--(0,1.02);
\draw[slate!60,line width=.4pt] (0,.45)--(1.02,.45);
\foreach \x/\l in {0/0,.3333/{1/3},.5/{1/2},.6667/{2/3},.75/{3/4},1/1} {
   \draw[slate!60] (\x,.45)--(\x,.44); \node[below] at (\x,.44) {$\l$};}
\foreach \y/\l in {.5/{1/2},.625/{5/8},.75/{3/4},1/1} {
   \draw[slate!60] (0,\y)--(-.008,\y); \node[left] at (-.008,\y) {$\l$};}
\draw[rust,densely dashed,line width=.5pt] (0,.5)--(1,.5);
\draw[rust,densely dashed,line width=.5pt] (0,.625)--(1,.625);
% On (1/(k+1),1/k] the score of an interval avoiding the midpoint
% is (12 k l + 6 l sum_j Pr[Q >= j l])/16, affine in l.
\foreach \k/\offset/\slope in
  {2/6/12,3/0/42,4/3/42,5/3/54,6/2/72,7/2/84,8/3.5/84,
   9/1.5/114,10/2.7/114,11/2.7/126} {
  \draw[stepc] ({1/(\k+1)},{\k/(\k+1)}) -- ({1/\k},1);
  \draw[schemec] ({1/(\k+1)},{(\offset+\slope/(\k+1))/16})
              -- ({1/\k},{(\offset+\slope/\k)/16});
}
\draw[stepc] (.5,.5) -- (1,1);
\draw[schemec] (.5,.625) -- ({2/3},.625) -- (.75,{11.5/16});
\draw[schemec] (.75,{10.5/16}) -- (1,{15/16});
\node[below] at (.5,.385) {length $\ell$ of the interval};
\draw[stepc] (.66,.585)--(.71,.585); \node[anchor=west] at (.715,.585) {one atom at a uniform point};
\draw[schemec] (.66,.545)--(.71,.545); \node[anchor=west] at (.715,.545) {scheme of Lemma~\ref{lem:shortlaw}};
\end{scope}
\end{tikzpicture}
\caption{Minimum expected score over positions of an interval of length
$\ell$, shown for $\ell>1/12$. A single uniform atom guarantees $1/2$.
Before discretization the three-atom scheme attains $5/8$ on
$(1/2,2/3]$ and approaches $5/8$ as $\ell$ decreases to $1/3$ from
above.}
\label{fig:profile}
\end{figure}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.99cm,y=1cm,font=\small,
 tile/.style={line width=.6pt,draw=deepblue,fill=deepblue!8},
 replica/.style={line width=.7pt,draw=sea,fill=sea!14}]
\node[anchor=east] at (-.24,1.65){Original};
\node[anchor=east] at (-.24,0){Image};
\foreach \x/\y in {0/0,3/4,4.5/4,6/8,12/12}
    \draw[slate!75,densely dashed] (\x,1.4)--(\y,.25);
\foreach \x/\z/\id in {0/3/1,3/4.5/2,4.5/6/3,6/12/4}
    \draw[tile] (\x,1.4) rectangle (\z,1.9) node[midway] {$I_{\id}$};
\foreach \x in {1.5,6,7.5} {
   \draw[rust,line width=.7pt] (\x,1.9)--(\x,2.15);
   \fill[rust] (\x,2.15) circle[radius=2.6pt];
}
\foreach \x/\lab in {0/0,1.5/{1/8},3/{1/4},4.5/{3/8},6/{1/2},7.5/{5/8},12/1}
    \node[above] at (\x,2.2){$\lab$};
\foreach \x in {0,4,8}
   \draw[draw=slate,fill=slate!5] (\x,-.25) rectangle +(4,.5);
\foreach \x/\w/\id in {0/3/1,4/1.5/3,5.5/1.5/3}
    \draw[replica] (\x,-.25) rectangle +(\w,.5) node[midway] {$I_{\id}$};
\node[text=slate] at (10,0) {too short for $I_4$};
\foreach \x/\lab in {0/0,4/{1/3},8/{2/3},12/1}
    \node[below] at (\x,-.26){$\lab$};
\end{tikzpicture}
\caption{The second row with $Q=1/3$ and $V=1/8$. Each dot has mass
$1/3$. The atom at $1/2$ belongs to $I_3$, so $I_3$ yields two copies.
The scores from left to right are $1,0,2,0$.}
\label{fig:copies}
\end{figure}

\subsection{From interval scores to packings}\label{sec:cells}

Several copies of one box are useful only if we can use the space
they occupy for other boxes. We round all but the smallest side
lengths, preserving every score, and pool space among boxes with the
same rounded lengths. On the remaining axes we measure space by volume.

\begin{lemma}[From intervals to boxes]\label{lem:transfer}
Suppose that an $M$-atomic scheme with rational strip width $\sigma$
guarantees $\sstar$, where $1/2\le\sstar\le2/3$. Then for fixed
$d,M,\sigma$ and $\varepsilon>0$ there are deterministic polynomial-time
algorithms with asymptotic ratio $\sstar^{-d}+\varepsilon$ for bin
packing and with ratio $O(\sstar^{1-d}/\sigma)$ for knapsack. The
implied constant is absolute.
\end{lemma}

Lemma~\ref{lem:shortlaw} with sufficiently large $M$ now gives the
base $8/5$ in Table~\ref{tab:bounds}. Appendix~\ref{sec:interval}
improves the base to $29/19$ by changing only the scheme. We devote the
rest of this section to the proof of Lemma~\ref{lem:transfer}. The
algorithms use only $M$ and $\sigma$ from the scheme. The random maps
and the positions in an optimal packing enter only the analysis.

\paragraph{Rounding.}
Round $\ell\in(0,1]$ up to the smallest number $\hat\ell$ of the form
$i/(Mk)$ with $i\in[M]$ and $k$ a positive integer. Above any fixed
positive threshold there are only finitely many rounded lengths.
For every multiple $y$ of $1/M$ in $[0,1]$ we have
\begin{equation}\label{eq:floor}
              \fl{y/\hat\ell}=\fl{y/\ell}.
\end{equation}
Indeed, if $k=\fl{y/\ell}>0$, then $y/k$ is of the required form and at
least $\ell$, so $\ell\le\hat\ell\le y/k$. For $k=0$ the identity holds
because $\hat\ell\ge\ell$.

\paragraph{Classes and cells.}
For bin packing we transform all $d$ axes. For knapsack we leave one
axis, called the \emph{height axis}, unchanged. Write $d'$ for the
number of transformed axes. Choose thresholds $0<\ltiny\le\lord\le1$.
On a transformed axis a side of length at most $\ltiny$ is \emph{tiny}.
Of the remaining sides, those of length at least $\lord$ are
\emph{ordinary}. Each algorithm ensures that every side it processes
on a transformed axis falls into one of these two categories.

The \emph{class} of a box records the set $T$ of transformed axes on
which the box is tiny and its rounded lengths on the other transformed
axes. A \emph{cell} of this class is a region in the transformed axes
that has these rounded lengths on the ordinary axes and arbitrary
positive multiples of\/ $1/M$ as lengths on the axes of\/ $T$. We
measure space on the tiny axes only. The \emph{demand} $\dem(b)$ of
a box $b$ is the product of its lengths on the axes of\/ $T$, and the
\emph{capacity} of a cell is the product of its lengths on these axes.
When $T$ is empty, demand and capacity are both one.

\paragraph{Patterns.}
A \emph{pattern} $P$ is a multiset of cells that fits in a given
$d'$-dimensional region. Let $\capa_c(P)$ be the total capacity of its
cells of class $c$. The regions we use have side lengths $1$ or
$1-\sigma$. For fixed $d,M,\lord$ there are boundedly many classes and
cell dimensions, and each cell has volume at least
$\min\{1/M,\lord\}^{d'}$. We can therefore enumerate all patterns,
including the empty one, and construct a packing for each by
Lemma~\ref{lem:few}.

To obtain a pattern from a packing in the unit bin, fix such a region.
Call a transformed axis \emph{shortened} if the region has length
$1-\sigma$ on it. Draw a measure independently on each transformed
axis, using the reserved distribution for shortened axes and the full
distribution for the others. Apply the corresponding maps to all
endpoints and translate the image to the lower corner of the region.

For each box, keep the entire image of each tiny side. Into the image
of each ordinary side place as many disjoint copies of its rounded
length as possible. Their Cartesian products give cells of the box's
class (Figure~\ref{fig:cells}). A collapsed side gives no cells.
Separation on any transformed axis is preserved, so for bin packing
the cells form a pattern. For knapsack retain the height intervals.
At any height other than an endpoint, the cells of the boxes meeting
that cross-section form a pattern.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.23cm,y=1.23cm,font=\small,
   bin/.style={draw=slate,line width=.7pt},
   itm/.style={draw=deepblue,fill=deepblue!12,line width=.6pt},
   cel/.style={draw=sea,fill=sea!16,line width=.6pt}]
\draw[bin] (0,0) rectangle (3.6,3.6);
\draw[itm] (1.5,1.0) rectangle (1.76,2.00);
\node[anchor=west] at (1.82,1.52) {$b$};
\draw[decorate,decoration={brace,mirror,amplitude=2.5pt},slate] (1.5,.94)--(1.76,.94);
\node[below] at (1.63,.86) {tiny side};
\draw[decorate,decoration={brace,amplitude=3pt},slate] (1.42,1.0)--(1.42,2.00);
\node[anchor=east,align=right] at (1.32,1.52) {ordinary\\side};
\node at (1.8,-.50) {packing};
\draw[-{Stealth[length=6pt]},slate,line width=.8pt] (4.2,1.8)--(5.7,1.8)
     node[midway,above] {maps};
\begin{scope}[shift={(6.3,0)}]
\draw[bin] (0,0) rectangle (3.6,3.6);
\draw[draw=deepblue,densely dashed,line width=.5pt] (.78,.34) rectangle (1.98,3.51);
\foreach \k in {0,1,2}
   \draw[cel] (.78,.34+1.03*\k) rectangle (1.98,1.37+1.03*\k) node[midway] {cell};
\draw[decorate,decoration={brace,mirror,amplitude=3pt},slate] (.78,.26)--(1.98,.26);
\node[below] at (1.38,-.02) {$y$};
\draw[decorate,decoration={brace,mirror,amplitude=3pt},slate] (2.06,.34)--(2.06,1.37);
\node[anchor=west,align=left] at (2.18,.85) {rounded\\side};
\node at (1.8,-.50) {image of $b$ and its cells};
\end{scope}
\end{tikzpicture}
\caption{The tiny side of $b$ stretches to length $y$. The image of
the ordinary side admits three copies of its rounded length. The three
cells supply capacity $3y$ to boxes of this class.}
\label{fig:cells}
\end{figure}

\paragraph{Expected capacity.}
For a box $b$, the total capacity of its
cells divided by $\dem(b)$ is a product over the transformed axes. An
ordinary axis contributes the score of the projection of $b$,
by~\eqref{eq:floor}. A tiny axis contributes the image length of the
projection divided by its length, which is at least the score. Write
$I_{b,j}$ for the projection of $b$ to axis $j$, and let $\bar s_j$
stand for $\sres$ if axis $j$ is shortened and for $\sfull$ otherwise.
By independence the expected total capacity of the cells of $b$ is at
least $\dem(b)\,g_b$, where
\begin{equation}\label{eq:gain}
             g_b=\prod_{j}\bar s_j(I_{b,j})
\end{equation}
is the \emph{gain} of $b$ and the product runs over the transformed
axes. If we shorten each transformed axis independently with probability
$1/16$, the expected gain is at least $\sstar^{d'}$ by
Definition~\ref{def:scheme}.

\paragraph{Filling cells.}
Fix a rational accuracy
$0<\delta<1/4$ and put $\dside=\delta/(2d+1)$.

\begin{lemma}[Filling a cube]\label{lem:fill}
Let $k\ge1$. A set of $k$-dimensional boxes with side lengths at most
$\dside$ and total volume at most $1-2k\dside$ fits in $[0,1]^k$.
\end{lemma}
\begin{proof}
The case $k=1$ is immediate. For $k\ge2$, call the last coordinate
height and the product of the other lengths base volume. Sort the
boxes by nonincreasing height and greedily partition them into maximal
consecutive groups of base volume at most $1-2(k-1)\dside$. By induction
each group fits in a layer as high as its first box.

Every group except the last has base volume greater than
$1-(2k-1)\dside$, since the next box has base volume at most $\dside$.
Each box in a group is at least as high as the next layer. Thus we can
bound the height of every layer after the first by the volume of the
preceding group divided by $1-(2k-1)\dside$. The total height is at most
\[
 \dside+\frac{1-2k\dside}{1-(2k-1)\dside}\le1.
\qedhere
\]
\end{proof}

For each class, process its boxes in a specified order, one cell at a
time. The \emph{filling axes} are those in $T$ and, for knapsack, the
height axis as well. If there are none, put one box in each cell.
Otherwise scale the current cell to unit length on its $k$ filling axes.
We will ensure that every scaled side on these axes is at most $\dside$.

Add boxes until the next one would bring their total scaled volume on
the filling axes above $1-2k\dside$. Close the cell and retry that box
in the next cell. Lemma~\ref{lem:fill} packs each group, since every
box fits along the ordinary axes. A box that closes a cell has scaled
volume at most $\dside$, so each closed cell uses at least a
$1-(2k+1)\dside\ge1-\delta$ fraction of its capacity.

\subsection{Bin packing}\label{sec:bp}

Set $\lord=\ltiny=\dside/M$ and transform all axes. A tiny side
scales to at most $\dside$ since the corresponding cell side has
length at least $1/M$. For each class $c$, let $\dem(c)$ denote its
total demand. We seek nonnegative integers $n_P$ minimizing
$\sum_P n_P$ subject to
\[
   (1-\delta)\sum_P n_P\capa_c(P)\ge\dem(c)
                       \qquad\text{for every class }c.
\]
Use $n_P$ bins of pattern $P$ and fill their cells in any order within
each class. The constraints suffice because every closed cell uses at
least a $1-\delta$ fraction of its capacity. The number of patterns is
bounded, so we can enumerate all choices with $\sum_P n_P\le n$ in
polynomial time. If none is feasible, use one bin per box.

To analyze the algorithm, transform each bin of an optimal packing,
shortening each axis independently with probability $1/16$. Any
resulting pattern fits in the full bin. Let $\bar n_P$ be the expected
number of bins that yield pattern $P$. By~\eqref{eq:gain},
\[
   \sum_P \bar n_P=\OPT,\qquad
   \sum_P\bar n_P\capa_c(P)\ge\sstar^d\dem(c)
                       \qquad\text{for every class }c.
\]
Multiplying the $\bar n_P$ by $\sstar^{-d}/(1-\delta)$ and rounding up
gives a feasible solution. The algorithm does at least as well, even when it
uses one bin per box. Its bin count is therefore at most
\[
 \frac{\sstar^{-d}}{1-\delta}\OPT+O_{d,\delta,M}(1),
\]
giving the claimed asymptotic ratio $\sstar^{-d}+\varepsilon$
for sufficiently small $\delta$.

\subsection{Knapsack}\label{sec:kp}

In one bin, counting copies creates two difficulties. We can collect
the profit of each box only once, and thin boxes may need different
stacking directions. We first handle boxes with a common height axis.
We then use the reserved strips to combine several stacking directions.

\paragraph{A common height axis.}
Fix a region of height $\hreg\in\{1,\sigma\}$ and length $1$ or
$1-\sigma$ on each of the other axes, called the \emph{base axes}.
Write $h_b$ for the height of box $b$. Once $\lord$ is fixed, we can
bound the number of base patterns by a constant $\npat$ independent
of $\ltiny$. Choose an integer $\nslab\ge\npat/\delta$ and suppose that
\begin{equation}\label{eq:tiny}
             \ltiny\le\min\{\dside/M,\ \dside\sigma/\nslab\}
\end{equation}
and that every box has height $h_b\le\ltiny$ and only ordinary or tiny
base sides. The \emph{slab algorithm} divides the region into $\nslab$
slabs of height $\hreg/\nslab$ and enumerates all assignments of a
pattern to each slab. Extending a cell through its slab multiplies its
capacity by the slab height. Within each class, fill these cells in
nonincreasing order of profit density $p_b/(h_b\dem(b))$. By
\eqref{eq:tiny} every scaled side on a filling axis is at most $\dside$.
Return the most profitable packing found.

\begin{lemma}[Slab algorithm]\label{lem:slab}
Let $K$ be a set of the given boxes that fits in a bin. For a packing of
$K$ into a bin let $g_b$ be the gain~\eqref{eq:gain} of $b\in K$ with
respect to the base axes, and put $f_b=\min\{1,g_b\}$. Then the slab
algorithm obtains profit at least
\[
                 (1-\delta)^2\,\hreg\sum_{b\in K}f_b\,p_b.
\]
\end{lemma}
\begin{proof}
Apply the maps on the base axes to the packing of $K$ and take the
cross-section at a uniformly random height. Let $\Pr[P]$ be the
probability that its cells form the pattern $P$, over the maps and the
height. The cross-section meets a box $b$ with probability $h_b$,
independently of the maps. Writing $K_c$ for the boxes of class $c$ in
$K$, we get
\[
     \sum_P \Pr[P]\,\capa_c(P)\ \ge\ \sum_{b\in K_c} h_b\dem(b)\,g_b
          \ \ge\ \sum_{b\in K_c}h_b\dem(b)\,f_b .
\]
The algorithm tries an assignment using each pattern $P$ in at least
$\lceil(1-\delta)\nslab\Pr[P]\rceil$ slabs, since these numbers sum
to at most $(1-\delta)\nslab+\npat\le\nslab$. Its cells of class $c$
have total capacity at least $(1-\delta)\hreg\sum_P\Pr[P]\capa_c(P)$.
Each closed cell uses at least a $1-\delta$ fraction of its capacity.
Thus either we pack the entire class or we pack a prefix $S_c$ in
density order with
\[
    \sum_{b\in S_c}h_b\dem(b)
       \ \ge\ (1-\delta)^2\hreg\sum_{b\in K_c}h_b\dem(b)\,f_b .
\]
The right-hand side is the demand, including height, of a fractional
selection taking $(1-\delta)^2\hreg f_b\le1$ of each $b\in K_c$.
Since profits are nonnegative, a prefix in density order earns at least
as much as any fractional selection of no greater demand. Summing over
the classes proves the claim.
\end{proof}

The following lemma bounds the loss from capping the gain at one.

\begin{lemma}[Capped gain]\label{lem:product}
Let $I_1,\ldots,I_k$ be intervals. For each $j\in[k]$ let $X_j$ equal
$\sres(I_j)$ with probability $1/16$ and $\sfull(I_j)$ otherwise,
independently. Then
\[
 \E\min\Bigl\{1,\prod_{j=1}^k X_j\Bigr\}\ \ge\ \tfrac34\,\sstar^k .
\]
\end{lemma}
\begin{proof}
Each $X_j$ has mean at least $\sstar$. Scale it down to a random
variable $Y_j$ of mean exactly $\sstar$. With probability $1/16$ this
variable takes some value $y\in[0,2]$, and otherwise it takes the value
$\sstar-(y-\sstar)/15$. Hence
\[
 \E Y_j^2=\sstar^2+(y-\sstar)^2/15
      \le \sstar^2+(2-\sstar)^2/15\le \sstar
\]
for $1/2\le\sstar\le2/3$. By independence the product $Y$ of the $Y_j$
has mean $\sstar^k$ and second moment at most $\sstar^k$. The claim
follows from $\min\{1,Y\}\ge Y-Y^2/4$, since the product of the $X_j$ is
at least $Y$.
\end{proof}

\paragraph{Choosing the thresholds.}
Run $\lceil d/\delta\rceil$ trials, starting with $\lord=1$. In each
trial take $\ltiny$ to be the smaller of $\lord/2$ and the right-hand
side of~\eqref{eq:tiny}, and use this value as $\lord$ in the next
trial. Discard a box in a trial if any side lies strictly between the
thresholds. These open ranges are disjoint, so each box is discarded
in at most $d$ trials. Some trial therefore retains at least
$(1-\delta)\OPT$ of the optimal profit.

Among the retained boxes with no tiny side, at most $\lord^{-d}$ fit
in one bin by volume. Find the most profitable feasible subset of
these boxes by enumeration and Lemma~\ref{lem:few}. Assign every
other retained box to its first tiny axis, which serves as its height
axis.

\paragraph{Combining height axes.}
Choosing just one height axis could cost a factor of $d$. Instead, try
every set $J\subseteq[d]$. For $j\in J$, define the region $R_j$ by
its projections (Figure~\ref{fig:regions}),
\[
 \operatorname{proj}_i(R_j)=
 \begin{cases}
 [0,\sigma] & \text{if }i=j,\\
 [\sigma,1] & \text{if }i\in J\setminus\{j\},\\
 [0,1] & \text{if }i\notin J.
 \end{cases}
\]
Axis $j$ separates $R_j$ from every other region. Run the slab
algorithm in each $R_j$ on the boxes assigned to $j$ and combine the
packings. Keep the better of the best such packing and the packing of
boxes without tiny sides. Return the best solution over all trials.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=4.4cm,y=4.4cm,font=\small,
   bin/.style={draw=slate,line width=.7pt},
   one/.style={draw=deepblue,fill=deepblue!10,line width=.6pt},
   two/.style={draw=sea,fill=sea!14,line width=.6pt}]
\fill[slate!7] (0,0) rectangle (1,1);
\draw[one] (0,.25) rectangle (.25,1);
\foreach \k in {1,...,4} \draw[deepblue!55,line width=.35pt] (.05*\k,.25)--(.05*\k,1);
\draw[two] (.25,0) rectangle (1,.25);
\foreach \k in {1,...,4} \draw[sea!60,line width=.35pt] (.25,.05*\k)--(1,.05*\k);
\draw[bin] (0,0) rectangle (1,1);
\node[rotate=90,text=deepblue] at (-.07,.625) {$R_1$};
\node[text=sea] at (.625,-.08) {$R_2$};
\foreach \x/\l in {0/0,.25/\sigma,1/1} \node[below] at (\x,-.14) {$\l$};
\draw[-{Stealth[length=5pt]},slate] (.3,-.3)--(.75,-.3) node[midway,below] {axis $1$};
\draw[-{Stealth[length=5pt]},slate] (-.25,.3)--(-.25,.75) node[midway,left] {axis $2$};
\node[anchor=west,align=left] at (1.12,.72)
   {$R_1$ holds the boxes assigned to axis $1$,\\ in slabs across axis $1$.};
\node[anchor=west,align=left] at (1.12,.36)
   {$R_2$ holds the boxes assigned to axis $2$,\\ in slabs across axis $2$.};
\end{tikzpicture}
\caption{For $J=\{1,2\}$ and $\sigma=1/4$, the two regions have
disjoint interiors. The gray area stays empty.}
\label{fig:regions}
\end{figure}

Fix a trial retaining at least $(1-\delta)\OPT$ and let $K$ consist of
the retained boxes of an optimal solution that have a tiny side.
For the analysis include each axis in $J$ independently with probability
$1/16$. Conditional on $j\in J$, the base axes of $R_j$ are shortened
independently with probability $1/16$. For each $b\in K$ assigned to
$j$, Lemma~\ref{lem:product} gives
$\E[f_b\mid j\in J]\ge\tfrac34\sstar^{d-1}$.
By Lemma~\ref{lem:slab} with $\hreg=\sigma$, averaging over $J$ shows
that the best choice recovers at least a fraction
\[
       \tfrac34(1-\delta)^2\cdot\tfrac1{16}\,\sigma\,\sstar^{d-1}
\]
of the profit of $K$. The exact solution for boxes with no tiny side
earns at least the remaining retained profit. The better solution
therefore earns at least half the displayed fraction of
$(1-\delta)\OPT$, giving ratio $O(\sstar^{1-d}/\sigma)$.

All thresholds and the numbers of trials, patterns and slabs depend
only on the fixed parameters. The enumerations take polynomial time,
and all rational numbers used have polynomial bit length. This completes
the proof of Lemma~\ref{lem:transfer}.

\section{Open questions}\label{sec:open}
Does either problem admit a $2^{o(d)}$-approximation, or is a factor
of $2^{\Omega(d)}$ NP-hard? It seems that even lowering the exponential base to $3/2$
would require a new idea. We conjecture an NP-hardness bound of $2^{\Omega(d)}$.

\clearpage

\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\small

\bibliographystyle{abbrv}
\bibliography{Geometric_Packing}
\endgroup

\clearpage
\appendix

\section{Improved hardness via multiple lookups}\label{sec:sharp}

In Lemma~\ref{lem:pair} a single lookup must find the prescribed label
in each of $O(\log t)$ slots along a path. Give each symbol $r$ controls
and $r$ tables instead. After the first slot, any of the $r$ lookups
may supply the label. This freedom reduces the number of axes per slot
to $O_\xi((\log t)^{2+\xi})$.

The lookups of different types can overlap. Even so, among $k$ distinct
$r$-tuples of controls, some component takes at least $k^{1/r}$ values.
We use this observation to find a pair of types that realizes all the
prescribed labels at once. We first prove the underlying combinatorial
lemma, then return to the boxes in Section~\ref{sec:apply}.

\subsection{The hitting problem}\label{sec:hit}
Fix integers $r\ge2$, $q\ge1$ and $1\le h\le H$. An \emph{index}
$(i,j,c)$ specifies a slot $i\in[h]$, a component $j\in[r]$ and a
control $c\in[q]$. A \emph{request} $(i,x)$, with $x\in[q]^r$,
consists of the $r$ indices $(i,j,x_j)$ for $j\in[r]$.

The \emph{sender} is a random set $X$ of requests, at most one per slot.
The \emph{receiver} is a random set $B$ of indices. It \emph{meets} a
request if it contains at least one of its indices (Figure~\ref{fig:hit}).
A \emph{hit} is a pair of sets, one from each support, such that the
receiver meets every request of the sender. In particular, a hit exists
if $X$ is empty with positive probability.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.25cm,y=.25cm,font=\small]
\def\memb{1/1/2,1/1/5,1/2/3,1/2/7,1/3/1,
          2/1/1,2/1/8,2/2/4,2/3/2,2/3/6,
          3/1/3,3/1/6,3/2/2,3/3/5,3/3/8,
          4/1/7,4/2/1,4/2/4,4/3/3}
\foreach \i in {1,...,4} \foreach \j in {1,2,3} \foreach \c in {1,...,8}
   \draw[slate!55,line width=.35pt] ({(\i-1)*11+\c-1},{-(\j-1)*2.1}) rectangle +(1,1);
\foreach \i/\j/\c in \memb
   \draw[sea,fill=sea!35,line width=.35pt] ({(\i-1)*11+\c-1},{-(\j-1)*2.1}) rectangle +(1,1);
% requests: slot 1 (4,7,6), slot 3 (6,5,1), slot 4 (2,6,8)
\foreach \i/\j/\c in {1/1/4,1/3/6,3/2/5,3/3/1,4/1/2,4/2/6,4/3/8}
   \draw[rust,line width=.7pt] ({(\i-1)*11+\c-.5},{-(\j-1)*2.1+.5}) circle[radius=.3];
\foreach \i/\j/\c in {1/2/7,3/1/6}
   \fill[rust] ({(\i-1)*11+\c-.5},{-(\j-1)*2.1+.5}) circle[radius=.33];
\foreach \i in {1,...,4} \node at ({(\i-1)*11+4},2.3) {slot $\i$};
\foreach \j in {1,2,3} \node[anchor=east] at (-.9,{-(\j-1)*2.1+.5}) {component $\j$};
\foreach \i/\txt in {1/met,2/no request,3/met,4/not met}
   \node[text=slate] at ({(\i-1)*11+4},-6.1) {\txt};
\end{tikzpicture}
\caption{Requests for $r=3$, $h=4$ and $q=8$. Each row in a slot
lists the eight controls of one component. Shading indicates membership
in $B$. A request marks one cell per row, and a filled circle indicates
a match. The receiver meets the requests in slots $1$ and $3$ but
misses the one in slot~$4$.}
\label{fig:hit}
\end{figure}

Under the \emph{reference distribution}, $B$ contains each index
independently with probability $p\in(0,1/2]$. Write
$\Pr_{\mathrm{ref}}$ and $\E_{\mathrm{ref}}$ for probability and
expectation under this distribution, and $B_J$ for the restriction of
$B$ to the slots in $J$. Assume that for some $\kappa\ge1/q$ and $D\ge e$,
\begin{equation}\label{eq:hyp}
 \Pr[U\subseteq X]\le \kappa^{r|U|}\qquad\text{and}\qquad
 \Pr[B_J=B']\le D^{|J|}\,\Pr\nolimits_{\mathrm{ref}}[B_J=B']
\end{equation}
for all sets $U$ of requests, $J$ of slots and $B'$ of indices. Thus $X$
is spread with factor $\kappa^r$ per request, and the density of the
receiver relative to the reference distribution is bounded by a factor
of $D$ per slot. Put
\[
       \rho=p/\kappa\qquad\text{and}\qquad L=\ln(DH).
\]

\begin{lemma}[Simultaneous requests]\label{lem:hit}
Fix $r\ge2$ and $\varepsilon>0$. Suppose that
\[
   q\le H^4,\qquad \ln D=H^{o(1)}
   \qquad\text{and}\qquad \rho^r/h\ge H^{\varepsilon-o(1)} .
\]
Then a hit exists for all sufficiently large $H$.
\end{lemma}

Suppose to the contrary that there is a sequence of instances satisfying
the hypotheses with $H\to\infty$ and no hit. We reduce each instance
to one with the same $H$, $r$ and $\varepsilon$, still satisfying the
hypotheses and still without a hit, but with at most
\[
    \hnext=\lfloor h/H^{\varepsilon/(2r)}\rfloor
\]
slots. We may pass to a subsequence at each step. After
$\lfloor 2r/\varepsilon\rfloor+1$ reductions no slot would remain,
a contradiction.

The quantity to preserve is $\rho^r/h=p^r/(h\kappa^r)$. Reducing the
number of slots from $h$ to $k$ allows the sender's factor $\kappa^r$
to grow by $h/k$. We may lose a further fixed power of $L$, since
$L=H^{o(1)}$. Throughout, $\rho\ge H^{\varepsilon/r-o(1)}$, so
$\kappa<1$ for large $H$.

\subsection{Samples and lookups}\label{sec:tools}
We use two observations repeatedly. Suppose a sample at rates $s_e$
covers some member of a family with probability at least $p_0>0$.
Conditional on success, choose a covered member. It contains any given
nonempty set $U$ with probability at most
$(\prod_{e\in U}s_e)/p_0$, so it is spread with factors $s_e/p_0$.
Conversely, if a random set of size at most $H$ is spread with factors
$\kappa_e$, a sample at rates $L^2\kappa_e$ covers some set in its
support with probability $1-o(1)$. Indeed, these rates dominate the
union of $\Omega(L)$ independent samples from Lemma~\ref{lem:sample}.

The sender is spread over requests, while the reference distribution
samples indices. To compare the two, say that a sample \emph{covers} a
set of requests if it \emph{offers} every request in the set.
\begin{itemize}
\item A \emph{direct sample} offers each request independently with
probability $\sreq$.
\item An \emph{index sample} includes each index independently with
probability $\sidx$ and offers every request containing a sampled index.
\item A \emph{filter}, independent of the index sample, retains each
request independently with probability $\pkeep$. A \emph{filtered index
sample} offers exactly the retained requests containing a sampled index.
\end{itemize}
Under the reference distribution, the receiver is an index sample
at rate $p$ and meets precisely the requests it offers.

\begin{lemma}[Replacing direct samples]\label{lem:offer}
Let $\mathcal F$ be a family of sets of requests, each with at most one
request per slot. Suppose that $0<\kappa\le1$,
$\pkeep\ge\kappa^{r-1}$ and $\sreq\le\sidx\kappa^{r-1}/8$. Replacing a
direct sample by a filtered index sample increases the probability of
covering no member of $\mathcal F$ by at most $h\exp(-\sidx/(4\kappa))$.
\end{lemma}
\begin{proof}
By monotonicity take $\pkeep=\kappa^{r-1}$. Replace the sample one slot
at a time, fixing the offers in every other slot. Unless the outcome is
already determined, there are $z\ge1$ \emph{acceptable} requests in the
current slot, any one of which would complete a member of $\mathcal F$.
Since each member has at most one request in the slot, success is
equivalent to offering at least one acceptable request.

Let $\mathcal A$ consist of $\min\{z,\lfloor\kappa^{-r}\rfloor\}$
acceptable requests. We assign each request of $\mathcal A$ to one of
its indices so that no index receives more than
$\lceil\kappa^{1-r}\rceil$ requests. Such an assignment exists by
Hall's theorem~\cite{Hall}, applied after making
$\lceil\kappa^{1-r}\rceil$ copies of each index. Indeed, any $k$
requests of $\mathcal A$ contain at least $k^{1/r}$ distinct indices,
and $\kappa^{1-r}k^{1/r}\ge k$ for $k\le\kappa^{-r}$.

It suffices to sample an index with a retained request assigned to it.
For an index with $m\ge1$ assigned requests, at least one survives the
filter with probability
\[
          1-(1-\pkeep)^m\ge m\pkeep-\binom m2\pkeep^2\ge m\pkeep/2,
\]
since $(m-1)\pkeep<1$. These events are independent across indices and
the counts $m$ sum to $|\mathcal A|$. Thus the probability of offering
no acceptable request is at most $\exp(-\sidx\pkeep|\mathcal A|/2)$.
For $z\le\kappa^{-r}$ and $\sreq\le1/8$, this is at most
$e^{-2\sreq z}\le(1-\sreq)^z$, the direct sample's failure probability.
For $z>\kappa^{-r}$ we have $|\mathcal A|\ge\kappa^{-r}/2$, giving the
bound $\exp(-\sidx/(4\kappa))$. Summing over the $h$ slots proves the
lemma.
\end{proof}

\begin{lemma}[Few slots]\label{lem:few-slots}
If $\rho\ge hL^4$ and $H$ is sufficiently large, a hit exists.
\end{lemma}
\begin{proof}
A direct sample at rate $\sreq=hL^3\kappa^r$ dominates the union of
$\lceil2h\ln D\rceil$ independent samples as in Lemma~\ref{lem:sample}.
The probability of covering no set in the support of $X$ is therefore
at most $10^{-\lceil2h\ln D\rceil}\le D^{-3h}$. Use
Lemma~\ref{lem:offer} with $\sidx=p$ and $\pkeep=1$, which is possible
since $\sreq/(p\kappa^{r-1})=hL^3/\rho\le1/L$. Under the reference
distribution the receiver now fails to cover any such set with
probability at most
\[
                   D^{-3h}+he^{-\rho/4}<D^{-h}.
\]
By~\eqref{eq:hyp} with all $h$ slots, the actual failure probability is
less than one.
\end{proof}

We may thus assume $\rho<hL^4$. When conditioning the receiver, we
allow up to
\[
     \hexc=\lfloor\hnext/L^5\rfloor
\]
\emph{exceptional} slots. Since $h>\rho/L^4$ and
$\rho\ge H^{\varepsilon/r-o(1)}$, both $\hnext$ and $\hexc$ grow at
least as a fixed power of $H$. We will use
\begin{equation}\label{eq:scales}
        L^{10}(1+h/\rho)=o(\hexc) \qquad\text{and}\qquad L^3\hexc=o(\hnext).
\end{equation}
The first relation holds because $\hexc\rho/h$ is of the order of
$\rho/(H^{\varepsilon/(2r)}L^5)$. Figure~\ref{fig:descent} shows the
steps of one reduction.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    proofstage/.style={rectangle,inner sep=4pt,align=center,draw=deepblue!75,
                 fill=deepblue!4,text width=4.3cm,minimum height=1.5cm},
    flow/.style={draw=sea,line width=.9pt,-{Stealth[length=5pt]}},
    bypass/.style={draw=rust,dashed,line width=.85pt,-{Stealth[length=5pt]}}]
\node[proofstage] (prepare) at (0,0)
    {\textbf{Prepare} (\ref{sec:prepare})\\ Check the receiver on small sets of slots.};
\node[proofstage] (sample) at (5.55,0)
    {\textbf{Reveal} (\ref{sec:reveal})\\ Write the receiver as $P\cup Q$ and reveal $P$.};
\node[proofstage] (fix) at (11.1,0)
    {\textbf{Shorten} (\ref{sec:reduce-r})\\ Use $P$ to meet all but at most $\hnext$ requests.};
\node[proofstage] (freeze) at (11.1,-2.6)
    {\textbf{Condition} (\ref{sec:reduce-r})\\ Fix $P$ and the values of $Q$ on a few exceptional slots.};
\node[proofstage] (restrict) at (5.55,-2.6)
    {\textbf{Restrict again} (\ref{sec:reduce-s})\\ Use the remaining requests to restrict the receiver.};
\node[proofstage,draw=sea,fill=sea!8] (output) at (0,-2.6)
    {\textbf{Smaller instance}\\ At most $\hnext$ slots, no hit, same hypotheses.};
\draw[flow] (prepare)--(sample);
\draw[flow] (sample)--(fix);
\draw[flow] (fix)--(freeze);
\draw[flow] (freeze)--(restrict);
\draw[flow] (restrict)--(output);
\draw[bypass] (prepare)--node[fill=white,text=rust,inner sep=2pt,font=\footnotesize]
  {if a bad restriction occurs often} (output);
\end{tikzpicture}
\caption{One reduction. The dashed arrow applies
Lemma~\ref{lem:restrict} directly. Along the longer route, we must
prepare the sender for every possible set of exceptional slots before
conditioning determines which slots are exceptional.}\label{fig:descent}
\end{figure}

\subsection{A restriction lemma}\label{sec:prepare}
We will need to fix the receiver on a few slots while keeping the sender
spread on the others. If this often fails, the offending slots already
yield a smaller instance. We state the argument symmetrically, since we
will later exchange the roles of sender and receiver.

An \emph{assignment} specifies at most one value per slot and
\emph{occupies} the slots where it specifies a value. We identify it
with its set of slot--value pairs. At each occupied slot, the sender's
value is its request. The receiver occupies every slot, and its value is
the set of its indices there, possibly empty. Two assignments, one of
each kind, \emph{agree} if the receiver meets the request at every slot
that both occupy. Write $\kappa_v$ for the spread factor of a value $v$
at its slot. By~\eqref{eq:hyp} the initial factors are $\kappa^r$ for a
request and $D\Pr_{\mathrm{ref}}[v]$ for a receiver value $v$, where
$\Pr_{\mathrm{ref}}[v]$ is its probability at that slot.

Let $Y$ and $Z$ be the two random assignments, in either order. A
\emph{prescription} is an assignment $y$ of values of $Y$ on at most
$\hnext$ slots. It is a \emph{restriction} of an assignment if it is
contained in it. Sample the possible values of $Z$ at rates
$L^2\kappa_v$. Define the \emph{coverage} $\cov(y)$ as the probability
that some assignment in the support of $Z$ agrees with $y$ and has
every value outside the slots of $y$ in the sample. Call a prescription
on $j$ slots \emph{bad} if
\[
             \cov(y)<\theta_j=\frac34-\frac{\ln(1+j)}{4\ln(1+\hnext)},
\]
and \emph{good} otherwise. The empty prescription is good by
Section~\ref{sec:tools}. The decreasing thresholds ensure a gap in
coverage between a minimal bad prescription and each proper subset.

\begin{lemma}[Restriction]\label{lem:restrict}
If $Y$ has a bad restriction with probability at least $1/100$, then
on some $k$ slots, $1\le k\le\hnext$, there are two random assignments
with values of $Y$ and $Z$, respectively, such that no pair from their
supports agrees. Both are spread with factors $L^4(h/k)\kappa_v$.
\end{lemma}
\begin{proof}
Whenever $Y$ has a bad restriction, choose an inclusion-minimal one.
It is nonempty. Since $\sum_{j\ge1}2^{-j}=1$, for some
$1\le j\le\hnext$ the probability of choosing a restriction on $j$
slots is at least $1/(100\cdot2^j)$. Thus some set $J$ of $j$ slots
occurs with probability at least $1/(100\cdot 2^j\binom hj)$. Condition
on this event and write $Y_J$ for the chosen restriction.

Among the sets $y_0$ that $Y_J$ contains with positive probability,
choose one maximizing
\[
       \frac{\Pr[y_0\subseteq Y_J]}{\prod_{v\in y_0}(1000h\kappa_v/j)} .
\]
The empty set gives the value one. A set that occupies all of $J$ gives
at most $100\cdot 2^j\binom hj(j/(1000h))^j<1$, because $Y$ is spread.
Thus $y_0$ leaves a nonempty set $K$ of $k$ slots in $J$ unoccupied.
Condition on $y_0\subseteq Y_J$ and let $Y'$ be the restriction to $K$.
Comparing the maximum with the ratio for $y_0\cup u$, for each set $u$
of values on $K$, shows that $Y'$ is spread with factors $1000h\kappa_v/j$.

Expose the sample of $Z$-values outside $J$. Keep the assignments in
the support of $Z$ that agree with $y_0$ and whose values outside $J$
are all sampled. Let $\mathcal F$ consist of their restrictions to $K$.
Let $a$ be the probability that a fresh sample on $K$ covers a member
of $\mathcal F$, and $b$ the probability that $Y'$ agrees with one.
Averaging over the sample outside $J$ gives
$\E a=\cov(y_0)$ and $\E b=\E_{Y'}\cov(y_0\cup Y')$.
By minimality, $y_0$ is good and $y_0\cup Y'$ is always bad. Hence
$\E(a-b)$ is at least
\[
        \theta_{j-k}-\theta_j
          \ \ge\ \frac{k}{8j\ln(1+\hnext)}=:\eta .
\]
Fix an outside sample for which $a-b\ge\eta$. Then $a\ge\eta$ and
$1-b\ge\eta$. Choose a covered member of $\mathcal F$ conditional on
success, and condition $Y'$ on agreeing with no member of $\mathcal F$.
No pair from the resulting supports agrees. By Section~\ref{sec:tools}
the two spread factors are at most $L^2\kappa_v/\eta$ and
$1000h\kappa_v/(j\eta)$, respectively. Both are at most
$L^4(h/k)\kappa_v$ for large $H$.
\end{proof}

First take $Y$ to be the receiver and $Z$ the sender. If the receiver
has a bad restriction with probability at least $1/100$,
Lemma~\ref{lem:restrict} gives an instance on $k\le\hnext$ slots without
a hit. This completes the reduction. Indeed, the receiver's density
bound per slot grows by a factor of $L^4h/k$, increasing $\ln D$ by
$O(L)$. The new sender factor $\kappa_{\mathrm{new}}^r=L^4(h/k)\kappa^r$
gives
\[
 \frac{(p/\kappa_{\mathrm{new}})^r}{k}
 \ =\ \frac{p^r}{k L^4(h/k)\kappa^r}
 \ =\ \frac1{L^4}\,\frac{\rho^r}{h}.
\]

Otherwise, with probability at least $0.99$ all restrictions of the
receiver are good. Fix any good $B_V$ with $|V|\le\hnext$. Since
$\theta_{|V|}\ge1/2$, with probability at least $1/2$ a direct sample
at rate $L^2\kappa^r$ covers the requests outside $V$ of some set in
the support of $X$ whose requests in $V$ are met by $B_V$.
Conditional on success, choose such a set and delete its requests in
$V$. Call the resulting random set the \emph{prepared sender} for
$V,B_V$. It is spread with factors $2L^2\kappa^r\le L^3\kappa^r$.
For each set in its support fix a \emph{completion} in the support of
$X$ by restoring the deleted requests of one such choice.

\subsection{What a preliminary sample reveals}\label{sec:reveal}
Write the receiver as $B=P\cup Q$. We use the preliminary sample $P$
to meet most requests and reserve $Q$ for the rest. To control the
density of $Q$ after revealing $P$, we bound the joint density of $P$
and the restriction $Q_J$ for every set $J$ of slots. The bound
$h\ln D$ on the log density of the full receiver would be too large for
small $J$. We replace it by a term proportional to $|J|$ and an
additive error of at most $\hexc$.

Put
\[
     \tau=L^9/\rho\qquad\text{and}\qquad p'=\frac{p(1-\tau)}{1-p\tau} .
\]
Then $\tau=o(1)$ and $p'\ge p/2$. Under the reference distribution,
take independent index samples $P$ and $Q$ at rates $p\tau$ and $p'$.
Their union $B$ is an index sample at rate $p$. Conditional on $B$,
each index of $B$ belongs to $P$ independently with probability $\tau$.
For the actual distribution, draw $B$ according to the receiver's law
and keep the same conditional law of $(P,Q)$ given $B$. Thus the density
of the pair relative to the reference distribution is $f(P\cup Q)$,
where
\[
  f(b)=\frac{\Pr[B=b]}{\Pr_{\mathrm{ref}}[B=b]}\le D^h
\]
by~\eqref{eq:hyp}.

\begin{lemma}[Revealing a sample]\label{lem:reveal}
Let $f_J$ be the density of $(P,Q_J)$ relative to the reference
distribution. With probability $1-o(1)$ under the actual distribution,
\begin{equation}\label{eq:reveal}
                  \ln f_J(P,Q_J)\le L^3|J|+\hexc
                  \qquad\text{for all sets $J$ of slots simultaneously.}
\end{equation}
\end{lemma}
\begin{proof}
First consider a single bit, equal to one with probability $p$.
Independently, reveal the bit with probability $\tau$ and report
nothing otherwise. Put
\[
 \zeta=\frac{1}{1+\ln(1/p)} .
\]
We claim that every nonnegative function $u$ of the bit satisfies
\begin{equation}\label{eq:onebit}
   \bigl\|\E[u\mid\text{observation}]\bigr\|_{1+\zeta}
   \ \le\ \|u\|_{1+6\tau\zeta} ,
\end{equation}
where the subscripts denote the orders of the norms. By homogeneity,
assume $\E u=1$. Then $u\le1/p$ since $p\le1/2$. The function
$x^{1+6\tau\zeta}-\tau x^{1+\zeta}$ is convex on $[0,1/p]$. Indeed,
the ratio of the second derivative of the subtracted term to that of
the first term is
\[
 \frac{\tau(1+\zeta)\zeta\,x^{\zeta-1}}
      {(1+6\tau\zeta)\,6\tau\zeta\,x^{6\tau\zeta-1}}
 =\frac{1+\zeta}{6(1+6\tau\zeta)}\,x^{\zeta-6\tau\zeta}
 \le\frac{2e}{6}<1
 \qquad(0<x\le1/p)
\]
for large $H$, since $6\tau<1$ and $p^{-\zeta}\le e$.
The conditional mean is $u$ when the bit is revealed and one otherwise.
Jensen's inequality therefore gives
\[
 \E\bigl(\E[u\mid\text{observation}]\bigr)^{1+\zeta}
 =1-\tau+\tau\E u^{1+\zeta}\le\E u^{1+6\tau\zeta}.
\]
This implies~\eqref{eq:onebit} since the right-hand side is at least
one and $6\tau\le1$. Reporting zero when the bit is hidden only
coarsens the observation, so Jensen's inequality again gives the same
bound. This last observation is precisely the membership bit in $P$.

The bound extends to independent bits observed independently.
Indeed, put $a=1+6\tau\zeta$ and $b=1+\zeta$. Apply~\eqref{eq:onebit}
one coordinate at a time, using Minkowski's inequality in the form
\[
  \bigl\|\,\|v(x,y)\|_{L^a(x)}\,\bigr\|_{L^b(y)}
  \le \bigl\|\,\|v(x,y)\|_{L^b(y)}\,\bigr\|_{L^a(x)}
  \qquad (a\le b)
\]
to move each input norm past the remaining observation norms.

Now fix $J$. The pair $(P,Q_J)$ determines $B_J$ and reveals only the
observations in $P$ outside $J$. In particular,
$f_J=\E_{\mathrm{ref}}[f(B)\mid P,Q_J]$. Let $f^*$ be the density of
$B_J$ relative to the reference distribution and fix a value of $B_J$
with $f^*>0$. As a function of the bits outside $J$, the ratio $f/f^*$
has reference mean one and is at most $D^h/f^*$. Its norm of order
$1+6\tau\zeta$ is therefore at most $(D^h/f^*)^{6\tau\zeta}$.
Applying~\eqref{eq:onebit} to these bits and averaging over $B_J$ gives
\[
 \E_{\mathrm{ref}} f_J^{1+\zeta}
 \le D^{12\tau\zeta h}\,\E_{\mathrm{ref}}(f^*)^{1+\zeta-12\tau\zeta}
 \le \exp\!\big(\zeta|J|\ln D+12\tau\zeta h\ln D\big).
\]
Here $1+\zeta\le2$, $12\tau\le1$ for large $H$, $f^*\le D^{|J|}$
and $\E_{\mathrm{ref}}f^*=1$. The left-hand side equals $\E f_J^\zeta$
under the actual distribution. By Markov's inequality,
\[
     \ln f_J\le|J|\ln D+12\tau h\ln D+4(|J|+1)L/\zeta
\]
except with probability $e^{-4(|J|+1)L}$. These probabilities sum to
$o(1)$ over all $J$, since there are at most $H^j\le e^{jL}$ sets of
$j$ slots. For large $H$ we have $p=\rho\kappa\ge1/q\ge H^{-4}$, so
$1/\zeta=O(L)$. Finally $\tau h\ln D\le L^{10}h/\rho=o(\hexc)$
by~\eqref{eq:scales}, which proves~\eqref{eq:reveal}.
\end{proof}

\subsection{Reducing the number of requests}\label{sec:reduce-r}
We represent each request by one index, use Lemma~\ref{lem:sample} to
leave at most $\hnext$ indices uncovered by $P$, then restore their
requests. To keep these requests spread, we average over the filter
\emph{after} fixing $P$. Each remaining request must both survive
the filter and supply one of the remaining indices.

Fix $V$ with $|V|\le\hexc$ and a good restriction $B_V$. Consider the
prepared sender for $V,B_V$. Draw a filter with parameter
$\pkeep=\kappa^{r-1}$ independently of $P$. For each set in the
prepared sender's support whose requests all survive the filter,
choose one index from each request. We call any set obtained this way
a \emph{projection}.

An index sample contains a projection precisely when the filtered
sample covers some set in the prepared sender's support. A direct
sample at rate $\sreq=L^5\kappa^r$ covers such a set with probability
$1-o(1)$ by Section~\ref{sec:tools}, since the prepared sender is spread
with factors $L^3\kappa^r$. Take $\sidx=L^6\kappa$. Then
$\sreq=\sidx\pkeep/L$, so by Lemma~\ref{lem:offer} replacing the direct
sample increases the failure probability by at most $he^{-L^6/4}=o(1)$.
Call a filter \emph{good} if, for this fixed filter, the index sample
contains a projection with probability at least $1/4$. A random filter
is thus good with probability $1-o(1)$. For each good filter, choosing a
projection contained in the sample conditional on success gives spread
factors $4\sidx$.

Under the reference distribution, $P$ outside $V$ is an index sample
at rate $p\tau=L^9\kappa>2^{30}(4\sidx)\log(2H)$ for large $H$. For
each good filter, the second refinement of Lemma~\ref{lem:sample}
therefore gives the following conclusion except with probability
$2^{-\Omega(\hnext)}$ over $P$. There exists a random set $R$ of at
most $\hnext$ indices, spread with factors $8\sidx$, such that every
set in its support extends to a projection by adding indices of $P$.
Call $R$ a \emph{remainder} and say the filter \emph{succeeds} for $P$
when such an $R$ exists.

Let $u(P)$ be the probability over the filter that it is good but
fails for $P$. Call $P$ \emph{suitable} for $V,B_V$ if $u(P)\le1/4$.
Since $\E_{\mathrm{ref}}u(P)\le2^{-\Omega(\hnext)}$, Markov's
inequality gives $\Pr_{\mathrm{ref}}[u(P)>1/4]\le2^{-\Omega(\hnext)}$.
For suitable $P$, a random filter is good and succeeds with probability
at least $1/2$.

Fix a suitable $P$. Draw a filter conditional on being good and
succeeding, and draw $R$ from a corresponding remainder distribution.
Extend $R$ to a projection using indices of $P$ and choose a set of
retained requests giving this projection. Keep only the requests whose
chosen indices belong to $R$. This \emph{shortened sender} has at most
$\hnext$ requests. All other requests in its completion are met by $P$
outside $V$ and by $B_V$ inside $V$.

Consider $j\ge1$ given requests in distinct slots. The probability
that all survive the filter is $\pkeep^j$ before conditioning, hence
at most $2\pkeep^j$ afterwards. Given the filter, there are $r^j$ ways
to choose one index per request. Each choice lies in $R$ with
probability at most $(8\sidx)^j$. Thus the shortened sender contains
all $j$ requests with probability at most
\begin{equation}\label{eq:restore}
          2\pkeep^j\, r^j(8\sidx)^j\le (L^8\kappa^r)^j .
\end{equation}

We choose $V$ only after fixing $P$, so the construction must work
simultaneously for all $V$ with $|V|\le\hexc$. Say that $(P,Q_V)$
\emph{fails} if $B_V=P_V\cup Q_V$ is good but $P$ is unsuitable for
$V,B_V$. Under the reference distribution, conditioning on $P_V,Q_V$
fixes $B_V$ and leaves the law of $P$ outside $V$ unchanged. Hence the
reference failure probability is $2^{-\Omega(\hnext)}$, with no need
to sum over the values of $P_V,Q_V$. On the event~\eqref{eq:reveal},
$f_V(P,Q_V)\le\exp((L^3+1)\hexc)$. Under the actual distribution the
probability that~\eqref{eq:reveal} holds and some $(P,Q_V)$ fails is
therefore at most
\[
 \underbrace{\exp(O(\hexc\ln H))}_{\text{sets }V}\,
 \underbrace{\exp((L^3+1)\hexc)}_{\text{density}}\,
 \underbrace{2^{-\Omega(\hnext)}}_{\text{reference failure probability}}
 =o(1)
\]
by~\eqref{eq:scales}.

Let $\mathcal E$ be the event that every receiver restriction is good,
\eqref{eq:reveal} holds, no pair $(P,Q_V)$ fails, and the density
$f_\varnothing(P)$ of $P$ is at least $e^{-L}$. The last condition
excludes probability at most $e^{-L}$ under the actual distribution,
so $\Pr[\mathcal E]>3/4$. Fix $P$ with
$\Pr[\mathcal E\mid P]\ge1/2$ and condition on $P$ and $\mathcal E$.
Write $f'_J$ for the resulting density of $Q_J$ relative to an index
sample at rate $p'$. Since
$f'_J\le f_J/(f_\varnothing(P)\Pr[\mathcal E\mid P])$, we have
\[
          \ln f'_J\le L^3|J|+\hexc+L+\ln 2
          \qquad\text{for every set $J$ of slots.}
\]

To absorb the additive terms, choose a set $V$ of slots and a value
$Q'$ of $Q_V$ that maximize
\[
                 \ln f'_V(Q')-2L^3|V|.
\]
The empty set gives zero, so $L^3|V|\le\hexc+L+\ln2$ and hence
$|V|\le\hexc$. Condition further on $Q_V=Q'$. For $J$ disjoint from
$V$, comparison with $V\cup J$ shows that the new density of $Q_J$ at
any value $z$ is
\[
  \frac{f'_{V\cup J}(Q',z)}{f'_V(Q')}\le e^{2L^3|J|}.
\]

Now $P$ and $Q'$ determine $B_V$. By $\mathcal E$ this restriction is
good and $P$ is suitable for $V,B_V$. Use the shortened sender and the
receiver $Q$ on the slots outside $V$. They admit no hit, since any
such hit would give one in the original instance by restoring the
completion and using $P\cup Q$ as receiver. The new reference rate is
$p'\ge p/2$ and the receiver's density bound is $e^{2L^3}$ per slot.
The sender has at most $\hnext$ requests and spread factors
$L^8\kappa^r$ by~\eqref{eq:restore}.

\subsection{Reducing the number of slots}\label{sec:reduce-s}
Each set in the shortened sender's support is small, but their union
may still occupy many slots. Apply Lemma~\ref{lem:restrict} again, this
time with the shortened sender as $Y$ and the receiver as $Z$. Each
set in the sender's support is itself a prescription of coverage zero,
since no receiver meets all its requests. Thus the sender always has
a bad restriction.

We keep $L$ and $\hnext$ unchanged, since the proof of
Lemma~\ref{lem:restrict} requires only $L\ge\ln H$ and $\hnext\le H$.
Use the factors $L^8\kappa^r$ for requests and
$e^{2L^3}\Pr_{\mathrm{ref}}[v]$ for receiver values, now at reference
rate $p'$. The lemma gives an instance on $k\le\hnext$ slots without a
hit. The logarithm of its density bound per slot is at most
$2L^3+\ln(L^4h/k)=H^{o(1)}$, and the sender's factor is at most
$L^{12}\kappa^r h/k$. Since $p'\ge p/2$,
\[
             \frac{(p')^r}{k\,L^{12}\kappa^r h/k}
             \ge \frac{\rho^r/h}{2^rL^{12}}\ge H^{\varepsilon-o(1)} .
\]
This completes the reduction and proves Lemma~\ref{lem:hit}.
\hfill$\square$

\subsection{Applying the hitting lemma}\label{sec:apply}

We now modify the construction of Section~\ref{sec:construction} to
prove Theorem~\ref{thm:hard}. Fix an integer $r\ge3$. Choose a constant
$C$ large enough that the paths in Lemma~\ref{lem:pair} have at most
$H=\lceil C\log t\rceil$ slots. Put
\[
 \omega=\lceil\log H\rceil,\qquad G=2^{\lceil\log(H\omega)\rceil},
 \qquad q_0=\lceil H^{1/(r-1)}\rceil,\qquad q=q_0^r .
\]
The ratio $q/G=\Theta_r(q_0/\omega)$ is large enough to apply
Lemma~\ref{lem:hit} and small enough to check deferrals with only
$O_r(q^2)$ blocks per slot.

\medskip\noindent\textbf{Symbols.}
A symbol consists of a vector in $\F_G^H$ and $r$ components, each with
a control in $[q]$ and a table. A table has one \emph{column}
$[q]\to[G]$ for each of the $\nlab$ labels. An index \emph{carries} a
label if the corresponding entry in its column is one. An index
carrying no label is \emph{blank}. In a uniform random table each
index carries each label independently with probability $1/G$.
We need a short description that isolates a control from all other
nonblank indices.

\begin{lemma}[Isolating sets]\label{lem:isolate}
There is a family $\cC$ of $O_r(q_0)$ subsets of $[q]$ for which at
least half of all tables are \emph{good}. In a good table each index
carries at most one label, and for every $c\in[q]$ some member of
$\cC$ contains $c$ and no other nonblank index.
\end{lemma}
\begin{proof}
In a uniform random table the probability that some index carries two
labels is at most $\binom{\nlab}{2}q/G^2=o(1)$. The expected number
of nonblank indices is at most $\nlab q/G$. By Markov's inequality,
this number exceeds $\nnb=\lceil4\nlab q/G\rceil$ with probability at
most $1/4$.

Draw $\lceil8\nnb\ln(2q)\rceil=O_r(q_0)$ independent subsets of $[q]$,
including each index independently with probability $1/(2\nnb)$.
Fix a table with at most $\nnb$ nonblank indices and a control $c$.
Each subset contains $c$ and avoids all other nonblank indices with
probability at least $(1-1/(2\nnb))^{\nnb}/(2\nnb)\ge1/(4\nnb)$.
A union bound over $c$ gives failure probability at most
$q\exp(-2\ln(2q))=1/(4q)$. Averaging over the subsets gives a family
for which at least half the tables are good.
\end{proof}

Fix such a family $\cC$. We use all combinations of a vector, $r$
controls and $r$ good tables. Thus these parts are independent in a
uniform random symbol.

\medskip\noindent\textbf{Tests.}
The first control selects the stacking axis and serves in the guard
rule. When two first controls agree, the bit rule compares encodings of
the entire symbols except for that control. In each component where
the controls differ, the sending type's control selects an index in
the receiving type's table. A label there gives a mark. We modify the
rule of Section~\ref{sec:rule} as follows.
\begin{itemize}
\item Only a root mark in the first component suppresses the guard rule.
\item A mark at $i$ that points to $j$ defers if the ordered pair has
a mark in \emph{some} component at $j$ whose predecessor leads to $i$.
\item Two marks of the same ordered pair at the same slot enable the
default test if their predecessors differ. Distinct ports count as
different predecessors even when they lead to the same neighbor.
\end{itemize}

For the first part of Lemma~\ref{lem:path}, suppose two distinct types
enable no test. At the first slot where they differ, the bit and guard
rules force a root mark in the first component. Follow the marks while
they defer, each time choosing a mark whose predecessor leads back.
The first repeated slot would have two marks with different
predecessors, enabling the default test. Thus some mark does not defer
and enables a test, a contradiction.

In the second part, require the types to differ in every control at
each slot of $S$. Require a root mark in the first component, at least
one mark in each subsequent slot of the path, the same path label for
all marks at a slot, and no other marks. Equal labels have equal
predecessors, so the original proof applies.

\medskip\noindent\textbf{Blocks.}
Keep the guard and bit blocks for the first component and use terminal
blocks for each component and control. To check whether a mark at $i$
fails to defer to a neighbor $j$, we must avoid listing all $q^r$
control tuples at $j$. Instead, a \emph{link block} specifies a
component and control at $i$, a port of $i$ leading to $j$, and a tuple
$(C_1,\ldots,C_r)\in\cC^r$. The block implements the default test.
\begin{itemize}
\item A box owns the block if it has the specified control in the
specified component at $i$. An owner is active if its control in
component $k$ at $j$ belongs to $C_k$ for every $k$.
\item For a nonowner, let $I_k$ consist of the indices in component
$k$ at $j$, other than its own control there, carrying labels whose
predecessors lead to $i$. The nonowner is active if the specified
control at $i$ selects a label with the specified port as successor
and $C_k\cap I_k=\varnothing$ for every $k$.
\end{itemize}
If both boxes are active, the owner's control in each component $k$ at
$j$ lies outside $I_k$, so the mark does not defer. Conversely, if the
mark does not defer, each such control lies outside $I_k$. Since all
indices in $I_k$ are nonblank, Lemma~\ref{lem:isolate} supplies a set
$C_k$ containing the control and disjoint from $I_k$. Both boxes are
then active in the corresponding block.

To detect different predecessors, add a block implementing the default
test for each choice of two distinct components, a control in each and
a pair of labels with different predecessors. A box with the specified
controls owns the block and is active. A nonowner is active if both its
controls differ from the specified ones and the specified indices carry the two
labels in the corresponding tables. Comparing ports by number keeps
the block count independent of the slot.

Every symbol again owns the same number $\nblk$ of blocks. Two boxes
that differ in every control at a slot own no common block there.
With this $\nblk$, the lengths and words of Section~\ref{sec:geometry}
still satisfy~\eqref{eq:words}, and Lemmas~\ref{lem:geo}
and~\ref{lem:yes} still hold. In Definition~\ref{def:spread}, let
$c_i,T_i$ denote the $r$ controls and $r$ good tables at $i$. Replace
the last factor of~\eqref{eq:prob} by the probability of $E$ under
independent uniform controls and good tables. The argument of
Section~\ref{sec:cap} now applies once we prove Lemma~\ref{lem:pair}
for the new symbols.

\medskip\noindent\textbf{Choosing a pair.}
As in Section~\ref{sec:pair}, split at a median of the first control
at $i_0=\min S$ and choose a path and its labels. We seek the path
label in the first component at $i_0$ and in at least one component
of each subsequent slot, with no other marks.

Encode each type by a control element for each component of each free
slot, a guard element for each free slot except $i_0$, and an index
element for each tuple of a free slot, a component, a label and an
index carrying that label. For receiving types, modify the encoding
in the first component at $i_0$ and in all components at subsequent
slots of the path. In each such component replace the index elements
for the path label by one \emph{column element}, whose value is the
entire column for that label. Distinguish these column elements and
the corresponding control elements of the sending types.

Across the two sides, a control element conflicts with an equal control
element and with any index element in the same slot and component whose
index equals the control. Guard elements conflict as before, and column
elements conflict with nothing. Each element conflicts with at most
$1+\nlab$ others. Toss independent coins for the conflicts as in
Section~\ref{sec:pair}. On each side the elements are independently
available with probability at least $2^{-(1+\nlab)}$. Any retained
pair differs in all controls on $S$ and all guards on
$S\setminus\{i_0\}$, and has no unwanted marks.

By~\eqref{eq:prob}, the spread factors for control, guard, index and
column elements are $O(1/q)$, $O(1/G)$, $O(1/G)$ and $O(G^{-q})$,
respectively. Restricting to good tables costs at most a factor of two
per table. Each type has at most $t^2$ elements, of which $O_r(H)$ are
distinguished. Put $K=\omega^2$ and sample the distinguished control
and column elements at rates $K/q$ and $K/G^q$, respectively. Together
with the coins, these rates dominate those in the first refinement of
Lemma~\ref{lem:sample}, since $G$ grows faster than $\log t$ and $K$
faster than $\log H$. As in Section~\ref{sec:pair}, fix the coins so
that on each side, with probability at least $1/2$, the sample contains
all distinguished elements of some retained type. Conditional on this
event, choose such a type. By Section~\ref{sec:tools} its distinguished
elements are spread with factors $2K/q$ and $2K/G^q$.

Only the first component can suppress the guard rule, so we handle
$i_0$ separately. Let $F$ be the set of controls that occur in
the sending type's first component at $i_0$ with probability at least
$1/(2q)$. Their total probability is at least $1/2$, and each occurs
with probability at most $2K/q$, so $|F|\ge q/(4K)$. The receiving
type's distinguished column at $i_0$ has density at most $2K$ relative
to a uniform column. The probability that no index in $F$ carries the
path label is therefore at most
\[
              2K(1-1/G)^{|F|}\le 2K e^{-q/(4KG)}<1/2 .
\]
Thus some $c\in F$ carries the label with probability at least $1/(2q)$.
Condition the sending type on having control $c$ and the receiving
type on carrying the label at $c$. This gives the root mark and
settles the case of a one-slot path.

On the remaining $h\le H$ slots of the path we apply
Lemma~\ref{lem:hit}. The sender requests its tuple of $r$ controls at
each slot. The receiver includes $(i,j,c')$ if index $c'$ in component
$j$ at slot $i$ carries the path label. Specifying requests at $s\ge1$
distinct slots together with the control $c$ at $i_0$ fixes $rs+1$
distinguished elements. After conditioning, the probability of these
requests is at most
\[
                 2q(2K/q)^{rs+1}\le (8K^2/q)^{rs}.
\]
This gives the first bound in~\eqref{eq:hyp} with $\kappa=8K^2/q$.
The receiving type's distinguished columns in $s$ slots have density at
most $2q(2K)^{rs}$ relative to independent uniform columns, where $2q$
accounts for conditioning at $i_0$. Passing to the indices carrying
the path label preserves this upper bound. Thus the second bound
in~\eqref{eq:hyp} holds with $p=1/G$ and $D=2q(2K)^r$. We have
$\ln D=O_r(\ln H)$, $q\le H^4$ and
\[
         \frac{\rho^r}{h}\ge \frac{(q/(8K^2G))^r}{H}
           =H^{1/(r-1)-o(1)} .
\]
Lemma~\ref{lem:hit} gives a pair of types with a mark carrying the
path label at every remaining slot of the path. Together with the
root mark and the exclusions, this proves Lemma~\ref{lem:pair} for
the new symbols.

\medskip\noindent\textbf{Dimension.}
A symbol takes $O_r(q\log H)$ bits to encode, and $|\cC|^r=O_r(q)$.
Counting the guard, bit, terminal and link blocks and those for
different predecessors gives
\[
   O_r\bigl(qG+q^2\log H+q+q|\cC|^r+q^2\bigr)=O_r(q^2\log H)
\]
blocks per slot. Each block has $O_r(\log H)$ axes, so
\[
 \dcore=O_r(tq^2\log^2 H)=O_r(t H^{2+2/(r-1)}\log^2 H).
\]
Choose $r$ with $2/(r-1)<\xi$ and put
$t=\lfloor d/(\log d)^{2+\xi}\rfloor$. Then $\dcore=o(d)$, since
$\log H=O(\log\log d)$. The proof of Proposition~\ref{prop:prelim}
applies with $\delta=1/(10\dcore)$. One more axis equalizes the
volumes. We pad the remaining axes with unit lengths. A finite search
depending only on $d$ and $\xi$ finds the slot graph, the guards and
$\cC$. The rest of the reduction takes polynomial time for fixed $d$
and $\xi$. The gap $\tfrac12(1/(6\gamma))^t$ yields
Theorem~\ref{thm:hard}, and Lemma~\ref{lem:lp} holds unchanged.
\hfill$\square$

\clearpage

\section{The optimal interval bound and the base \texorpdfstring{$29/19$}{29/19}}\label{sec:interval}

By choosing $M$ suitably, we can guarantee a score arbitrarily close
to $19/29$ with an $M$-atomic scheme. Even more general rounding rules cannot do better.

\begin{lemma}[Upper bound]\label{lem:upper}
Let $\mu$ be a random measure on $(0,1]$ of total mass at most one, and
let $\ell\mapsto\hat\ell\ge\ell$ be a rounding of lengths that takes
only finitely many values on $[\ell_0,1]$ for every $\ell_0>0$. If
$\E\fl{\mu(I)/\hat\ell}\ge\sstar$ for every interval $I\subseteq(0,1]$,
where $\ell$ is the length of $I$, then $\sstar\le19/29$. In
particular, no $M$-atomic scheme guarantees more than $19/29$.
\end{lemma}

\begin{lemma}[Lower bound]\label{lem:lower}
For every rational $\tau$ with $0<\tau<1/100$ there are a positive
integer $M$ and an $M$-atomic scheme with strip width $1/120$ that
guarantees $19/29-2\tau$.
\end{lemma}

Theorem~\ref{thm:alg} follows from Lemmas~\ref{lem:lower}
and~\ref{lem:transfer}. Choose $\tau$ so small that
$(19/29-2\tau)^{-d}\le(29/19)^d+\varepsilon/2$ and
$(19/29-2\tau)^{1-d}\le2(29/19)^{d-1}$, and apply
Lemma~\ref{lem:transfer} with accuracy $\varepsilon/2$. Since the strip
width is fixed, the implied constant for knapsack is absolute.

Concentrating mass near the ends gives extra copies to short
intervals at the expense of longer ones. The conditions for equality suggest a family of $29$ measures,
ten at each end and nine in the middle. With a sufficiently small
perturbation, these measures give any fixed interval at least $19$
copies in total.
How small the perturbation must be depends on the interval. We obtain
a uniform bound by mixing finitely many perturbations.

\subsection{Counting additional copies}\label{sec:extras}

\begin{proof}[Proof of Lemma~\ref{lem:upper}]
Multiply positions, masses and rounded lengths by six. We now work on
$(0,6]$ with total mass at most six, and the score
$\score(I)=\fl{\mu(I)/\hat\ell}$ of every interval still has expectation
at least $\sstar$. Since rounding takes only finitely many values away
from zero, every length sufficiently close to an integer $k$ from below
rounds up to at least $k$.

Fix a sufficiently small $\varepsilon>0$. For each end
$e\in\{\lft,\rgt\}$ let $\bar e$ denote the opposite end. At $e$ take
a narrow interval $N_e$ of length $1-2\varepsilon$ and a wide interval
$W_e$ of length $2+\varepsilon$. As usual, all intervals are open on the
left and closed on the right. Complements are relative to $(0,6]$.
The central intervals
\[
 C_e=(0,6]\setminus(N_e\cup W_{\bar e})\qquad\text{and}\qquad
 C_{\mmid}=(0,6]\setminus(N_{\lft}\cup N_{\rgt})
\]
have lengths $3+\varepsilon$ and $4+4\varepsilon$
(Figure~\ref{fig:ends}). Brackets denote indicators.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=2.1cm,y=.52cm,font=\small,
   nar/.style={draw=sea,fill=sea!22,line width=.6pt},
   wid/.style={draw=deepblue,fill=deepblue!12,line width=.6pt},
   gap/.style={draw=rust,fill=rust!10,line width=.6pt}]
\foreach \x in {0,...,6} {\draw[slate!30,line width=.35pt] (\x,-.3)--(\x,5.6); \node[below] at (\x,-.3) {$\x$};}
\draw[nar] (0,4.6) rectangle (.86,5.3) node[midway] {$N_{\lft}$};
\draw[nar] (5.14,4.6) rectangle (6,5.3) node[midway] {$N_{\rgt}$};
\draw[gap] (.86,4.6) rectangle (5.14,5.3) node[midway] {$C_{\mmid}$};
\draw[wid] (0,3.3) rectangle (2.07,4.0) node[midway] {$W_{\lft}$};
\draw[wid] (3.93,3.3) rectangle (6,4.0) node[midway] {$W_{\rgt}$};
\draw[nar] (0,2.0) rectangle (.86,2.7) node[midway] {$N_{\lft}$};
\draw[gap] (.86,2.0) rectangle (3.93,2.7) node[midway] {$C_{\lft}$};
\draw[wid] (3.93,2.0) rectangle (6,2.7) node[midway] {$W_{\rgt}$};
\draw[wid] (0,.7) rectangle (2.07,1.4) node[midway] {$W_{\lft}$};
\draw[gap] (2.07,.7) rectangle (5.14,1.4) node[midway] {$C_{\rgt}$};
\draw[nar] (5.14,.7) rectangle (6,1.4) node[midway] {$N_{\rgt}$};
\end{tikzpicture}
\caption{The test intervals for the upper bound. Each central interval
lies between two narrow intervals or between a narrow and a wide one.}
\label{fig:ends}
\end{figure}

The number of copies of $N_e$ beyond the first is at most
$X_e=(\fl{\mu(N_e)}-1)_+$. Comparing each end interval with its
complement gives the first two bounds below.
\begin{equation}\label{eq:three}
\begin{array}{rcl}
 \score(N_e)+\score(N_e^{\mathsf c})&\le&1+X_e,\\[2pt]
 \score(W_e)+\score(W_e^{\mathsf c})&\le&1+[\mu(W_e)>4],\\[2pt]
 \score(C_e)&\le&[\mu(N_e)+\mu(W_{\bar e})<3].
\end{array}
\end{equation}
Indeed, $N_e$ rounds up to length at least one, and its complement has
length $5+2\varepsilon$, so the latter scores only if $\mu(N_e)<1$.
Similarly, $W_e^{\mathsf c}$ rounds up from $4-\varepsilon$ to at least
four and scores only if $\mu(W_e)\le2$. The first two copies of $W_e$
require mass strictly above two and four, respectively. Finally, $C_e$
needs mass greater than three.

The events $\mu(W_{\bar e})>4$ and $\mu(N_e)+\mu(W_{\bar e})<3$ are
disjoint. Call $e$ \emph{idle} if neither occurs. By~\eqref{eq:three},
their probabilities are at least $2\sstar-1$ and $\sstar$, respectively.
Together with the first inequality of~\eqref{eq:three}, this gives
\begin{equation}\label{eq:mean}
 \E X_e\ge 2\sstar-1\qquad\text{and}\qquad
 \Pr[e\text{ is idle}]\le1-(2\sstar-1)-\sstar=2-3\sstar.
\end{equation}

The first extra unit of mass counted by $X_{\lft}+X_{\rgt}$ prevents
$C_{\mmid}$ from scoring. A second forces at least one end to be idle.
In particular,
\begin{equation}\label{eq:charge}
 X_{\lft}+X_{\rgt}\ \le\ 1-\score(C_{\mmid})
          +4\,\bigl([\lft\text{ is idle}]+[\rgt\text{ is idle}]\bigr).
\end{equation}
To verify this, put $m=\mu(N_{\lft})+\mu(N_{\rgt})$. We have
$X_{\lft}+X_{\rgt}\le(\fl{m}-1)_+\le5$. For $m<2$ the left side
vanishes. For $m\ge2$ the mass of $C_{\mmid}$ is at most four, so it
cannot score. This suffices when $2\le m<3$. For $m\ge3$, both ends
satisfy $\mu(N_e)+\mu(W_{\bar e})\ge m\ge3$, and at most one wide
interval has mass greater than four. Hence at least one end is idle.
Taking expectations in~\eqref{eq:charge} and applying~\eqref{eq:mean}
gives
\[
 \underbrace{2(2\sstar-1)}_{\text{required additional copies}}
 \ \le\ \underbrace{1-\sstar}_{\text{first copy}}
       +\underbrace{2\cdot4(2-3\sstar)}_{\text{further copies}},
 \qquad\text{that is,}\qquad \sstar\le\frac{19}{29}.
\]
For an $M$-atomic scheme, draw $\mu$ from the reserved distribution with
probability $1/16$ and from the full distribution otherwise. By
\eqref{eq:floor}, the rounding of Section~\ref{sec:cells} preserves
every score. Removing the cap on the reserved mean can only increase
the guarantee, so the same bound applies.
\end{proof}

\smallskip\noindent
\emph{When can equality hold?}
If $\sstar=19/29$, all inequalities leading to the bound are tight.
At either end the masses of the narrow and wide intervals must then
have the following distributions, with probabilities in units of $1/29$.
\[
 \begin{array}{c|rrrr}
  \mu(N_e) &[0,1)&[1,2)&[2,3)&\{6\}\\ \hline
  \text{probability}&19&5&4&1
 \end{array}
 \qquad
 \begin{array}{c|rrr}
  \mu(W_e) &[0,2]&(2,3)&(4,6]\\ \hline
  \text{probability}&19&1&9
 \end{array}
\]
Indeed, if $m\ge3$, equality in~\eqref{eq:charge} requires
$X_{\lft}+X_{\rgt}=5$. All six units of mass must lie in one narrow
interval, and only that end is idle. For $m<3$ equality rules out any
idle end. Thus $\Pr[\mu(N_e)=6]=2-3\sstar=1/29$. The complementary
interval has score $[\mu(N_e)<1]$ and mean $19/29$. The two remaining
entries follow from $\E\score(N_e)=19/29$. Similarly,
$\score(W_e^{\mathsf c})=[\mu(W_e)\le2]$ and
$\Pr[\mu(W_e)>4]=2\sstar-1=9/29$. If $2<\mu(W_e)\le4$, the opposite
end cannot be idle, so $\mu(W_e)+\mu(N_{\bar e})<3$.

\subsection{Designing the 29 measures}\label{sec:rows}

We call the measures \emph{rows}. The first table above suggests ten
rows at each end of $(0,6]$. In the outer sixth, one row should give
six copies, four should give two each and five should give one each.
This leaves nine rows for the middle. The second table suggests
concentrating nine of the ten left rows on $(0,2]$ and extending one
farther to the right. Figure~\ref{fig:profiles} shows the resulting
rows in the limit.

To see where to put the atoms, consider $(0,\ell]$. As $\ell$ passes
$1$, $6/5$ and $3/2$, the row with all its mass in the outer sixth
drops from six copies to five, four and three. At each threshold we put
an atom of mass close to two in a separate row of density just above
two. The new atom replaces the lost copy. Small shifts resolve ties.

Fix a small $\delta>0$ and write $k^+=k+\delta$. All decimals denote
exact rationals. The tables specify a density between each pair of
consecutive \emph{cuts}, with zero density elsewhere. We describe the
atoms and two adjustments to the densities below.

\smallskip\noindent
\emph{The ten left and ten right rows.}
Each left row has total mass six. The right rows are their reflections
about $3$.
\[
\begin{array}{c|l|l}
 \text{left row}&\text{cuts}&\text{densities}\\ \hline
 \row A&\delta^2,a_\delta&6^+\\
 \row B&\delta^2,2&2^+\\
 \row B_1,\row B_{6/5},\row B_{3/2}&\delta^2,2-\delta^2&2^+\\
 \row H\ (\text{twice})&1/2+5\delta,1,3/2,2&4^+,2^+,4^+\\
 \row F\ (\text{twice})&\delta^2,1/2,1,3/2,2&2-5\delta,1^+,2^+,1^+\\
 \row D&\delta^2,2,3&1^+,\rho_{\row D}(u)
\end{array}
\]
Row $\row A$ stops at the point $a_\delta$ where its accumulated mass
reaches six, after the adjustments below. In the three \emph{atom rows}
$\row B_1,\row B_{6/5},\row B_{3/2}$, place an atom of mass $2-2\delta$
at $1$, $6/5$ and $3/2-\delta$, respectively. In each left row put any
remaining mass at the last cut. For example, $\row B$ has an atom of
mass $6-(2-\delta^2)(2+\delta)$ at $2$, and each atom row has one of
mass $(4+2\delta)\delta^2$ at $2-\delta^2$.

\smallskip\noindent
\emph{The nine middle rows.}
The next table specifies the densities to the left of $3$. Reflect
these densities about $3$ for the first five rows. We give the right
halves of $\row M$ and $\row M_*$ below. Their reflections $\rowr M$
and $\rowr M_*$ complete the nine rows. Place any remaining mass at $3$.
\[
\begin{array}{c|l|l}
 \text{middle row}&\text{cuts of the left half}&\text{densities}\\ \hline
 \row W&1,3/2,2,3&2^+,2-5\delta,1^+\\
 \row U&3/2+\delta,3&2^+\\
 \row V&2+\delta^2,3&\rho_{\row V}(u)\\
 \row Y&2,3&5+\delta-\rho_{\row V}(u)\\
 \row Z&2,3&5+\delta-\rho_{\row D}(u)\\
 \row M,\row M_*&0,1/2,2,3&(4/3)^+,0,2^+
\end{array}
\]
\[
\begin{array}{c|cccc}
 u\in& (2,2.4]&(2.4,2.5]&(2.5,2.6]&(2.6,3]\\ \hline
 \rho_{\row D}(u)&2+2\delta&1+2\delta&1+2\delta&2.5+2\delta\\
 \rho_{\row V}(u)&2-\delta&2-\delta&2+5\delta&2+5\delta
\end{array}
\]
On $[2,3]$ each of the pairs $(\row D,\row Z)$ and $(\row V,\row Y)$
has combined density $5+\delta$, apart from the initial gap of length
$\delta^2$ in $\row V$. Thus each pair gives at least four copies to
any fixed subinterval of positive length for sufficiently small $\delta$.
The changes in density keep certain prefix masses just below their
thresholds. Both $\rho_{\row D}$ and $\rho_{\row V}$ integrate to
$2+2\delta$ on $[2,3]$. The left halves of $\row W,\row Y,\row Z$
each have mass $3-\delta$, and that of $\row U$ has mass
$3-\delta/2-\delta^2$, excluding the atom at $3$.

To leave room for the strip, put $w=0.05$. The \emph{shortened rows}
$\row M_*$ and $\rowr M_*$ have mass $6-w$ each. All other rows
have mass six. On the right, $\row M$ has the same density as $\row U$,
namely $2+\delta$ from $3$ to $9/2-\delta$ and zero thereafter.
For $\row M_*$ end this segment $w/2$ earlier. This removes mass
$w+w\delta/2$, so its atom at $3$ is larger by $w\delta/2$. Both rows
have mass $8/3+3\delta/2$ strictly to the left of $3$. All atom masses
are nonnegative for sufficiently small $\delta$.

\smallskip\noindent
\emph{Two transfers.}
An interval covering almost the whole line may get no copy from
either shortened row. To compensate, make the following changes on
the left and their reflections on the right.
\begin{itemize}
 \item Move the mass of $\row B$ in $(0,0.08)$ to the point $0.08$,
 and add two to the density of $\row A$ on $(\delta^2,0.08)$. This
 replaces the two copies that short intervals in this range lose from
 $\row B$.
 \item Move the mass of $\row D$ in $(0.6,0.73)$ to the point $0.73$.
 This lets $\row D$ give a copy to long intervals that omit about
 $2/3$ at this end. Give $\row A$ an atom of mass $0.75$ at $0.6$
 to replace a copy that $\row D$ may lose.
\end{itemize}
After the transfers, the last cut of $\row A$ is
\[
 a_\delta=\delta^2+\frac{6-0.75-2(0.08-\delta^2)}{6+\delta}
 \longrightarrow \frac{5.09}{6}>0.84 .
\]
In the limit the mass of $\row A$ strictly to the left of $u$ is at
most $6u+\min(2u,0.16)$ for $u\le0.6$ and at most $6u+0.91$ everywhere.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.34cm,y=1cm,font=\small]
\newcommand{\densityband}[4]{%
   \fill[sea!53] (#1,#3) rectangle (#2,{#3+.071*(#4)});
   \draw[sea,line width=.5pt] (#1,{#3+.071*(#4)})--(#2,{#3+.071*(#4)});}
\newcommand{\massdot}[3]{%
   \draw[rust,line width=.65pt] (#1,#2)--(#1,{#2+.245});
   \filldraw[fill=rust,draw=white,line width=.4pt] (#1,{#2+.245})
      circle[radius={2.45*sqrt(#3)*1pt}];}
\newcommand{\baseaxis}[3]{%
   \node[anchor=east,inner sep=2pt] at (-.14,{#2+.09}) {$#1$};
   \draw[slate!55,line width=.4pt] (0,#2)--(#3,#2);}
\newcommand{\gridlines}[1]{%
   \foreach \x in {0,...,#1} {
      \draw[slate!28,line width=.35pt] (\x,-.07)--(\x,5.25);
      \node[below,text=slate] at (\x,-.07) {$\x$};}}
\node[text=deepblue] at (1.36,5.55) {\textbf{Ten left rows}};
\gridlines{3}
\baseaxis{\row A}{4.63}{3}
\densityband{0}{0.08}{4.63}{8}
\densityband{0.08}{{509/600}}{4.63}{6}
\massdot{0.6}{4.63}{0.75}
\baseaxis{\row B}{3.9}{3}
\densityband{0.08}{2}{3.9}{2}
\massdot{0.08}{3.9}{0.16}
\massdot{2}{3.9}{2}
\baseaxis{\row B_{1}}{3.28}{3}
\densityband{0}{2}{3.28}{2}
\massdot{1}{3.28}{2}
\baseaxis{\row B_{6/5}}{2.66}{3}
\densityband{0}{2}{2.66}{2}
\massdot{1.2}{2.66}{2}
\baseaxis{\row B_{3/2}}{2.04}{3}
\densityband{0}{2}{2.04}{2}
\massdot{1.5}{2.04}{2}
\baseaxis{\row H\ (\text{twice})}{1.36}{3}
\densityband{0.5}{1}{1.36}{4}
\densityband{1}{1.5}{1.36}{2}
\densityband{1.5}{2}{1.36}{4}
\massdot{2}{1.36}{1}
\baseaxis{\row F\ (\text{twice})}{0.68}{3}
\densityband{0}{0.5}{0.68}{2}
\densityband{0.5}{1}{0.68}{1}
\densityband{1}{1.5}{0.68}{2}
\densityband{1.5}{2}{0.68}{1}
\massdot{2}{0.68}{3}
\baseaxis{\row D}{0}{3}
\densityband{0}{0.6}{0}{1}
\densityband{0.73}{2}{0}{1}
\densityband{2}{2.4}{0}{2}
\densityband{2.4}{2.6}{0}{1}
\densityband{2.6}{3}{0}{2.5}
\massdot{0.73}{0}{0.13}
\massdot{3}{0}{2}
\begin{scope}[shift={(4.66,0)}]
\node[text=deepblue] at (3,5.55) {\textbf{Nine middle rows}};
\gridlines{6}
\baseaxis{\row W}{4.8}{6}
\densityband{1}{2}{4.8}{2}
\densityband{2}{4}{4.8}{1}
\densityband{4}{5}{4.8}{2}
\baseaxis{\row U}{4.2}{6}
\densityband{1.5}{4.5}{4.2}{2}
\baseaxis{\row V}{3.6}{6}
\densityband{2}{4}{3.6}{2}
\massdot{3}{3.6}{2}
\baseaxis{\row Y}{3}{6}
\densityband{2}{4}{3}{3}
\baseaxis{\row Z}{2.4}{6}
\densityband{2}{2.4}{2.4}{3}
\densityband{2.4}{2.6}{2.4}{4}
\densityband{2.6}{3.4}{2.4}{2.5}
\densityband{3.4}{3.6}{2.4}{4}
\densityband{3.6}{4}{2.4}{3}
\baseaxis{\row M}{1.8}{6}
\densityband{0}{0.5}{1.8}{4/3}
\densityband{2}{4.5}{1.8}{2}
\massdot{3}{1.8}{1/3}
\baseaxis{\row M_*}{1.2}{6}
\densityband{0}{0.5}{1.2}{4/3}
\densityband{2}{4.475}{1.2}{2}
\massdot{3}{1.2}{1/3}
\baseaxis{\rowr M}{0.6}{6}
\densityband{5.5}{6}{0.6}{4/3}
\densityband{1.5}{4}{0.6}{2}
\massdot{3}{0.6}{1/3}
\baseaxis{\rowr M_*}{0}{6}
\densityband{5.5}{6}{0}{4/3}
\densityband{1.525}{4}{0}{2}
\massdot{3}{0}{1/3}
\end{scope}
\end{tikzpicture}
\caption{The $29$ rows after the transfers, in the limit $\delta\to0$.
Reflect the left rows about $3$ to obtain the right rows. Bar height
represents density and disk area represents atom mass. The tables give
the perturbations that resolve ties.}\label{fig:profiles}
\end{figure}

\subsection{Counting 19 copies}\label{sec:localcount}

We count copies for a fixed interval. To pass to a single distribution
in Section~\ref{sec:uniform}, we allow small changes in both endpoints
and in the length required for a copy.

Fix $0\le x<y\le6$ and put $\ell=y-x$. Let the \emph{actual endpoints}
$0\le x'<y'\le6$ depend on $\delta$ and differ from $x$ and $y$ by
$o(\delta^2)$. Let the \emph{required length} $\lreq$ also depend on
$\delta$, with
\[
 y'-x'\le \lreq\le y'-x'+o(\delta^2)\qquad\text{and}\qquad
 y'-x'\le6/k\ \Longrightarrow\ \lreq\le6/k
 \quad(k=1,\ldots,6).
\]
Number the rows from $1$ to $29$ and let $\mu_j$ be row $j$. Put
$c_j=2$ if row $j$ is shortened and $c_j=\infty$ otherwise.

\begin{lemma}[19 copies]\label{lem:local}
For all sufficiently small $\delta$,
\begin{equation}\label{eq:local}
 \sum_{j=1}^{29}\min\left\{c_j,\fl{\frac{\mu_j((x',y'))}{\lreq}}\right\}\ \ge\ 19 .
\end{equation}
\end{lemma}

\begin{proof}
A row \emph{gives} $k$ copies if its summand in~\eqref{eq:local} is at
least $k$. For an interval on one side of $3$ we integrate the densities
and add the atoms inside. For an interval containing $3$ we subtract
the mass outside from each row's total. The use of an open interval
makes both counts invariant under reflection.

In the first case reflect so that $y'\le3$. In the second, write
$\bar y=6-y$ and reflect so that the \emph{excluded lengths} satisfy
$x\le\bar y$. If the case or orientation varies with $\delta$, we may
argue along any sequence tending to zero on which both are fixed.
The table lists the initial counts and the number of copies still
needed, omitting cases settled in one step.
\[
\begin{array}{@{}lllrr@{}}
\toprule
\text{Case} &\text{Position}&\text{Range}&\text{Start}&\text{Needed}\\
\midrule
1.1&\text{middle third}&x\ge2&11&8\\
1.2&\text{left third}&y'\le2&11&8\\
1.3&\text{across the point }2&0<x<1&9&10\\
 &&1\le x<2,\ x+y>3+2w&14&5\\
\midrule
2.1&\text{across the midpoint}&x<1,\ \bar y<2&11&8\\
2.2&&x<1,\ \bar y\ge2&16&3\\
2.3&&1\le x\le \bar y&11&8\\
\bottomrule
\end{array}
\]

\noindent
\emph{Counting conventions.}
Since $\lreq=\ell+o(\delta^2)$, a row gives $k\le c_j$ copies if its
mass exceeds $k\ell$ in the limit or by a positive constant times
$\delta$ or $\delta^2$ for all small $\delta$. Moving the endpoints
changes the contribution of the densities by $o(\delta^2)$. Thus on a
fixed interval of positive length a density of $k+\delta$ allows gaps
of total length $O(\delta^2)$. We count an atom only if it lies strictly
inside $(x',y')$. A row is \emph{entire} if all its mass lies inside.
An entire row of mass six gives $k$ copies whenever $y'-x'\le6/k$,
including equality, for $1\le k\le6$. We call $\row B$ and the three
atom rows the four $\row B$ rows.

\smallskip\noindent
\emph{Prefix bounds.}
Write $\lmass{R}{u}$ for the mass of row $\row R$ strictly to the left
of $u$, its \emph{prefix}. The interval excludes $(0,x']$ on the left,
so we use the right limit of the prefix at $x'$, including any atom
there. On the right we do the same for the reflected row at $6-y'$.
At a discontinuity, limiting bounds on the excluded mass hold from
both sides unless we specify which side contains the atom. The two
most frequently used prefixes have the following limits as
$\delta\to0$.
\[
\begin{array}{c|cccc}
     & [0,1/2]&[1/2,1]&[1,3/2]&[3/2,2]\\\hline
  \lmass{H}{u}&0&4u-2&2u&4u-3\\
  \lmass{F}{u}&2u&u+1/2&2u-1/2&u+1
\end{array}
\]
At ties we use the strict inequalities
\[
 \lmass{H}{u}<2u\quad(0<u\le3/2),\qquad
 \lmass{F}{u}<\min(2u,u+1)\quad(0<u\le2).
\]
For fixed $u>1/2$ the delayed start of $\row H$ reduces its prefix by
$20\delta+O(\delta^2)$, more than the increase from its densities.
Up to $1/2$ the density of $\row F$ is at most $2-5\delta$. The loss
of at least $5\delta/2$ at $1/2$ exceeds the subsequent gain of at
most $3\delta/2$.

The five \emph{symmetric} middle rows $\row W,\row U,\row V,\row Y,\row Z$
all have prefix less than $u$ for $0<u\le3$. For $\row W$ it suffices to
check the cuts $3/2,2,3$, where the prefixes are
$1+\delta/2,2-2\delta,3-\delta$. In the other four rows the density
exceeds one from its first cut to $3$, and the prefix at $3$ is less
than three. We call the remaining four middle rows \emph{asymmetric}.

For later boundary cases, set $\dip(u)=\max\{0,\min(u-2.4,(3-u)/2)\}$.
Integration on $2\le u\le3$ gives
\[
 \lmass{D}{u}=2u-2-\dip(u)+O(\delta),\qquad
 \lmass{Z}{u}=3(u-2)+\dip(u)-\delta(u-2).
\]
In particular, $\lmass{D}{5/2}=2.9+O(\delta)$ and $\lmass{Z}{2.4}<1.2$.
Also $\lmass{V}{u}<2(u-2)$ for $2<u\le5/2$.

\medskip\noindent
\textbf{Case 1. The interval lies on one side of the midpoint.}
Assume $y'\le3$. When $y=2$, the actual endpoint $y'$ determines
whether we can count the atoms at $2$.

\smallskip\noindent
\emph{Case 1.1 (middle third, $x\ge2$).}
The four asymmetric rows, $\row U$ and $\row W$ give $8+2+1=11$ copies.
Each of the pairs $(\row D,\row Z)$ and $(\row V,\row Y)$ has combined
mass greater than $5\lreq$, even allowing for the gap of length
$\delta^2$ at the start of $\row V$. Taking two floors loses less than
two, so the two pairs supply the remaining eight copies.

\smallskip\noindent
\emph{Case 1.2 (left third, $y'\le2$).}
Before the transfers, the densities alone give eleven copies,
\[
 \underbrace{4\cdot2}_{\text{four }\row B\text{ rows}}+
 \underbrace{2\cdot1}_{\text{two }\row F\text{ rows}}+
 \underbrace{1}_{\row D}=11 .
\]
Only the transfers in $\row B$ and $\row D$ can reduce this count.
Each of the three large atoms in the atom rows contributes $k$ extra
copies whenever it lies inside the interval and $k\ell<2$, since its
mass tends to two.

\smallskip\noindent
\emph{Case 1.2(a) ($y\le1$).}
If $x>1/2$, each $\row H$ gives four copies. A loss in $\row D$
requires $y'\le0.73$, in which case $\row A$ supplies a spare copy.
Assume henceforth that $x\le1/2$.

We first account for the transfers. When $y'\le0.08$, the density
$8+\delta$ in $\row A$ replaces the two copies lost from $\row B$ and
still gives six. When $0.6<y'\le0.73$, the atom of mass $0.75$ in
$\row A$ replaces the lost copy of $\row D$ because $0.75>\ell$.
Thus in both cases we can still count the density $6+\delta$ in
$\row A$.

If $x+y>1$, each $\row H$ gives two copies since $4y-2>2\ell$.
We need four from $\row A$. For $y'\le a_\delta$ its density suffices.
Otherwise its limiting mass is at least $6-6x-0.16>4(1-x)\ge4\ell$.

If $x+y\le1$, we seek six copies from $\row A$. Again the density
suffices for $y'\le a_\delta$. Otherwise the limiting mass is at least
$6-8x$, which exceeds $6\ell$ since $1-y\ge x$, except at $(x,y)=(0,1)$.
There $\row A$ is entire and gives six if $y'-x'\le1$. If $y'-x'>1$,
then $y'>1$, and we take five from $\row A$ and an extra copy from
the atom of $\row B_1$.

For the last two copies take both $\row H$ rows if $x+3y>2$, and
$\row M,\row M_*$ otherwise. If the interval lies on one side of
$1/2$, the densities suffice. For $x<1/2<y$, the respective limiting
masses minus $\ell$ are
\[
 4(y-1/2)-\ell=x+3y-2,\qquad
 (4/3)(1/2-x)-\ell=(2-x-3y)/3 .
\]
At equality the density $4/3+\delta$ supplies the needed margin.

\smallskip\noindent
\emph{Case 1.2(b) ($x<1<y$).}
First suppose $x=0$. Each $\row H$ gives one, leaving six copies to
find. The entire row $\row A$ gives six, five, four and three as the
actual length crosses $1,6/5,3/2$. At each crossing $y'$ passes the
corresponding large atom, which replaces the lost copy if $\ell<2$.
For $\ell=2$ the three atom rows are entire because their last cut is
$2-\delta^2$. Each gives three copies, one more than already counted.

Now let $0<x<1$. Both $\row H$ rows give two. For $x\le1/2$ the
limiting mass is at least $2y>2\ell$, and for $x>1/2$ the density
exceeds two. This gives fifteen copies. The table lists the remaining
four, with $+k$ denoting $k$ extra copies from a row already counted.
\[
\begin{array}{c|l|l}
 &0<x<1/2&1/2\le x<1\\ \hline
 y\le6/5 &3\row A,\ \row B_1{+}1&
 \begin{array}{@{}l@{}} \row B_1{+}4\quad(\ell<1/2)\\
 2(\row H{+}1),\ \row B_1{+}2\quad(\ell\ge1/2)\end{array}\\[2pt]
 6/5<y<3/2 &2\row A,\ \row B_1{+}1,\ \row B_{6/5}{+}1 & \row B_1{+}2,\ \row B_{6/5}{+}2\\[2pt]
 y\ge3/2 & \row A,\ \row B_1{+}1,\ \row B_{6/5}{+}1,\ \row B_{3/2}{+}1&
 \row W,\ \row B_1{+}1,\ \row B_{6/5}{+}1,\ \row B_{3/2}{+}1
\end{array}
\]
In the first column the lower bound $6-6x-0.16$ on the limiting mass
of $\row A$ exceeds $3\ell,2\ell,\ell$, respectively. In the top right
entry, $\ell\ge1/2$ implies $x+y\le1.9$, so each $\row H$ gives a third
copy by $4(1-x)+2(y-1)-3\ell=2-x-y>0$. In the middle right entry
$\ell<1$. In the last line the atom at $3/2-\delta$ lies inside even
when $y=3/2$. For $\row W$ we have $2(y-1)\ge\ell$, and the density
$2+\delta$ on $[1,3/2]$ resolves the only tie, at $(1/2,3/2)$.

\smallskip\noindent
\emph{Case 1.2(c) ($x\ge1$).}
Take two from each $\row H$ and one from $\row W$, bringing the count
to sixteen. For $y\le3/2$ take a second copy from each $\row F$ and
from $\row W$. For $x\ge3/2$ each $\row H$ gives four.

It remains to consider $x<3/2<y$, so the atom of $\row B_{3/2}$ lies
inside. If $x+y\ge3$, it gives an extra copy and each $\row H$ gives
a third, since $4y-2x-3-3\ell=x+y-3\ge0$ and the densities gain
$\delta$. If $x+y<3$ and $\ell<2/3$, the atom alone gives three extra
copies. Otherwise $x+y<3$ and $\ell\ge2/3$, whence
$2x=x+y-\ell<7/3$ and $x<7/6<6/5$. The atoms of $\row B_{6/5}$ and
$\row B_{3/2}$ each give two extra copies since $\ell<1$.

\smallskip\noindent
\emph{Case 1.3 (crossing $2$, $x<2<y'\le3$).}
Row $\row D$ gives one copy. Its densities exceed one before the
transfer, and the move to $0.73$ can only decrease the excluded mass.
Each of the other nine left rows contributes its total mass six less
the mass excluded on the left. For $x=0$ all nine are entire and give
two copies each, since $y'-x'\le3$.

\smallskip\noindent
\emph{Case 1.3(a) ($0<x<1$).}
Each $\row H$ and each $\row F$ gives two since its prefix is below
$2x$ and $\ell\le3-x$. With $\row D$ this gives nine copies.

If $y<3$, each of the four $\row B$ rows gives two since its limiting
prefix is at most $2x$. Row $\row W$ gives one, with limiting mass $y$.
This leaves one copy.
\begin{itemize}
 \item If $x+y>3$, take $\row U$ since $2y-3>\ell$.
 \item If $x+y\le3$ and $x\le1/2$, take $\row A$ since
 $5x+y\le5$ gives $6-6x-0.16>\ell$.
 \item If $x+y\le3$ and $x>1/2$, take a third from $\row H$ since
 $x+3y\le9-2x<8$ gives $8-4x>3\ell$.
\end{itemize}
If $y=3$, add one copy from each of the four $\row B$ rows and from
each of $\row W,\row U,\row Y,\row Z,\rowr M$. The last five have
limiting mass three, greater than $\ell$. For the final copy take
$\rowr M_*$ if $x\ge2w$, since $3-w>3-x$, and $\row A$ otherwise.

\smallskip\noindent
\emph{Case 1.3(b) ($1\le x<2$).}
If $x+y\le3+2w$, then $x,\ell\le1+2w=1.1$. Each of
$\row B,\row B_{6/5},\row B_{3/2}$ retains mass at least
$6-2(1.1)-o(1)>3\ell$, and $\row B_1$ retains at least
$4-2(1.1)-o(1)>\ell$. By the prefix bounds both $\row H$ rows and both
$\row F$ rows give two each. With $\row D$ the total is $9+1+8+1=19$.

Suppose $x+y>3+2w$. We first count fourteen copies.
\begin{itemize}
 \item Take $\row D,\row W,\row B$, one per $\row H$ and two per $\row F$, giving nine.
 The limiting masses of $\row B,\row H$ exceed $3-x$, and
 $\lmass{F}{x}<x+1\le2x$.
 \item Take $\row U,\rowr M,\rowr M_*$. Even the last of these has limiting
 mass $\min\{2\ell,2y-3-w\}>\ell$. For the next two copies, take a second
 from each of $\row U,\rowr M$ if $x>3/2$ and from each $\row H$ otherwise.
\end{itemize}
For the remaining five, compare $2(y-2)$ with $\ell$.
\begin{itemize}
 \item If $x+y>4$, then $2(y-2)>\ell$. Take $\row M,\row M_*,\row Y,\row Z,\row V$.
 \item If $x+y=4$, the first four still give a copy since their densities
 exceed two. For $y<3$ take a second from $\row B$, since $6-2x>2\ell$.
 At $(x,y)=(1,3)$ take $\row B_{6/5}$ instead.
 \item If $x+y<4$, take a second from $\row B$ and one from each
 atom row, since $4-2x>\ell$. For $x<3/2$ the atom at $3/2-\delta$
 is inside, so $\row B_{3/2}$ gives a second as well. For $x\ge3/2$
 take a third from $\row F$, since $5-x>12-6x>3\ell$.
\end{itemize}

\medskip\noindent
\textbf{Case 2. The interval contains the midpoint.}
Write $\bar y'=6-y'$ and reflect so that $x'\le\bar y'$. Then
$0\le x\le\bar y\le3$ and $\ell=6-x-\bar y$. We now count the
\emph{excluded mass} of a row, the sum of the masses excluded at the
two ends. Every atom at $3$ lies inside. Subtracting $\ell$ or $2\ell$
from the total mass gives the following thresholds for the excluded
mass.
\[
\begin{array}{c|cc}
  &\text{one copy}&\text{two copies}\\ \hline
 \text{full row}&x+\bar y&2(x+\bar y)-6\\
 \text{shortened row}&x+\bar y-w&2(x+\bar y)-6-w
\end{array}
\]
An excluded mass strictly below the threshold in the limit suffices.
At equality we check the perturbation or the actual length.
If $\bar y=0$, all twenty left and right rows are entire. Henceforth
$\bar y>0$, so each of the five symmetric rows gives one copy by the
strict prefix bound.

\smallskip\noindent
\emph{Case 2.1 ($x<1$ and $\bar y<2$).}
To the five symmetric rows add both left $\row H$ rows, both left
$\row F$ rows, the left $\row D$ and $\row M$, for eleven copies.
The prefixes of $\row H$ and $\row F$ are below $2x\le x+\bar y$ for
$x>0$ and vanish in the limit for $x=0$. The left $\row D$ excludes
at most $x+o(1)$. For $\row M$ the limiting margin is at least
\[
 x+\bar y-\tfrac43 x-2(\bar y-3/2)_+=\bar y-x/3-2(\bar y-3/2)_+ .
\]
This is at least $2\bar y/3$ for $\bar y\le3/2$ and exceeds $2/3$ for
$3/2<\bar y<2$. Thus $\row M_*$ also gives a copy whenever
$\bar y\ge0.08$, since $0.16/3>w$.

If $x=\bar y$, reflection gives six more copies from the right
$\row H,\row F,\row D$ rows and $\rowr M$. For the last two, take
the left and right $\row B$ when $\bar y<0.08$, since the transfer
leaves both prefixes empty. Otherwise take both shortened rows.

If $x<\bar y$, all four left $\row B$ rows give a copy each since
$2x<x+\bar y$. Take the right $\row D$ if $x>0$ and the left $\row A$
if $x=0$. We have sixteen and need three more.
\begin{itemize}
 \item For $\bar y\le2/3$, take both right $\row H$, since $\lmass{H}{\bar y}<\bar y$
 even at $2/3$ by the delayed start. Finish with the right $\row B$
 if $\bar y<0.08$, or with $\row M_*$ otherwise.
 \item For $\bar y>2/3$, take $\row M_*$ and $\rowr M$. The latter excludes
 at most $2/3+o(1)$, so $\rowr M_*$ also gives a copy if
 $x+\bar y>2/3+w$. Otherwise $x\le w$ and $0.6<\bar y<0.73$.
 The left $\row A$ and the right $\row D$ then each give a copy,
 and we have counted only one of them. Indeed, $\row A$ excludes at most
 $8x+o(1)$ and $7x<\bar y$. The transfer to $0.73$ keeps the excluded
 mass of the right $\row D$ at $0.6$ in the limit.
\end{itemize}

\smallskip\noindent
\emph{Case 2.2 ($x<1$ and $\bar y\ge2$).}
We have sixteen copies from the five symmetric rows, $\rowr M$,
$\rowr M_*$ and the nine left rows other than $\row A$. Indeed,
$\rowr M$ and $\rowr M_*$ exclude at most
$2/3+2(\bar y-2)\le\bar y-1/3$ in the limit, and the left rows
exclude at most $2x+o(1)<x+\bar y$. For the remaining three copies,
consider the following rows.
\[
 \begin{array}{c|c|l}
 \text{row}&\text{excluded mass in the limit}&\text{sufficient condition}\\ \hline
 \text{right }\row D&2\bar y-2-\dip(\bar y)&\bar y<2+x+\dip(\bar y)\\
 \row M &\tfrac43\min(x,1/2)+2\bar y-3&\bar y<3+x-\tfrac43\min(x,1/2)\\
 \row M_* &\tfrac43\min(x,1/2)+2\bar y-3-w&\bar y<3+x-\tfrac43\min(x,1/2)
 \end{array}
\]
Shortening $\row M$ reduces both the excluded mass and the threshold
by $w$, hence the identical conditions in the last two rows.
If $\bar y<2+x$, all three conditions hold. Suppose $\bar y\ge2+x$.

For the first of the three copies, let $x<1/2$. If $\bar y>5x+0.16$,
the left $\row A$ suffices since its limiting prefix is at most
$6x+0.16$. Otherwise $2+x\le\bar y\le5x+0.16$, forcing $x\ge0.46$
and $\bar y\le2.66$. Both terms in the minimum defining $\dip(\bar y)$
exceed $\bar y-2-x$, since
\[
 \bar y-2-x<\bar y-2.4,\qquad
 \bar y-2-x\le4x-1.84<0.16<0.17\le(3-\bar y)/2 .
\]
Thus the right $\row D$ gives a copy.

For $x\ge1/2$, use a second copy from a left $\row H$. Indeed,
$4x-2\le2(x+\bar y)-6$, and the prefix is strictly below $4x-2$
for $x>1/2$. At the only tie, $(x,\bar y)=(1/2,5/2)$, use the right
$\row D$ instead, since $\dip(5/2)=0.1$.

For the last two copies take $\row M$ and $\row M_*$ whenever their
common condition holds. They also suffice at $(x,\bar y)=(0,3)$ since
their right halves have masses strictly below $3$ and $3-w$,
respectively. If the condition fails for $0<x<1/2$, then
$\bar y\ge3-x/3$ and $x+\bar y>3$. Both left $\row H$ rows are entire
and each gives a second copy. For $x\ge1/2$, failure implies
$\bar y\ge7/3+x$. The other left $\row H$ also gives a second copy.
Moreover, $x+2\bar y\ge14/3+3x>6$, so the left $\row D$ excludes at
most $x+o(1)<2(x+\bar y)-6$ and gives a second copy.

\smallskip\noindent
\emph{Case 2.3 ($1\le x\le\bar y$).}
All nine middle rows give one copy. Indeed, for $u\in[1,3]$ the left
half of $\row M$ or $\row M_*$ excludes at most $u-1/3+o(1)$ and the
right half at most $u+o(1)$. The margin $1/3$ covers the shortening
in either orientation.

To reach eleven, add the left and right $\row D$. For $u=x,\bar y$
their prefixes are at most $u+o(1)$ below $2$ and $2u-2+o(1)$ from
$2$ onward. The latter bound can equal $x+\bar y$ only when
$u=\bar y=2+x$, i.e., at $(x,\bar y)=(1,3)$. There we replace the
right $\row D$ by a second copy from one left $\row H$, since
$\lmass{H}{1}<2$. We count its first copy below.

\smallskip\noindent
\emph{Case 2.3(a) ($x=\bar y\le3/2$).}
All four $\row H$ and all four $\row F$ rows give a copy by the strict
prefix bounds.

\smallskip\noindent
\emph{Case 2.3(b) ($x<3/2$ and $x<\bar y$).}
Add the two left $\row H$ rows, the two left $\row F$ rows and the
left $\row B,\row B_{3/2}$. Here $2x<x+\bar y$ and the atom at
$3/2-\delta$ lies inside. This gives seventeen. For $\bar y<2$, take
both right $\row F$ rows since $\lmass{F}{\bar y}<\bar y+1\le x+\bar y$.
For $\bar y\ge2$ we find the last two copies separately.
\begin{enumerate}
 \item For $x>1$, a second copy comes from $\row V$. Its limiting
 excluded mass is $2(\bar y-2)<2(x+\bar y)-6$. At $x=1$ the strict
 prefix bound for $\row V$ still suffices when $2<\bar y\le5/2$.
 If $x=1$ and $\bar y>5/2$, take a second from the left $\row D$
 since $x+2\bar y>6$.

 At $(x,\bar y)=(1,2)$ use the actual endpoints. Take $\row B_1$ if
 $x'<1$, so its atom lies inside, or a right $\row F$ if $\bar y'<2$,
 so $\lmass{F}{2}<3$ bounds its excluded mass. Otherwise
 $x'+\bar y'\ge3$. Row $\row V$ is entire because its densities
 start at $2+\delta^2$ on each side. The actual length is at most
 three, giving two copies.
 \item For $x<6/5$ take $\row B_{6/5}$. For $x\ge6/5$ take a second
 from the left $\row D$ if $x+2\bar y>6$. Otherwise $\bar y\le(6-x)/2\le2x$
 and $\bar y\le2.4$. Hence $\dip(\bar y)=0$ and $3(\bar y-2)\le2(x+\bar y)-6$.
 Row $\row Z$ gives a second, using $\lmass{Z}{2.4}<1.2$ at the only tie
 $(x,\bar y)=(6/5,2.4)$.
\end{enumerate}
The two steps use distinct copies. The first can use $\row D$ only
for $x=1$ and the second only for $x\ge6/5$.

\smallskip\noindent
\emph{Case 2.3(c) ($x\ge3/2$ and $x+\bar y>3$).}
We first reach sixteen by taking second copies from $\row V,\row Y,\row Z$
and two further copies. If $\bar y<2$, the three rows are entire and
$\ell<3$. Both right $\row F$ rows give the other two copies.

Suppose $\bar y\ge2$. For $\row V$ the excluded mass is
$2(x-2)_++2(\bar y-2)<2(x+\bar y)-6$ in the limit. For $\row Y$ and
$\row Z$ it is at most
\[
 3(x-2)_++3(\bar y-2)+\dip(x)+\dip(\bar y).
\]
For $x<2$ the threshold $2(x+\bar y)-6$ exceeds this bound by at least
$2x-\bar y-\dip(\bar y)\ge(3-\bar y)/2$, as
$\dip(\bar y)\le(3-\bar y)/2$. The difference can vanish only at
$(3/2,3)$, where the right half of each row has mass $3-\delta<3$.
For $x\ge2$ the difference is at least
$6-x-\bar y-\dip(x)-\dip(\bar y)\ge\ell/2>0$. The two further copies
come from $\rowr M$ and $\rowr M_*$. Each gives a second copy since
its limiting excluded mass is at most
\[
 2(x-3/2)+2/3+2(\bar y-2)=2(x+\bar y)-6-1/3,
\]
which suffices even for the shortened row.

Three copies remain. If $x<2$, take both left $\row F$ rows and either
a left $\row H$ at $x=3/2$ or a second copy from $\row U$ at $x>3/2$.
For the latter, apply the following bound at $u=x$ and $u=\bar y$.
\[
 \lmass{U}{u}=(u-3/2-\delta)(2+\delta)=2u-3-(7/2-u)\delta-\delta^2<2u-3
 \qquad(3/2<u\le3).
\]
If $x\ge2$, take a second copy from each of $\row U,\row M,\row M_*$.
All three have density $2+\delta$ throughout $[2,4]$ in addition to
their atoms at $3$.
\end{proof}

\subsection{One distribution for all intervals}\label{sec:uniform}

A single perturbation need not work for all intervals. For example,
$(1/5+\delta,3/5-\delta^2]$ gets only $17$ copies for small $\delta$.
It misses the atom at $0.6$, and both $\row H$ rows as well as
$\row M$ and $\row M_*$ fall just short of a copy. We choose finitely
many perturbations so that, for each interval, only a small fraction
of them can fail the count. Very short intervals need a separate
argument.

\smallskip\noindent
\emph{Discretizing the masses.}
At \emph{scale} $n$, a large integer, use $\delta=1/n$ and mesh
$\varepsilon_n=6/(120n^3)=\delta^3/20$. Choose a row $j$ uniformly and
replace its cumulative mass function $\varphi(u)=\mu_j((0,u])$ by
\[
    \hat\varphi(u)=\varepsilon_n\fl{\varphi(u)/\varepsilon_n+U},
\]
where $U$ is uniform on $(0,1)$. The new measure has finitely many atoms,
each of mass a multiple of $\varepsilon_n$. Its total mass is unchanged
since $6$ and $6-w$ are multiples of $\varepsilon_n$.
For $I=(x,y]$ of length $\ell$, the new mass
$m=\hat\varphi(y)-\hat\varphi(x)$ satisfies
\[
 \E_U m=\mu_j(I),\qquad m\ge\varepsilon_n\fl{\mu_j(I)/\varepsilon_n}.
\]
We assign row $j$ the score $\min\{c_j,\E_U\fl{m/\ell}\}$ on $I$.

The rounded length $\varepsilon_n\lceil\ell/\varepsilon_n\rceil$
oscillates as $n$ varies. We use a simpler upper bound,
\[
 \lreq=\min\bigl(\{\ell+\delta^3\}\cup
          \{6/k:1\le k\le6,\ \ell\le6/k\}\bigr).
\]
Each $6/k$ is a multiple of $\varepsilon_n$, so
$\lreq\ge\varepsilon_n\lceil\ell/\varepsilon_n\rceil$.
If $\mu_j((x,y))\ge k\lreq$, rounding down the mass of $(x,y]$ therefore
leaves at least $k\ell$ for every $U$.

Call $(x,y)$ \emph{bad at scale $n$} if $\ell\ge\delta^4$ and the sum
in~\eqref{eq:local} for the open interval $(x,y)$, with the original
masses and this choice of $\lreq$, is below $19$. For $\ell\ge\delta^4$
outside the bad set, the scores of the $29$ discretized rows on
$(x,y]$ sum to at least $19$.

\smallskip\noindent
\emph{Very short intervals.}
Let $\rho_j$ be the density of row $j$ before discretization, excluding
its atoms. Write $\bar\rho_n$ for the average of the $29$ functions
$\min\{c_j,\rho_j\}$ and put
\[
    \psi_n=(19/29-\bar\rho_n)_+\qquad\text{and}\qquad
    \Psi_n=\int_0^6\psi_n(u)\,du .
\]
We have $\Psi_n\to0$. Outside the finitely many limiting positions of
cuts and atoms, each point has a fixed neighborhood on which all
densities are constant and no atoms occur for all large $n$. Applying
Lemma~\ref{lem:local} to that neighborhood gives
$\bar\rho_n\ge19/29$ there. Since $0\le\psi_n\le1$, dominated convergence
gives the claim.

With probability $\Psi_n/(6+\Psi_n)$ replace the chosen row by a single
atom of mass six at a point drawn with density $\psi_n/\Psi_n$. Its
score is uncapped. When $\Psi_n=0$ we make no replacement.

Let $\ell<\varepsilon_n$. Every positive new mass is at least
$\varepsilon_n$, so $\fl{m/\ell}\ge(1-\ell/\varepsilon_n)\,m/\ell$.
Moreover
\[
  \frac1\ell\int_I \min\{c_j,\rho_j(u)\}\,du
  \le \min\{c_j,\E_U[m]/\ell\},
\]
so multiplying the left side by $1-\ell/\varepsilon_n$ gives a lower
bound on the score of row $j$. The extra atom lies in $I$ with
conditional probability $\Psi_n^{-1}\int_I\psi_n(u)\,du$ when $\Psi_n>0$.
Thus the mean score of $I$ is at least
\begin{equation}\label{eq:short}
       \Bigl(1-\frac\ell{\varepsilon_n}\Bigr)\frac{6}{6+\Psi_n}\,
       \frac1\ell\int_I(\bar\rho_n+\psi_n)
       \ \ge\ \Bigl(1-\frac\ell{\varepsilon_n}\Bigr)\frac{6}{6+\Psi_n}\cdot\frac{19}{29}.
\end{equation}

Fix a rational $\tau$ with $0<\tau<1/100$. We call a scale $n$
\emph{admissible} if all atoms of the rows have nonnegative mass,
$20\delta\le\tau$, $\Psi_n/6\le\tau$, and the two shortened rows
together have probability $(2/29)\cdot6/(6+\Psi_n)>1/16$. All
sufficiently large scales are admissible. At any such scale, if $(x,y)$
is not bad then $(x,y]$ has mean score at least $(1-\tau)^2\,19/29$.
For $\ell\ge\delta^4$ the original rows retain a fraction
$1/(1+\Psi_n/6)\ge1-\tau$ of their total probability. For
$\ell<\delta^4$, apply~\eqref{eq:short} with
$\ell/\varepsilon_n<20\delta\le\tau$.

\smallskip\noindent
\emph{Selecting scales.}
We need finitely many admissible scales such that each pair is bad at
less than a $\tau$ fraction of them. Two properties give this selection.

First, for any fixed pair $(x,y)$ the bad scales form at most
$n_{\mathrm{run}}$ runs of consecutive admissible scales, for an absolute
constant $n_{\mathrm{run}}$. To decide whether the pair is bad, it
suffices to test $\ell\ge\delta^4$ and compare each row's mass on
$(x,y)$ with $k\lreq$ for $1\le k\le19$. The cuts, densities, atom
positions and masses in Section~\ref{sec:rows} are piecewise rational
functions of $\delta$, including the last cut $a_\delta$ of $\row A$.
Once the cuts, atoms and endpoints are ordered, the mass of each piece
is a rational function as well. All comparisons therefore reduce to
signs of a bounded number of polynomials of bounded degree in $\delta$,
independently of $x,y$. The roots of the nonzero polynomials partition
the scales into a bounded number of runs, counting the roots themselves
separately.

Second, from any admissible scale onward, some finite block of consecutive
admissible scales has no common bad pair, even after taking closures.
Let $K_n$ be the closure of the bad pairs at scale $n$ in the compact
triangle $\mathcal P=\{(x,y):0\le x\le y\le6\}$. No pair belongs to
infinitely many $K_n$. Indeed, the condition $\ell\ge\delta^4$ excludes
the diagonal from every $K_n$. If a pair $(x,y)$ with $x<y$ belonged to
infinitely many $K_n$, for each such $n$ we could choose a bad pair
$(x',y')$ within $\delta^5$ of $(x,y)$. Its required length exceeds
$y'-x'$ by at most $\delta^3$ and respects the six thresholds $6/k$,
contradicting Lemma~\ref{lem:local}. Thus the open sets
$\mathcal P\setminus K_n$ cover $\mathcal P$ over any tail of admissible
scales. A finite subcover gives the desired block.

Partition the admissible scales into successive blocks of this kind,
and select the first scale in each block. A run on which a pair is
bad contains at most one selected scale, since two would enclose
a whole block starting at the first. Choose uniformly among the first
$n_{\mathrm{sel}}>n_{\mathrm{run}}/\tau$ selected scales. Each pair is
bad with probability less than $\tau$, so every interval has mean
score at least
\begin{equation}\label{eq:final}
                  (1-\tau)^3\,\frac{19}{29}>\frac{19}{29}-2\tau .
\end{equation}

The selection is effective. Admissibility at a fixed scale involves
only rational numbers. The bad set is a union of faces of an arrangement
of rational lines in the $(x,y)$-plane, including edges and vertices.
Indeed, once the endpoints are located relative to all cuts and atoms,
each mass is affine in $x,y$, as is $\lreq$ on each piece of its
definition. Intersecting the closures of the bad sets tells us when
to end a block. We need no explicit value of $n_{\mathrm{run}}$.
After each block, use the common arrangement for the selected scales
to test whether every pair is bad at less than a $\tau$ fraction of
them. The bound on the number of runs guarantees termination. All
choices depend only on $\tau$.

\begin{proof}[Proof of Lemma~\ref{lem:lower}]
Choose a selected scale uniformly and draw a discretized row or the
extra atom as above. The two shortened rows have combined probability
$p_{\mathrm{short}}>1/16$. Whenever we draw one, mark the outcome with
probability $1/(16\,p_{\mathrm{short}})$, independently of $U$. Thus the
mark has probability $1/16$. Condition on marked outcomes for the
reserved distribution and on unmarked outcomes for the full distribution.

Divide all positions and masses by six. Each marked measure has mass
$1-w/6$, giving strip width $w/6=1/120$. Take $M$ to be a common
multiple of $120n^3$ over the selected scales. All atomic masses are
then multiples of $1/M$.

Definition~\ref{def:scheme} removes the cap on unmarked outcomes.
For marked outcomes it caps the conditional mean. By concavity of
$s\mapsto\min\{2,s\}$, this gives at least the mean of the capped
scores. Thus~\eqref{eq:final} gives the claimed guarantee of
$19/29-2\tau$.
\end{proof}

\end{document}